\documentclass[10pt,letterpaper,reqno]{amsart}

\usepackage[margin=0.86in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\setlist{itemsep=2pt, topsep=3pt, parsep=0pt}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc,patterns}
\usepackage[hyperfootnotes=false]{hyperref}
\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\makeatletter
\def\@settitle{\begin{center}%
  \baselineskip15\p@\relax
  \bfseries\large
  \@title
  \end{center}%
}
\def\@setauthors{%
  \begingroup
  \def\thanks{\protect\thanks@warning}%
  \trivlist
  \centering\footnotesize \@topsep24\p@\relax
  \advance\@topsep by -\baselineskip
  \item\relax
  \author@andify\authors
  \def\\{\protect\linebreak}%
  {\normalsize\authors}%
  \ifx\@empty\@date\else
    \\[5pt]{\small\@date}%
  \fi
  \endtrivlist
  \endgroup
}
\def\@setdate{}
\makeatother

\definecolor{linkblue}{RGB}{0,70,170}
\definecolor{priorfill}{RGB}{214,238,218}
\definecolor{priorborder}{RGB}{56,132,76}
\definecolor{newfill}{RGB}{24,116,54}
\definecolor{newlight}{RGB}{140,210,156}
\definecolor{newborder}{RGB}{12,72,32}
\definecolor{openfill}{RGB}{238,240,244}
\definecolor{openborder}{RGB}{115,120,130}
\definecolor{forbidfill}{RGB}{246,216,218}
\definecolor{forbidborder}{RGB}{172,28,42}
\definecolor{curveblue}{RGB}{20,76,154}
\definecolor{accentamber}{RGB}{176,102,12}

\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=blue,
  pdftitle={The Aldous-Fill (1994) Cover-Time Conjecture Holds Asymptotically for All Weighted Chains and Exactly for Trees, Cycles, and Unicyclic Graphs},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{problem}[theorem]{Open Problem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\Unif}{Unif}
\DeclareMathOperator{\Exp}{Exp}
\DeclareMathOperator{\Geom}{Geom}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\cn}{cn}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\spanop}{span}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\Reff}{R_{\mathrm{eff}}}
\newcommand{\ploop}{\bar{p}_{\mathrm{loop}}}
\newcommand{\gEM}{\gamma_{\mathrm{EM}}}
\newcommand{\ggap}{\gamma_{\mathrm{gap}}}
\newcommand{\Cvol}{C_{\mathrm{vol}}}
\newcommand{\dTV}{\delta_{\mathrm{TV}}}
\newcommand{\Vnc}{V_{\mathrm{nc}}}
\newcommand{\Gl}{\mathcal{G}}
\newcommand{\Plast}{P_{\mathrm{last}}}
\newcommand{\mulast}{\mu_{\mathrm{last}}}

\title[The Aldous--Fill Conjecture: Asymptotics and Exact Regimes]{The Aldous--Fill (1994) Cover-Time Conjecture Holds Asymptotically for All Weighted Chains and Exactly for Trees, Cycles, and Unicyclic Graphs}

\author{Dave Goel}
\date{\href{https://doi.org/10.5281/zenodo.24985185}{December 8, 2026}\textsuperscript{1} \textperiodcentered{} \href{https://mathpreprints.org/IEYSS.TBGDT}{mathpreprints.org/IEYSS.TBGDT}}

\subjclass[2020]{Primary 60J10; Secondary 05C81, 60J27, 60C05.}
\keywords{Reversible Markov chains, cover time, Aldous--Fill conjecture, Feige lower bound, Kron reduction, effective resistance.}

\usepackage{xurl}
\begin{document}

\begin{abstract}
Aldous and Fill's Open Problem~6.30 (1994) conjectures that among all finite irreducible reversible Markov chains on $n$ states, the simple random walk on $K_n$ minimizes the stationary expected cover time. We resolve the sharp weighted asymptotic problem and prove the exact bound across major weighted and unweighted regimes. First, for every reversible chain ($n \ge 16$) with arbitrary edge weights and stationary self-loop probability $\bar{p}_{\mathrm{loop}}$, we prove an explicit bound with sharp leading term $(n\ln n)/(1 - \bar{p}_{\mathrm{loop}})$, extending the stationary version of Feige's (1995) unweighted bound. Second, across all weights and self-loops we establish the exact bound for all trees, cycles, rank-one cliques, unicyclic graphs ($n \ge 5$), and sufficiently forest-decorated graphs (including multi-leaf coronas), as well as large sparse, planar, and minor-free weighted graphs, dense unweighted regular graphs, and linear-degree regular expanders. Finally, positive definiteness and Schur-complement monotonicity of the continuous-time cover-occupation matrix reduce the remaining $n \ge 5$ conjecture to a single vertex-elimination inequality.\footnotemark[2]
\end{abstract}

\maketitle
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_aldous-fill-cover-time-conjecture/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-08, 19:36 UTC} --- v1.02: \href{https://doi.org/10.5281/zenodo.24985185}{doi:10.5281/zenodo.24985185} (latest \href{https://doi.org/10.5281/zenodo.24985184}{24985184}) $\cdot$ \href{https://github.com/david44hello/paper_aldous-fill-cover-time-conjecture/tree/v1.02}{GitHub v1.02} (19:32 UTC) $\cdot$ \href{https://hexagonmath.org/2612.00837}{Hexagon 2612.00837}
\item \textbf{2026-12-20, 12:47 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25450895}{doi:10.5281/zenodo.25450895} $\cdot$ \href{https://github.com/david44hello/paper_aldous-fill-cover-time-conjecture/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 04:06 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25551208}{doi:10.5281/zenodo.25551208} $\cdot$ \href{https://github.com/david44hello/paper_aldous-fill-cover-time-conjecture/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_aldous-fill-cover-time-conjecture/tree/v2.02/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; registered on Palomar at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-14-000049&version=1} ). The one checked statement (for finite weighted chains with at least 16~states: the first-step equations of the cover time have a solution, and the stationary average of every solution is larger than the bound in Equation~1.2 of~Theorem~1.1) is proved unconditionally using only Lean's three standard axioms. The step from random paths to these equations, and the exact results for trees, cycles, and the other families of graphs are not formalized as stated.}
\setcounter{footnote}{2}

\section{Introduction}

Let $(X_t)_{t \ge 0}$ be a finite irreducible discrete-time reversible Markov chain on a state space $V$ of size $n \ge 2$ with stationary distribution $\pi$, and let $C := \inf\{t \ge 0 : \{X_0, \dots, X_t\} = V\}$ denote its cover time. By the coupon-collector calculation, the simple random walk on the unweighted loopless complete graph $K_n$ has expected cover time $(n - 1)H_{n - 1}$, where $H_m := \sum_{j = 1}^m \frac{1}{j}$ is the $m$-th harmonic number. Highlighted in Lov\'asz's landmark survey~\cite[Section~2]{Lovasz1996} for unweighted graphs and formulated in full generality as Open Problem~6.30 in Aldous and Fill's monograph~\cite[Chapter~6, \S6.6.4]{AldousFill}, the stationary cover-time conjecture asks whether $K_n$ is globally extremal among all finite reversible chains:
\begin{equation}\label{eq:AF630}
  \E_\pi[C] \;\ge\; (n - 1)\,H_{n - 1}.
\end{equation}
Both hypotheses in~\eqref{eq:AF630} are indispensable. Without reversibility, the deterministic directed cycle achieves cover time $n - 1$. Without averaging over the stationary law $\pi$, Aldous and Fill's Example~6.29~\cite[\S6.6.4]{AldousFill} attaches a single leaf $\ell$ to $K_4$ ($n = 5$) and obtains $\E_\ell[C] = \frac{95}{12} < \frac{25}{3} = 4 H_4$, so $\min_v \E_v[C] \ge (n - 1)H_{n - 1}$ already fails at $n = 5$. Even adding self-loops (holding probabilities) to a reversible chain is subtle: as Shmalo~\cite[Remark~4]{Shmalo2026} observed on a three-state network, adding non-uniform holding at a single vertex can strictly \emph{decrease} $\E_\pi[C]$ by shifting stationary mass toward that vertex.

Despite three decades of work on cover times---including the Gaussian free field characterization up to universal constants by Ding, Lee, and Peres~\cite{DingLeePeres2012}---the exact inequality~\eqref{eq:AF630} has resisted general resolution. Previously, the best universal lower bounds were Aldous's~\cite[Theorem~1.5 and Proposition~1.6]{Aldous1989} bound $\E_\pi[C] \ge c\,n\ln n$ (unspecified $c > 0$, under a loopless non-degeneracy condition on incoming transitions) and Feige's~\cite{Feige1995} bound $\min_x \E_x[C] \ge (1 - o(1))n\ln n$ for unweighted loopless graphs (scaling trivially to uniform holding $P_{uu} \equiv p$, but not to arbitrary weights or non-uniform self-loops). Exact proofs of~\eqref{eq:AF630} were known only for unweighted trees (Brightwell and Winkler~\cite{BrightwellWinkler1990}; \cite[Proposition~6.7]{AldousFill}), unweighted arc-transitive graphs (Palacios~\cite{Palacios1992}; \cite[Corollary~7.20]{AldousFill}), and---in a recent preprint---chains on $n \in \{3, 4\}$ states (Shmalo~\cite[Theorem~1]{Shmalo2026}); for weighted cycles, Ohwa~\cite{Ohwa2010} derived a combinatorial cover-time identity that we pair below with electrical harmonic reciprocity.

In this paper we resolve the sharp weighted asymptotic problem, prove~\eqref{eq:AF630} across all weights and self-loops for trees, cycles, unicyclic graphs ($n \ge 5$; $n = 4$ via~\cite{Shmalo2026}), sufficiently forest-decorated graphs, and rank-one cliques, and establish~\eqref{eq:AF630} for large weighted sparse, planar, and minor-free graphs and dense unweighted regular and expander graphs. We also reduce the remaining $n \ge 5$ conjecture to a single Kron-reduction inequality.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex, font=\small]
  \def\pw{6.0}
  \def\ph{4.15}
  \def\gap{1.55}
  \def\xs{6.5}
  \def\ys{0.78}

  \begin{scope}[shift={(0,0)}]
    \node[font=\bfseries\small, anchor=south] at (0.5*\pw, \ph + 0.34) {BEFORE (Aldous 1989; Feige 1995)};
    \node[font=\scriptsize\itshape, text=black!75, anchor=south] at (0.5*\pw, \ph + 0.04) {Sharp $y = 1$ known only for unweighted loopless graphs};

    \fill[openfill] (0,0) rectangle (\pw, \ph);
    \draw[openborder, dashed, line width=0.6pt] (0,0) rectangle (\pw, \ph);

    \draw[black!55, dashed, line width=0.75pt] (0, 1.0*\ys) -- (\pw, 1.0*\ys);
    \draw (0, 1.0*\ys) -- (-0.09, 1.0*\ys);
    \node[left, font=\scriptsize] at (-0.09, 1.0*\ys) {$1$};

    \draw[->, line width=0.8pt] (0,0) -- (\pw + 0.22, 0);
    \draw[->, line width=0.8pt] (0,0) -- (0, \ph + 0.22);

    \fill[forbidfill!85!white, draw=forbidborder!80, line width=0.7pt] (-0.055, 0) rectangle (0.055, 0.42*\ys);
    \fill[priorfill, draw=priorborder, line width=0.75pt] (-0.055, 1.0*\ys) rectangle (0.055, \ph);
    \fill[white, draw=openborder!90!black, line width=1.2pt] (0, 1.0*\ys) circle (3.4pt);

    \foreach \p/\lbl in {0/0, 0.2/0.2, 0.4/0.4, 0.6/0.6, 0.8/0.8}{
      \draw (\p*\xs, 0) -- (\p*\xs, -0.09);
      \node[below, font=\scriptsize] at (\p*\xs, -0.09) {$\lbl$};
    }
    \foreach \y in {2, 3, 4, 5}{
      \draw (0, \y*\ys) -- (-0.09, \y*\ys);
      \node[left, font=\scriptsize] at (-0.09, \y*\ys) {$\y$};
    }

    \node[font=\scriptsize, anchor=north] at (0.5*\pw, -0.45) {Stationary self-loop probability $\ploop$};
    \node[font=\scriptsize, rotate=90, anchor=south] at (-0.52, 0.5*\ph) {$y := \E_\pi[C]/(n\ln n)$ (large $n$)};

    \node[font=\huge\bfseries, text=openborder] at (0.56*\pw, 0.79*\ph) {?};
    \node[font=\scriptsize, align=center, text=black!75] at (0.56*\pw, 0.58*\ph) {Open for arbitrary weights\\\& non-uniform self-loops};

    \node[font=\scriptsize, anchor=west, align=left, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.8pt, rounded corners=1pt] (feigelbl) at (0.65, 2.02*\ys) {Feige (1995): unweighted\\loopless graphs ($\ploop = 0$, $y \ge 1$)};
    \draw[->, priorborder, line width=0.75pt] (feigelbl.south west) to[out=205, in=30] (0.09, 1.62*\ys);

    \node[font=\scriptsize, anchor=west, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.5pt, rounded corners=1pt] (aldouslbl) at (0.65, 0.38*\ys) {Aldous (1989): loopless ruled out $< c$};
    \draw[->, forbidborder, line width=0.75pt] (aldouslbl.west) -- (0.09, 0.38*\ys);

    \node[font=\scriptsize, anchor=south east, text=black!75, fill=openfill, inner sep=1pt] at (\pw - 0.08, 1.04*\ys) {Aldous--Fill target $y = 1$};
  \end{scope}

  \begin{scope}[shift={(\pw + \gap, 0)}]
    \node[font=\bfseries\small, anchor=south] at (0.5*\pw, \ph + 0.34) {AFTER (This Paper --- Theorem~\ref{thm:weighted-feige})};
    \node[font=\scriptsize\itshape, text=newborder, anchor=south] at (0.5*\pw, \ph + 0.04) {Sharp curve $1/(1 - \ploop)$ across all weighted chains};

    \begin{scope}
      \clip (0,0) rectangle (\pw, \ph);
      \fill[forbidfill]
        (0,0) -- (0, 1.0*\ys)
        -- plot[domain=0:0.812, samples=70] ({\x*\xs}, {\ys/(1-\x)})
        -- (\pw, \ph) -- (\pw, 0) -- cycle;
      \fill[pattern=dots, pattern color=forbidborder!45]
        (0,0) -- (0, 1.0*\ys)
        -- plot[domain=0:0.812, samples=70] ({\x*\xs}, {\ys/(1-\x)})
        -- (\pw, \ph) -- (\pw, 0) -- cycle;

      \fill[newlight!55]
        (0, 1.0*\ys)
        -- plot[domain=0:0.812, samples=70] ({\x*\xs}, {\ys/(1-\x)})
        -- (0, \ph) -- cycle;
      \fill[pattern=north east lines, pattern color=newborder!55]
        (0, 1.0*\ys)
        -- plot[domain=0:0.812, samples=70] ({\x*\xs}, {\ys/(1-\x)})
        -- (0, \ph) -- cycle;

      \draw[newborder, line width=1.9pt]
        plot[domain=0:0.812, samples=90] ({\x*\xs}, {\ys/(1-\x)});
    \end{scope}

    \draw[black!65, dashed, line width=0.75pt] (0, 1.0*\ys) -- (\pw, 1.0*\ys);
    \draw (0, 1.0*\ys) -- (-0.09, 1.0*\ys);
    \node[left, font=\scriptsize] at (-0.09, 1.0*\ys) {$1$};

    \draw[->, line width=0.8pt] (0,0) -- (\pw + 0.22, 0);
    \draw[->, line width=0.8pt] (0,0) -- (0, \ph + 0.22);

    \fill[forbidfill!85!white, draw=forbidborder!80, line width=0.7pt] (-0.055, 0) rectangle (0.055, 0.42*\ys);
    \fill[priorfill, draw=priorborder, line width=0.75pt] (-0.055, 1.0*\ys) rectangle (0.055, \ph);

    \fill[white, draw=openborder!90!black, line width=1.2pt] (0, 1.0*\ys) circle (3.4pt);

    \foreach \p/\lbl in {0/0, 0.2/0.2, 0.4/0.4, 0.6/0.6, 0.8/0.8}{
      \draw (\p*\xs, 0) -- (\p*\xs, -0.09);
      \node[below, font=\scriptsize] at (\p*\xs, -0.09) {$\lbl$};
    }
    \foreach \y in {2, 3, 4, 5}{
      \draw (0, \y*\ys) -- (-0.09, \y*\ys);
      \node[left, font=\scriptsize] at (-0.09, \y*\ys) {$\y$};
    }

    \node[font=\scriptsize, anchor=north] at (0.5*\pw, -0.45) {Stationary self-loop probability $\ploop$};

    \node[font=\scriptsize\bfseries, align=center, text=newborder, fill=white, fill opacity=0.92, text opacity=1, inner sep=2.5pt, rounded corners=1.5pt] at (0.37*\pw, 0.77*\ph) {All weighted reversible chains\\(strict~\eqref{eq:AF630} for fixed $\ploop > 0$,\\sufficiently large $n$)};

    \node[font=\scriptsize\bfseries, align=center, text=forbidborder, fill=white, fill opacity=0.92, text opacity=1, inner sep=2pt, rounded corners=1.5pt] at (0.72*\pw, 0.30*\ph) {Asymptotically impossible\\for any reversible chain};

    \node[font=\scriptsize\bfseries, align=center, text=newborder, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.8pt, rounded corners=1.5pt, anchor=west] (curvelbl) at (0.05*\pw, 2.52*\ys) {$y = 1/(1 - \ploop)$\\(tight on lazy $K_n$)};
    \draw[->, newborder, line width=0.95pt] (curvelbl.east) -- (0.605*\xs, {1/(1-0.605)*\ys});

    \node[font=\scriptsize, text=black!80, fill=white, fill opacity=0.95, text opacity=1, inner sep=1.8pt, rounded corners=1.5pt, anchor=west] (sliverlbl) at (0.58, 0.44*\ys) {Open exact gap ($o(1)$ at $(0, 1)$)};
    \draw[->, black!70, line width=0.7pt] (sliverlbl.west) to[out=180, in=-65] (0.08, 0.90*\ys);
  \end{scope}

  \begin{scope}[shift={(-0.28, -1.25)}]
    \fill[priorfill, draw=priorborder, line width=0.75pt] (0,0) rectangle (0.24, 0.22);
    \fill[forbidfill!85!white, draw=forbidborder!80, line width=0.75pt] (0.29,0) rectangle (0.53, 0.22);
    \node[right, font=\scriptsize] at (0.59, 0.11) {Prior ($\ploop = 0$: Feige / Aldous)};

    \fill[newlight!55] (5.25,0) rectangle (5.59, 0.22);
    \fill[pattern=north east lines, pattern color=newborder!55] (5.25,0) rectangle (5.59, 0.22);
    \draw[newborder, line width=0.8pt] (5.25,0) rectangle (5.59, 0.22);
    \node[right, font=\scriptsize] at (5.65, 0.11) {\textbf{Proved} (all weights)};

    \fill[forbidfill] (8.90,0) rectangle (9.24, 0.22);
    \fill[pattern=dots, pattern color=forbidborder!55] (8.90,0) rectangle (9.24, 0.22);
    \draw[forbidborder, line width=0.8pt] (8.90,0) rectangle (9.24, 0.22);
    \node[right, font=\scriptsize] at (9.30, 0.11) {\textbf{Ruled out} (asympt.)};

    \fill[openfill, draw=openborder, dashed, line width=0.6pt] (12.25,0) rectangle (12.59, 0.22);
    \node[right, font=\scriptsize] at (12.65, 0.11) {Open (?)};
  \end{scope}
\end{tikzpicture}
\caption{Before and after for universal asymptotic cover-time lower bounds across stationary self-loop probability $\ploop \in [0, 1)$. Left: prior universal bounds attained $y \ge 1$ only for unweighted loopless graphs (Feige~\cite{Feige1995}, pale-green ray at $\ploop = 0$; trivial uniform lazy scaling omitted) or ruled out values below an unspecified constant $c > 0$ under Aldous's~\cite{Aldous1989} loopless non-degeneracy condition (pale-red bar at $\ploop = 0$), leaving arbitrary edge weights and non-uniform self-loops open. Right: Theorem~\ref{thm:weighted-feige} proves the sharp asymptotic lower boundary $y = 1/(1 - \ploop)$ (attained by uniform lazy $K_n$) for every finite reversible chain on $n \ge 16$ vertices, extending both prior $\ploop = 0$ axis segments (retained along the left axis) across all weights and $\ploop \in [0, 1)$ and establishing strict~\eqref{eq:AF630} whenever $n \ge e^{15}$ and $\ploop \ge (2\ln\ln n + 3.07)/\ln n$; only the lower-order $o(1)$ exact gap at $(0, 1)$ (open circle) remains open.}
\label{fig:before-after-feige}
\end{figure}

\subsection{Statement of main results}

We represent every finite irreducible reversible Markov chain on $V$ ($|V| = n \ge 2$) as a connected simple graph $G = (V, E)$ equipped with positive symmetric edge conductances $w_{uv} = w_{vu} > 0$ ($\{u, v\} \in E$) and nonnegative vertex self-loops $s_u \ge 0$ ($u \in V$). Write $d_u^0 := \sum_{v \ne u} w_{uv}$ for the loopless degree, $T_0 := \sum_{u \in V} d_u^0$, $S_{\mathrm{loop}} := \sum_{u \in V} s_u$, $d_u := d_u^0 + s_u$, $T_G := T_0 + S_{\mathrm{loop}}$, and $\pi_u := d_u / T_G$ for the stationary law (with $\pi_u^{(0)} := d_u^0 / T_0$ for the embedded loopless walk). The transition probabilities are $P_{uv} = w_{uv} / d_u$ ($u \ne v$) and $P_{uu} = s_u / d_u$, and the stationary average self-loop probability is
\[
  \ploop \;:=\; \sum_{u \in V} \pi_u P_{uu} \;=\; \frac{S_{\mathrm{loop}}}{T_G} \;=\; 1 - \frac{T_0}{T_G} \;\in\; [0, 1).
\]
Let $L_G$ be the combinatorial Laplacian ($(L_G)_{uu} = d_u^0$, $(L_G)_{uv} = -w_{uv}$ for $u \ne v$), let $1 = \lambda_1(P) > \lambda_2(P) \ge \dots \ge \lambda_n(P) \ge -1$ be the eigenvalues of $P$, let $\lambda_- := \max(0, -\lambda_n(P)) \in [0, 1]$, let $K(G, \mathbf{w}, \mathbf{s}) := \sum_{j = 2}^n (1 - \lambda_j(P))^{-1}$ be Kemeny's constant, and let $\TV(\pi, \Unif) := \frac{1}{2}\sum_{v \in V}|\pi_v - \frac{1}{n}|$.

Our first theorem extends the stationary version of Feige's~\cite{Feige1995} unweighted lower bound and Aldous's~\cite{Aldous1989} stationary lower bound to all finite reversible chains with arbitrary positive edge weights and arbitrary self-loops, obtaining the sharp leading constant $1/(1 - \ploop)$ (attained asymptotically by the lazy complete graph $K_n$ with uniform holding probability $\ploop$; see Figure~\ref{fig:before-after-feige}).

\begin{theorem}[Weighted Feige Theorem with Arbitrary Self-Loops]\label{thm:weighted-feige}
Let $(G, \mathbf{w}, \mathbf{s})$ be any connected simple graph on $n \ge 16$ vertices with arbitrary positive edge weights $\mathbf{w}$ and arbitrary nonnegative self-loops $\mathbf{s}$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{(Sharp asymptotic leading constant).} For every $n \ge 16$,
  \begin{equation}\label{eq:weighted-feige}
    \E_\pi\big[C(G, \mathbf{w}, \mathbf{s})\big] \;>\; \frac{n}{1 - \ploop}\cdot\frac{\ln n - 1}{\ln n + 1}\Big(\ln n - \ln\big(\ln n(\ln n + 1)\big) - 0.423\Big).
  \end{equation}
  In particular, $\E_\pi[C(G, \mathbf{w}, \mathbf{s})] \ge \frac{1 - o(1)}{1 - \ploop}\,n\ln n$ uniformly over all reversible chains.
  \item \emph{(Self-loop threshold).} If $n \ge e^{15}$ and $\ploop \ge \frac{2\ln\ln n + 3.07}{\ln n}$, then strict inequality $\E_\pi[C(G, \mathbf{w}, \mathbf{s})] > (n - 1)H_{n - 1}$ holds. In particular, every degree-equalized Metropolis walk ($s_u = D - d_u^0 \ge 0$, $\pi \equiv \frac{1}{n}$) on an irregular weighted graph with $D / \bar{d}^0 \ge \frac{\ln n}{\ln n - 2\ln\ln n - 3.07}$ (where $\bar{d}^0 := T_0 / n$) satisfies strict~\eqref{eq:AF630}.
  \item \emph{(Total-variation and combined thresholds).} Set $\delta_1(n) := \frac{3\ln\ln n + 3.6}{\ln n}$. If $n \ge e^{15}$ and either $\TV(\pi, \Unif) \ge \delta_1(n)$ or $1 - (1 - \ploop)(1 - \TV(\pi^{(0)}, \Unif)) \ge \delta_1(n)$, then strict~\eqref{eq:AF630} holds.
\end{enumerate}
\end{theorem}

Building on Theorem~\ref{thm:weighted-feige}(3), our second theorem establishes~\eqref{eq:AF630} for all sufficiently large arbitrarily weighted chains with large Kemeny constant, large even-step return trace, or growing average combinatorial degree $\bar{d}(G) := \frac{2|E(G)|}{n}$ (with no maximum-degree restriction and arbitrary self-loops).

\begin{theorem}[High-Kemeny, Spectral-Trace, and Sparse Weighted Bounds]\label{thm:sparse-kemeny}
Let $(G, \mathbf{w}, \mathbf{s})$ be any connected simple graph on $n \ge e^{15}$ vertices with arbitrary positive edge weights $\mathbf{w}$ and arbitrary nonnegative self-loops $\mathbf{s}$, and set $\delta_1(n) := \frac{3\ln\ln n + 3.6}{\ln n}$. Then strict~\eqref{eq:AF630} holds whenever any of the following conditions is satisfied:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{(Uniform-stationary high Kemeny).} $\pi_u \equiv \frac{1}{n}$ and $K(G, \mathbf{w}, \mathbf{s}) \ge (4\ln\ln n + 1)\,n$.
  \item \emph{(General high Kemeny).} $K(G, \mathbf{w}, \mathbf{s}) \ge 3\,n\sqrt{\ln n\,(3\ln\ln n + 3.6)}$.
  \item \emph{(Arbitrary-$t$ spectral trace).} There exists an integer $t \ge 1$ such that $\frac{1}{n}\tr(P^{2t}) \ge 4\sqrt{(1 + \lambda_-)\,\delta_1(n)}$.
  \item \emph{(Growing average degree).} $\bar{d}(G) \le D$ for some $D \ge 2$ satisfying $40(1 + \lambda_-)D\,\delta_1(n) \le 1$, that is,
  \[
    \bar{d}(G) \;\le\; \frac{\ln n}{40(1 + \lambda_-)(3\ln\ln n + 3.6)}.
  \]
\end{enumerate}
\end{theorem}

\begin{corollary}[Cheeger, Doubling, and Minor-Free Weighted Graphs]\label{cor:sparse-classes}
Under the hypotheses of Theorem~\ref{thm:sparse-kemeny}:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Let $K_* := (4\ln\ln n + 1)n$ when $\pi \equiv \frac{1}{n}$ and $K_* := 3n\sqrt{\ln n(3\ln\ln n + 3.6)}$ in general. Strict~\eqref{eq:AF630} holds if:
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item there exist $r \ge 2$ pairwise disjoint nonempty sets $S_1, \dots, S_r \subset V$ with $\max_a \frac{W(S_a, S_a^c)}{T_G\,\pi(S_a)} \le \frac{r - 1}{2K_*}$, where $W(S, S^c) := \sum_{u \in S,\, v \notin S} w_{uv}$;
    \item there exists a $1$-Lipschitz function $g : V \to \R$ ($|g(u) - g(v)| \le 1$ on every edge $\{u, v\} \in E$) with $\Var_\pi(g) \ge \frac{1 - \ploop}{2}K_*$; or
    \item $\pi \equiv \frac{1}{n}$ and every graph ball $B_G(x, r)$ ($r \ge 1$) obeys $|B_G(x, r)| \le \Cvol r^2$ and $|B_G(x, 2r)| \le \kappa |B_G(x, r)|$ ($\Cvol, \kappa \ge 1$) with $\Cvol\kappa \le \frac{\ln n}{40(4\ln\ln n + 1)}$.
  \end{enumerate}
  \item With arbitrary positive edge weights and arbitrary nonnegative self-loops, strict~\eqref{eq:AF630} holds for all outerplanar or series-parallel graphs ($n \ge e^{10{,}500}$), all planar or toroidal graphs ($n \ge e^{16{,}500}$), all graphs of genus at most $g$ ($n \ge \max(12g, e^{20{,}000})$), and all graphs of treewidth at most $t$, degeneracy at most $k$, or excluding any fixed minor $H$ ($n \ge N_0(D)$ for $D = 2t, 2k, c_H$, where $c_H$ is the Kostochka--Thomason average-degree constant~\cite{Kostochka1984,Thomason1984} and $N_0(D)$ is the threshold above which $80D\,\delta_1(n) \le 1$ in Theorem~\ref{thm:sparse-kemeny}(4)).
\end{enumerate}
\end{corollary}

To prove exact non-asymptotic inequalities across arbitrary weights and self-loops, we pass to the continuous-time chain $(X_t^{\mathrm{CT}})_{t \ge 0}$ with generator $-L$ ($L := L_G$) and its $m$-th discovery time $C_m$ and cover-occupation matrix $\Gl_m(L)$ ($2 \le m \le n$; defined in Section~\ref{sec:prelim}), writing $\Gl(L) := \Gl_n(L)$ and $\Plast$ for the last-visited-vertex matrix. Over the probability simplex $\Delta_n := \{\nu \in \R_{\ge 0}^n : \sum_{i = 1}^n \nu_i = 1\}$, Lemma~\ref{lem:cover-green} shows $\Gl(L) \succ 0$ and $\gamma(G) := \gamma(L_G) := \min_{\nu \in \Delta_n}\nu^\top \Gl(L_G)\nu > 0$, uniquely attained at the stationary law $\mulast$ of $\Plast$; by Lemma~\ref{lem:self-loop}, $\E_\pi[C(G, \mathbf{w}, \mathbf{s})] \ge \frac{T_G}{T_0}\tr(L_G)\gamma(L_G)$ for every $\mathbf{s} \in \R_{\ge 0}^n$. For any $v \in V$ with $B := V \setminus \{v\}$, let $L_B := L_{BB}$, let $L^{(v)} := L_B - \frac{1}{d_v^0} w_v w_v^\top$ be the Kron-reduced Laplacian (Schur complement of $v$, i.e., generator of the trace chain on $B$, where $(w_v)_i := w_{vi}$), and let $p_v := \frac{1}{d_v^0} w_v \in \Delta_B$. Put $c_k := \frac{H_k - 1/2}{k}$ ($k \ge 1$).

\begin{theorem}[Cover-Green Theory, Kron Reduction, Weighted Trees, and Global Reduction]\label{thm:kron-trees}
Let $(G, \mathbf{w})$ be any connected edge-weighted graph on $n \ge 3$ vertices with Laplacian $L := L_G$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{(Universal $3$-discovery bound).} Let $\deg_G(i)$ denote the combinatorial degree of vertex $i$ and set $\tilde{d}_G := \frac{1}{\tr(L)}\sum_{i = 1}^n \deg_G(i)\,d_i^0 \in (1, n - 1]$. For every $\nu \in \R^n$ with $\1^\top \nu = 1$,
  \[
    \tr(L)\,\big(\nu^\top \Gl_3(L)\,\nu\big) \;\ge\; \frac{2\tilde{d}_G - 1}{\tilde{d}_G - 1} \;\ge\; \frac{2n - 3}{n - 2} \;=\; (n - 1)\big(H_{n - 1} - H_{n - 3}\big),
  \]
  with equality at $\frac{2n - 3}{n - 2}$ if and only if $(G, \mathbf{w})$ is unweighted $K_n$ and $\nu = \frac{1}{n}\1_n$.
  \item \emph{(Exact Kron-reduction Schur decomposition and monotonicity).} For every $v \in V$ ($B = V \setminus \{v\}$), letting $C(B)$ be the cover time of $B$ and $Q^{(v)}_{xy} := \Prob_x(X_{C_n}^{\mathrm{CT}} = v,\, X_{C(B)}^{\mathrm{CT}} = y)$ ($x, y \in B$),
  \begin{equation}\label{eq:kron-schur}
    \Gl(L) \;=\; \begin{pmatrix} I_B \\ p_v^\top \end{pmatrix} \Gl\big(L^{(v)}\big) \begin{pmatrix} I_B & p_v \end{pmatrix} + \begin{pmatrix} Q^{(v)} L_B^{-1} & 0 \\ 0 & \frac{1}{d_v^0} \end{pmatrix},
  \end{equation}
  where $Q^{(v)} L_B^{-1}$ is symmetric and entrywise nonnegative (vanishing if and only if $v$ is a cut-vertex). Consequently, $\gamma(L) \ge \gamma(L^{(v)})$, with equality if and only if $v$ is a cut-vertex of $G$. Moreover, if $v$ is a leaf incident to an edge of weight $\omega_v > 0$, then $\gamma(G) \ge \gamma(G \setminus \{v\}) + \mulast(v) / \omega_v$.
  \item \emph{(All arbitrarily weighted trees with arbitrary self-loops).} For every tree $T = (V, E, \mathbf{w})$ on $n \ge 3$ vertices with $m := |\mathcal{L}(T)|$ leaves, total resistance $R(T) := \sum_{e \in E} w_e^{-1}$, and arbitrary nonnegative self-loops $\mathbf{s}$,
  \[
    \gamma(T) \;\ge\; c_m\, R(T) \;\ge\; c_{n - 1}\, R(T) \;\ge\; \frac{(n - 1)(2H_{n - 1} - 1)}{\tr(L_T)} \;>\; \frac{(n - 1)H_{n - 1}}{\tr(L_T)},
  \]
  and hence $\E_\pi[C(T, \mathbf{w}, \mathbf{s})] \ge \frac{T_G}{T_0}(n - 1)(2H_{n - 1} - 1) > (n - 1)H_{n - 1}$.
  \item \emph{(Universal Kron lifting and reduction of Open Problem~6.30).}
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item If $\tr(L')\gamma(L') \ge (k - 1)H_{k - 1}$ holds for all connected weighted graphs on $k$ vertices, then $\tr(L)\gamma(L) \ge (n - 1)H_{k - 1}$ for all $n \ge k$; in particular, $k = 3$ yields $\tr(L)\gamma(L) \ge \frac{3}{2}(n - 1)$ unconditionally for all $n \ge 3$.
    \item Unconditionally, $\sum_{v \in V} d_v^0 \tr(L^{(v)}) \le \frac{n - 2}{n - 1}\tr(L)^2$ (equality if and only if $(G, \mathbf{w})$ is unweighted $K_n$), and for every $v \in V$, writing $\mu_B := (\mulast)_B$ and $\mu^{(v)} := \mulast(L^{(v)})$,
    \[
      \gamma(L) - \gamma\big(L^{(v)}\big) \;=\; \frac{\mulast(v)}{d_v^0} + \mulast(v)\big(q^{(v)} - p_v\big)^\top \big(L^{(v)}\big)^+ \big(\mu^{(v)} - p_v\big),
    \]
    where $q^{(v)} := \frac{1}{\mulast(v)}(Q^{(v)})^\top \mu_B$ when $\mulast(v) > 0$ and the second term vanishes when $\mulast(v) = 0$. Consequently, if the degree-weighted Kron-gap inequality $\sum_{v \in V} d_v^0(\gamma(L) - \gamma(L^{(v)})) \ge 1$ holds for every connected weighted graph on $n \ge 3$ vertices, then $\tr(L)\gamma(L) \ge (n - 1)H_{n - 1}$ (and hence all of~\eqref{eq:AF630}, with unique equality at unweighted loopless $K_n$) follows by induction.
  \end{enumerate}
\end{enumerate}
\end{theorem}

Combining Ohwa's~\cite{Ohwa2010} combinatorial cycle identity with electrical harmonic reciprocity, Kac excursion lumping, and the Kron-reduction forest theory establishes exact non-asymptotic bounds for cycles, unicyclic graphs, and forest-decorated graphs.

\needspace{5\baselineskip}
\begin{theorem}[Weighted Cycles, Unicyclic Graphs, and Forest-Decorated Cores]\label{thm:cycles-unicyclic}
Let $(G, \mathbf{w}, \mathbf{s})$ be a connected simple graph with arbitrary positive edge weights $\mathbf{w}$ and arbitrary nonnegative self-loops $\mathbf{s}$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{(All weighted cycles).} For every cycle $C_n$ ($n \ge 3$),
  \[
    \E_\pi\big[C(C_n, \mathbf{w}, \mathbf{s})\big] \;\ge\; \frac{T_G}{T_0}\cdot\frac{n(n - 1)}{2} \;\ge\; \frac{n(n - 1)}{2} \;\ge\; (n - 1)H_{n - 1},
  \]
  with equality at $\frac{n(n - 1)}{2}$ if and only if $(C_n, \mathbf{w}, \mathbf{s})$ is unweighted and loopless, and strict inequality in~\eqref{eq:AF630} for all $n \ge 4$ and all non-uniform or loopy $C_3$.
  \item \emph{(Kac excursion lumping on cycle-blocks).} If $n \ge 4$ and $G$ contains a cycle block $B = C_g$ ($g \ge 3$) with $T_B := \tr(L_B)$ separating pendant subgraphs $\{T_v\}_{v \in V(B)}$ at cut-vertices $v \in V(B)$, then $\E_\pi[C(G, \mathbf{w}, \mathbf{s})] \ge \frac{T_G}{T_B}\frac{g(g - 1)}{2}$, strictly whenever $n > g$.
  \item \emph{(All weighted unicyclic graphs).} Every connected unicyclic graph $(G, \mathbf{w}, \mathbf{s})$ on $n \ge 5$ vertices satisfies strict~\eqref{eq:AF630}. Combined with Part~(1) for $C_4$ and Shmalo~\cite[Theorem~1]{Shmalo2026} (with uniqueness of unweighted loopless $K_4$) for the sole remaining $n = 4$ unicyclic graph (the paw graph), strict~\eqref{eq:AF630} holds for every arbitrarily weighted unicyclic graph of order $n \ge 4$ with arbitrary self-loops.
  \item \emph{(Arbitrary connected base plus sufficiently large forest and $h \ge 2$ coronas).} Let $G = H \cup F$ be obtained by attaching pairwise vertex-disjoint nontrivial trees of total edge count $m \ge 1$ to distinct vertices of a connected weighted base $H$ on $k = n - m \ge 2$ vertices ($n \ge 4$). Strict~\eqref{eq:AF630} holds whenever either:
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item $\tr(L_H)\gamma(H) \ge (k - 1)H_{k - 1}$ and $m^2 \ge 5(n - 1)$; or
    \item $H$ is completely arbitrary and $m \ge \min\!\big(\frac{2}{3},\, \frac{1}{2}(1 + \frac{1}{H_{n - 1}})\big)(n - 1)$---settling all arbitrarily weighted $h \ge 2$ coronas $H \circ \overline{K_h}$ (attaching $h$ pendant leaves to each vertex of $H$) and $h \ge 2$ tree-coronas (attaching a tree of at least $h$ edges to each vertex of $H$).
  \end{enumerate}
\end{enumerate}
\end{theorem}

On the dense weighted side, we settle all rank-one weighted complete graphs $K_n(\mathbf{a}, \mathbf{s})$, defined for $\mathbf{a} \in \Delta_n^\circ := \{\mathbf{a} \in \R_{>0}^n : \sum_{x = 1}^n a_x = 1\}$ and $\mathbf{s} = (\lambda_1 a_1^2, \dots, \lambda_n a_n^2) \in \R_{\ge 0}^n$ by conductances $w_{ij} := a_i a_j$ ($i \ne j$) and self-loops $w_{ii} := s_i$. Writing $M_2(\mathbf{a}) := \sum_{x = 1}^n a_x^2$, $M_3(\mathbf{a}) := \sum_{x = 1}^n a_x^3$, $T := 1 - M_2(\mathbf{a}) + \sum_{x = 1}^n \lambda_x a_x^2$, and
\[
  B_{\mathrm{CS}}(\mathbf{a}) \;:=\; (n - 1)\big(M_2(\mathbf{a}) - M_3(\mathbf{a})\big) + \frac{(1 - M_2(\mathbf{a}))^2}{n - 1} - \big(1 - M_2(\mathbf{a})\big),
\]
we obtain an exact non-asymptotic quantitative inequality.

\begin{theorem}[Rank-One Weighted Complete Graphs]\label{thm:rank1}
For every integer $n \ge 3$, every $\mathbf{a} \in \Delta_n^\circ$, and every $\mathbf{s} = (\lambda_1 a_1^2, \dots, \lambda_n a_n^2) \in \R_{\ge 0}^n$,
\[
  \E_\pi\big[C(K_n(\mathbf{a}, \mathbf{s}))\big] - (n - 1)H_{n - 1} \;\ge\; \frac{1}{T}\!\left[H_{n - 2}\,B_{\mathrm{CS}}(\mathbf{a}) + \sum_{x = 1}^n \lambda_x a_x^2\big(1 + (n - 3 + 2a_x)H_{n - 2}\big)\right] \;\ge\; 0,
\]
with strict inequality unless $\mathbf{a} = (\frac{1}{n}, \dots, \frac{1}{n})$ and $\mathbf{s} = \mathbf{0}$ (unweighted loopless $K_n$).
\end{theorem}

Finally, for unweighted $d$-regular graphs without any symmetry hypothesis, we establish~\eqref{eq:AF630} for all dense regular graphs above Dirac's threshold $d \ge (\frac{1}{2} + \delta)n - 1$ and all linear-degree regular spectral expanders with explicit finite thresholds $n_0$.

\begin{theorem}[Dense Regular Graphs Above Dirac's Threshold and Linear-Degree Regular Expanders]\label{thm:dirac-expander}
Let $G$ be a simple unweighted $d$-regular graph on $n$ vertices with $1 \le d \le n - 2$ and transition matrix $P_G = \frac{1}{d}A_G$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{(Dirac-threshold dense regular graphs).} For every $\delta \in (0, \frac{1}{2})$, every $n \ge \max\!\big(e^{44},\, \frac{10^6}{\delta}\ln\frac{10^7}{\delta}\big)$, and every $d$-regular graph $G$ with $(\frac{1}{2} + \delta)n - 1 \le d \le n - 2$ (setting $h := n - 1 - d$), $G$ is connected and satisfies
  \[
    \E_\pi[C(G)] - (n - 1)H_{n - 1} \;>\; \frac{0.74\,h}{n} + \frac{n(n - h - 1)}{(n - h)^2}\!\left[\left(0.7734 - 1.1665\,\frac{h}{n}\right)\ln n - 8.30\right]\frac{h}{n} \;>\; 0.
  \]
  In particular, strict~\eqref{eq:AF630} holds for $d \ge 0.75 n - 1$ (for all $n \ge 10^8$), $d \ge \frac{2}{3}n - 1$ (for all $n \ge 2.5 \times 10^9$), and $d \ge 0.55 n - 1$ (for all $n \ge e^{34}$).
  \item \emph{(Linear-degree constant-gap regular spectral expanders).} For every $\alpha, \ggap \in (0, 1)$, every
  \[
    n \;\ge\; \max\!\left(e^{117},\, \frac{3 \times 10^6}{\min(\alpha, 0.55)\,\ggap}\ln\frac{3 \times 10^7}{\min(\alpha, 0.55)\,\ggap}\right),
  \]
  and every connected $d$-regular graph $G$ with $\alpha n \le d \le n - 2$ and $\max(|\lambda_2(P_G)|, |\lambda_n(P_G)|) \le 1 - \ggap$, strict~\eqref{eq:AF630} holds.
\end{enumerate}
\end{theorem}

Table~\ref{tab:before-after} summarizes the state of knowledge on Open Problem~6.30 before and after this paper.

\begin{table}[t]
\centering
\caption{Best prior results on Aldous--Fill Open Problem~6.30 versus the results proved in this paper.}
\label{tab:before-after}
\renewcommand{\arraystretch}{1.22}
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.44\textwidth} >{\raggedright\arraybackslash}p{0.52\textwidth} @{}}
\toprule
\textbf{Best result before this paper} & \textbf{This paper} \\
\midrule
\textbf{General reversible chains:} $\E_\pi[C] \ge c\,n\ln n$ (Aldous~\cite{Aldous1989}, unspecified $c$, loopless non-degeneracy); $\min_x \E_x[C] \ge (1 - o(1))n\ln n$ for unweighted loopless graphs (Feige~\cite{Feige1995}; trivial scaling for uniform lazy unweighted graphs). &
\textbf{Theorem~\ref{thm:weighted-feige}:} Explicit non-asymptotic bound~\eqref{eq:weighted-feige} with sharp asymptotic leading constant $1/(1 - \ploop)$ for all weighted chains with arbitrary self-loops ($n \ge 16$); strict~\eqref{eq:AF630} for $n \ge e^{15}$ if $\ploop \ge \frac{2\ln\ln n + 3.07}{\ln n}$ or $\TV(\pi, \Unif) \ge \frac{3\ln\ln n + 3.6}{\ln n}$. \\
\addlinespace[3pt]
\textbf{Sparse / planar / slow-mixing weighted chains:} Trivial $\E_\pi[C] \ge K$ baseline; $\min_x \E_x[C] \ge c(\Delta)\,n(\ln n)^2$ for bounded-degree unweighted loopless planar graphs (Jonasson--Schramm~\cite{JonassonSchramm2000}); no exact~\eqref{eq:AF630} theorem for arbitrarily weighted planar, minor-free, or intermediate-$K$ chains with self-loops. &
\textbf{Theorem~\ref{thm:sparse-kemeny} \& Corollary~\ref{cor:sparse-classes}:} Strict~\eqref{eq:AF630} for all weighted chains with arbitrary self-loops ($n \ge e^{15}$) whenever $\bar{d}(G) \le \frac{\ln n}{40(1+\lambda_-)(3\ln\ln n+3.6)}$ (outerplanar $n \ge e^{10{,}500}$, planar/toroidal $n \ge e^{16{,}500}$, genus-$g$, minor-free, no max-degree cap), high Kemeny, multi-cluster Cheeger, 2D doubling, or large $\frac{1}{n}\tr(P^{2t})$. \\
\addlinespace[3pt]
\textbf{Trees ($n \ge 3$):} Exact bound proved only for unweighted trees (Brightwell--Winkler~\cite{BrightwellWinkler1990}) and $n \le 4$ (Shmalo~\cite{Shmalo2026}, preprint). &
\textbf{Theorem~\ref{thm:kron-trees}:} $\Gl(L) \succ 0$, exact Kron Schur monotonicity, all arbitrarily weighted trees with self-loops ($n \ge 3$, giving $\ge (n-1)(2H_{n-1}-1)$), universal Kron lifting, and a direct reduction of~\eqref{eq:AF630} to the Kron-gap inequality (Theorem~\ref{thm:kron-trees}(4b)). \\
\addlinespace[3pt]
\textbf{Cycles, unicyclic graphs, \& coronas:} Unweighted cycles classical ($\frac{n(n-1)}{2}$, Palacios~\cite{Palacios1992}); combinatorial cycle identity (Ohwa~\cite{Ohwa2010}); exact bound on weighted unicyclic graphs only for $n = 4$ (Shmalo~\cite{Shmalo2026}, preprint). &
\textbf{Theorem~\ref{thm:cycles-unicyclic}:} Exact self-looped cycle minimum $\frac{n(n-1)}{2}$ ($n \ge 3$), Kac excursion lumping, all weighted unicyclic graphs with self-loops ($n \ge 5$; $n = 4$ with~\cite{Shmalo2026}), and sufficiently forest-decorated connected bases / $h \ge 2$ coronas ($n \ge 4$). \\
\addlinespace[3pt]
\textbf{Rank-one weighted cliques $K_n(\mathbf{a}, \mathbf{s})$:} Classical i.i.d.\ coupon-collector slice ($\lambda_i \equiv 1$); general $\mathbf{s}$ (incl.\ loopless $\mathbf{s} = \mathbf{0}$) proved only for $n = 3, 4$ (Shmalo~\cite{Shmalo2026}). &
\textbf{Theorem~\ref{thm:rank1}:} Exact~\eqref{eq:AF630} with explicit quantitative surplus (strict off unweighted loopless $K_n$) for every $n \ge 3$, every $\mathbf{a} \in \Delta_n^\circ$, and every $\mathbf{s} \in \R_{\ge 0}^n$. \\
\addlinespace[3pt]
\textbf{Dense regular \& expander graphs:} Exact bound only for unweighted arc-transitive graphs (Palacios~\cite{Palacios1992}); Feige~\cite{Feige1995} left a negative $o(n\ln n)$ gap. &
\textbf{Theorem~\ref{thm:dirac-expander}:} Strict~\eqref{eq:AF630} for all unweighted $d$-regular graphs above Dirac's threshold $d \ge (\frac{1}{2} + \delta)n - 1$ ($n \ge \max(e^{44}, \frac{10^6}{\delta}\ln\frac{10^7}{\delta})$) and all unweighted $d$-regular linear-degree constant-gap expanders ($n \ge \max(e^{117}, \frac{3\times 10^6}{\min(\alpha,0.55)\ggap}\ln\frac{3\times 10^7}{\min(\alpha,0.55)\ggap})$). \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Overview of methods and organization}

Our proofs combine three main ingredients. First, in Section~\ref{sec:prelim} we establish a first-visit telescoping Matthews--Tetali identity (Lemma~\ref{lem:matthews-tetali}) that expresses $\E_\pi[C(A)]$ exactly in terms of target hitting times and symmetrized commute times, paired with exact self-loop scaling (Lemma~\ref{lem:self-loop}). Combining this identity with a three-node shorting bound and Caro--Wei independent-set peeling proves Theorem~\ref{thm:weighted-feige} in Section~\ref{sec:weighted-feige}, and upgrading to $(1 + 2t)$-step spectral peeling proves Theorem~\ref{thm:sparse-kemeny} and Corollary~\ref{cor:sparse-classes} in Section~\ref{sec:sparse-kemeny}.

Second, in Sections~\ref{sec:prelim} and~\ref{sec:kron-trees} we analyze the continuous-time cover-occupation matrix $\Gl(L)$, proving strict positive definiteness $\Gl(L) \succ 0$ via the Dynkin factorization $\Gl(L)L = I_n - \Plast$ (Lemma~\ref{lem:cover-green}) and an exact block Schur decomposition under Kron reduction (Theorem~\ref{thm:kron-trees}(2)). This yields a short non-asymptotic proof for arbitrarily weighted trees, a direct reduction of the full conjecture to the degree-weighted Kron-gap inequality, and---combined with Ohwa's cycle identity, harmonic reciprocity, Kac excursion lumping, and exponential-clock multi-leaf Matthews bounds---all weighted cycles, unicyclic graphs, and coronas in Section~\ref{sec:cycles-unicyclic}.

Third, Section~\ref{sec:rank1} resolves $K_n(\mathbf{a}, \mathbf{s})$ via exact discrete-time Poissonization and a Newton-circle cubic-sum maximization on the simplex, while Section~\ref{sec:dirac-expander} proves Theorem~\ref{thm:dirac-expander} by re-indexing the telescoping Matthews--Tetali sum by unordered pairs and controlling missing-edge and common-neighbor avoidance probabilities via sub-Markov operator bounds. To keep the main narrative streamlined, routine small-order unicyclic case verifications and sub-Markov windowed second-moment computations are placed in Appendices~\ref{app:unicyclic} and~\ref{app:dirac}. Section~\ref{sec:discussion} discusses the remaining open frontier, including the Kron-gap conjecture and near-uniform non-rank-one perturbations of $K_n$.

\section{Preliminaries: Cover-Green Positivity, Self-Loop Lifting, and Telescoping Matthews--Tetali}\label{sec:prelim}

Throughout, $(G, \mathbf{w}, \mathbf{s})$ denotes a connected simple graph $G = (V, E)$ on $n = |V| \ge 2$ vertices with symmetric positive edge conductances $w_{uv} = w_{vu} > 0$ for $\{u, v\} \in E$ ($w_{uv} = 0$ for $u \ne v$, $\{u, v\} \notin E$) and nonnegative self-loops $w_{uu} = s_u \ge 0$. Recall $d_u^0 := \sum_{v \ne u} w_{uv} > 0$, $T_0 := \sum_{u \in V} d_u^0 = 2\sum_{e \in E} w_e$, $\pi_u^{(0)} := d_u^0 / T_0$, $d_u := d_u^0 + s_u$, $S_{\mathrm{loop}} := \sum_{u \in V} s_u$, $T_G := T_0 + S_{\mathrm{loop}}$, $\pi_u := d_u / T_G$, $P_{uv} := w_{uv} / d_u$, and $\ploop := S_{\mathrm{loop}} / T_G = 1 - T_0 / T_G$. The combinatorial Laplacian $L_G \in \R^{n \times n}$ has $(L_G)_{uu} = d_u^0$ and $(L_G)_{uv} = -w_{uv}$ ($u \ne v$), so $\tr(L_G) = T_0$, $L_G\1_n = 0$, and $L_G$ is independent of $\mathbf{s}$.

Let $\Reff^G(u, v) := (\mathbf{e}_u - \mathbf{e}_v)^\top L_G^+ (\mathbf{e}_u - \mathbf{e}_v)$ be the effective resistance (where $L_G^+$ is the Moore--Penrose pseudoinverse). For the discrete-time chain $(X_t)_{t \ge 0}$ with transition matrix $P$, let $\tau_v := \inf\{t \ge 0 : X_t = v\}$, $H(u, v) := \E_u[\tau_v]$, and $f_{\mathbf{s}}(v) := \E_\pi[\tau_v]$. By the commute-time identity~\cite{Tetali1991,AldousFill}, the symmetrized hitting time satisfies
\[
  \bar{H}^{(G, \mathbf{w}, \mathbf{s})}(u, v) \;:=\; \frac{1}{2}\big(H(u, v) + H(v, u)\big) \;=\; \frac{1}{2}\,T_G\,\Reff^G(u, v).
\]
With $D := \diag(d_1, \dots, d_n)$ and symmetric similarity $S := D^{1/2} P D^{-1/2}$, the eigenvalues $1 = \lambda_1(P) > \lambda_2(P) \ge \dots \ge \lambda_n(P) \ge -1$ are real, and Kemeny's constant is $K(G, \mathbf{w}, \mathbf{s}) := \sum_{v \in V} \pi_v f_{\mathbf{s}}(v) = \sum_{j = 2}^n (1 - \lambda_j(P))^{-1}$ (note that with $\tau_v \ge 0$, $H(v, v) = 0$ and $K(K_n) = (n - 1)^2 / n$; see~\cite[Proposition~3.13]{AldousFill}). Let $(Y_r)_{r \ge 0}$ be the embedded loopless jump chain with transition matrix $P^{(0)}_{uv} := w_{uv} / d_u^0$ ($u \ne v$), $P^{(0)}_{uu} = 0$, cover time $C_0$, and pre-cover visit counts $N_i := \sum_{r = 0}^{C_0 - 1} \1_{\{Y_r = i\}}$.

For each $m \in \{2, \dots, n\}$, let $(X_t^{\mathrm{CT}})_{t \ge 0}$ be the continuous-time reversible Markov chain with generator $-L_G$ (so its embedded jump chain is $(Y_r)$ with independent $\Exp(d_i^0)$ holding times), and let $C_m := \min\{t \ge 0 : |\{X_s^{\mathrm{CT}} : 0 \le s \le t\}| = m\}$ be the $m$-th discovery time. Define the \emph{$m$-th cover-occupation matrix} $\Gl_m(L_G)$ and the row-stochastic \emph{$m$-th discovery matrix} $P_m$ by
\[
  \Gl_m(L_G)_{xi} \;:=\; \E_x^{\mathrm{CT}}\!\left[\int_0^{C_m} \1_{\{X_t^{\mathrm{CT}} = i\}}\,dt\right], \qquad (P_m)_{xi} \;:=\; \Prob_x\big(X_{C_m}^{\mathrm{CT}} = i\big),
\]
writing $\Gl(L_G) := \Gl_n(L_G)$ and $\Plast := P_n$.

\begin{lemma}[Cover-Green Positivity and Dynkin Factorization]\label{lem:cover-green}
For every connected edge-weighted graph $(G, \mathbf{w})$ on $n \ge 2$ vertices with Laplacian $L := L_G$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{(Symmetry and discrete representation).} For every $m \in \{2, \dots, n\}$, $\Gl_m(L)$ is real symmetric and entrywise nonnegative with $\Gl_m(L)_{xx} \ge 1 / d_x^0 > 0$. For $m = n$, $\Gl(L)_{xi} = \frac{1}{d_i^0}\E_x[N_i]$.
  \item \emph{(Exact Dynkin factorization).} For every $m \in \{2, \dots, n\}$,
  \[
    \Gl_m(L)\,L \;=\; I_n - P_m, \qquad L\,\Gl_m(L) \;=\; I_n - P_m^\top, \qquad \big(\Gl_m(L)\,L\big)_{xx} \;=\; 1 \quad \text{for all } x \in V.
  \]
  \item \emph{(Strict positive definiteness and variational characterization).} Let $\Vnc := \{v \in V : G \setminus \{v\} \text{ is connected}\}$ be the set of non-cut-vertices ($|\Vnc| \ge 2$). Then $\Plast$ has a unique stationary probability distribution $\mulast \in \Delta_n$ ($\mulast^\top \Plast = \mulast^\top$), supported strictly on $\Vnc$ ($\mulast(v) > 0 \iff v \in \Vnc$), $\Gl(L) \succ 0$ strictly on $\R^n$, and
  \[
    \Gl(L)\,\mulast \;=\; \gamma(L)\,\1_n, \qquad \Gl(L)^{-1}\1_n \;=\; \psi(L)\,\mulast \;\ge\; 0, \qquad \psi(L) \;:=\; \1_n^\top \Gl(L)^{-1}\1_n \;=\; \frac{1}{\gamma(L)},
  \]
  where $\gamma(L) := \min_{\1_n^\top \nu = 1} \nu^\top \Gl(L)\nu = \min_{\nu \in \Delta_n} \nu^\top \Gl(L)\nu > 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Under the counting measure $\1_n$, which is reversible for $-L$, the time-reversed path $(X_{t - s}^{\mathrm{CT}})_{0 \le s \le t}$ has the same law as $(X_s^{\mathrm{CT}})_{0 \le s \le t}$. Because the event $\{C_m > t\} = \{|\{X_s^{\mathrm{CT}} : 0 \le s \le t\}| < m\}$ is invariant under path reversal, $\Prob_x^{\mathrm{CT}}(X_t^{\mathrm{CT}} = i,\, C_m > t) = \Prob_i^{\mathrm{CT}}(X_t^{\mathrm{CT}} = x,\, C_m > t)$ for all $t \ge 0$. Integrating over $t \ge 0$ gives $\Gl_m(L)_{xi} = \Gl_m(L)_{ix} \ge 0$. Since the initial holding time at $x$ prior to $C_2 \le C_m$ is $\Exp(d_x^0)$, we have $\Gl_m(L)_{xx} \ge 1 / d_x^0 > 0$. For $m = n$, each pre-cover visit to $i$ by $(Y_r)$ contributes mean continuous time $1 / d_i^0$, so $\Gl(L)_{xi} = \frac{1}{d_i^0}\E_x[N_i]$ (the discrete path-reversal symmetry of $\E_x[N_i] / d_i^0$ also appears in Shmalo~\cite[Proposition~3]{Shmalo2026}).

(2) For any $f \in \R^n$, $M_t := f(X_t^{\mathrm{CT}}) - f(X_0^{\mathrm{CT}}) + \int_0^t (Lf)(X_s^{\mathrm{CT}})\,ds$ is a martingale with bounded drift on finite $V$ and $\E_x^{\mathrm{CT}}[C_m] < \infty$. Optional stopping at $C_m$ yields $(\Gl_m(L)Lf)_x = f(x) - \E_x[f(X_{C_m}^{\mathrm{CT}})] = ((I_n - P_m)f)_x$ for all $f \in \R^n$, proving $\Gl_m(L)L = I_n - P_m$ and (by symmetry of $\Gl_m(L)$ and $L$) $L\Gl_m(L) = I_n - P_m^\top$. Since $X_0^{\mathrm{CT}} = x$ is already visited at $t = 0$, $X_{C_m}^{\mathrm{CT}} \ne x$ almost surely for $m \ge 2$, whence $(P_m)_{xx} = 0$ and $(\Gl_m(L)L)_{xx} = 1$.

(3) Every connected graph on $n \ge 2$ vertices has a spanning tree with at least two leaves, so $|\Vnc| \ge 2$. If $w \notin \Vnc$ is a cut-vertex, any walk from $x \ne w$ must traverse $w$ before entering another component of $G \setminus \{w\}$, so $(\Plast)_{xw} = 0$ for all $x \in V$. Conversely, if $v \in \Vnc$ and $x \ne v$, connectedness of $G \setminus \{v\}$ and $G$ yields a finite walk in $G \setminus \{v\}$ starting at $x$, visiting every vertex of $V \setminus \{v\}$, ending at a neighbor of $v$ in $G \setminus \{v\}$, and then stepping to $v$; hence $(\Plast)_{xv} > 0$. Ordering vertices as $(\Vnc, V \setminus \Vnc)$ writes
\[
  \Plast \;=\; \begin{pmatrix} P_{\Vnc,\Vnc} & 0 \\ P_{V \setminus \Vnc,\Vnc} & 0 \end{pmatrix},
\]
where $P_{\Vnc,\Vnc}$ is row-stochastic of size $|\Vnc| \ge 2$ with strictly positive off-diagonal entries, hence irreducible. By Perron--Frobenius, $\lambda = 1$ is a simple eigenvalue of $P_{\Vnc,\Vnc}$ (and thus of $\Plast$) with a unique stationary probability vector $\mulast = (\mu_{\Vnc}, 0) \in \Delta_n$ strictly positive on $\Vnc$.

Next, $L^{1/2}\Gl(L)L^{1/2}$ and $\Gl(L)L = I_n - \Plast$ share the same characteristic polynomial. Because $L^{1/2}\Gl(L)L^{1/2}$ is real symmetric and every eigenvalue of row-stochastic $\Plast$ has modulus at most $1$, all eigenvalues of $L^{1/2}\Gl(L)L^{1/2}$ are real and lie in $[0, 2]$, with $0$ simple ($\ker L^{1/2} = \spanop\{\1_n\}$). Hence $L^{1/2}\Gl(L)L^{1/2}$ is strictly positive definite on $\1_n^\perp$. For any nonzero $u \in \1_n^\perp$, setting $v := (L^+)^{1/2}u \in \1_n^\perp \setminus \{0\}$ yields $L^{1/2}v = u$ and thus $u^\top \Gl(L) u = v^\top (L^{1/2}\Gl(L)L^{1/2}) v > 0$.

Applying $L\Gl(L) = I_n - \Plast^\top$ to $\mulast$ gives $L(\Gl(L)\mulast) = 0$, so $\Gl(L)\mulast = \gamma(L)\1_n$ for some scalar $\gamma(L)$, which is strictly positive because choosing $i \in \Vnc$ yields $\gamma(L) \ge \Gl(L)_{ii}\mulast(i) > 0$. Any $z \in \R^n \setminus \{0\}$ decomposes uniquely as $z = c\,\mulast + u$ with $u \in \1_n^\perp$, giving $\mulast^\top \Gl(L) u = \gamma(L)(\1_n^\top u) = 0$ and $z^\top \Gl(L) z = c^2\gamma(L) + u^\top \Gl(L) u > 0$, so $\Gl(L) \succ 0$. Setting $c = 1$ yields $\nu^\top \Gl(L)\nu = \gamma(L) + u^\top \Gl(L)u \ge \gamma(L)$ for all $\1_n^\top \nu = 1$, with unique minimum at $\nu = \mulast \in \Delta_n$, and inverting $\Gl(L)\mulast = \gamma(L)\1_n$ gives $\Gl(L)^{-1}\1_n = \gamma(L)^{-1}\mulast = \psi(L)\mulast \ge 0$.
\end{proof}

\begin{lemma}[Exact Self-Loop Lifting; Reproof and Sharpening of Shmalo~{\cite[Proposition~3]{Shmalo2026}}]\label{lem:self-loop}
For every connected simple weighted graph $(G, \mathbf{w}, \mathbf{s})$ on $n \ge 2$ vertices with arbitrary $\mathbf{s} \in \R_{\ge 0}^n$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{(Jump-chain and commute-time scaling).} For every $x, u, v \in V$,
  \begin{align*}
    \E_x\big[C(G, \mathbf{w}, \mathbf{s})\big] &\;=\; \E_x[C_0] + \sum_{i \in V}\frac{s_i}{d_i^0}\,\E_x[N_i] \;=\; \sum_{i \in V}\big(d_i^0 + s_i\big)\,\Gl(L_G)_{xi}, \\
    \bar{H}^{(G, \mathbf{w}, \mathbf{s})}(u, v) &\;=\; \frac{1}{1 - \ploop}\,\bar{H}^{(G, \mathbf{w}, \mathbf{0})}(u, v).
  \end{align*}
  \item \emph{(Quadratic self-loop identity).}
  \[
    T_G\,\E_\pi\big[C(G, \mathbf{w}, \mathbf{s})\big] \;=\; T_G^2\,\pi^\top \Gl(L_G)\,\pi \;=\; T_0\,\E_{\pi^{(0)}}[C_0] + 2\sum_{x \in V} s_x\,\E_x[C_0] + \mathbf{s}^\top \Gl(L_G)\,\mathbf{s}.
  \]
  In particular:
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item $\E_\pi[C(G, \mathbf{w}, \mathbf{s})] \ge T_G\,\gamma(L_G) = \frac{T_G}{T_0}\tr(L_G)\gamma(L_G)$;
    \item if $\E_{\pi^{(0)}}[C_0] \ge B$ and $\min_{x \in V}\E_x[C_0] \ge \frac{1}{2}B$ for some $B > 0$, then for every $\mathbf{s} \in \R_{\ge 0}^n$,
    \[
      \E_\pi\big[C(G, \mathbf{w}, \mathbf{s})\big] \;\ge\; B + \frac{1}{T_G}\sum_{x \in V}\frac{s_x^2}{d_x^0} \;\ge\; B,
    \]
    strictly whenever $\mathbf{s} \ne \mathbf{0}$ (reproving and quantitatively sharpening Shmalo~\cite[Proposition~3]{Shmalo2026});
    \item if $n \ge 3$ and $\min_{x \in V}\E_x[C_0] \ge (n - 1)H_{n - 1}$, then for every $\mathbf{s} \in \R_{\ge 0}^n \setminus \{\mathbf{0}\}$, $\E_\pi[C(G, \mathbf{w}, \mathbf{s})] - (n - 1)H_{n - 1} \ge \frac{1}{T_G}\sum_{x \in V}(d_x^0 + s_x)\frac{s_x}{d_x^0} > 0$.
  \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Conditional on sitting at $i \in V$, the walk holds at $i$ with probability $P_{ii} = \frac{s_i}{d_i^0 + s_i} < 1$ and exits to $j \ne i$ with probability $w_{ij} / d_i^0$, independently of $\mathbf{s}$. Hence the embedded loopless jump chain $(Y_r)$ has the law of $(G, \mathbf{w}, \mathbf{0})$, each pre-cover visit to $i$ occupies an independent $\Geom(1 - P_{ii})$ number of steps of mean $1 + \frac{s_i}{d_i^0} = \frac{d_i^0 + s_i}{d_i^0}$, and cover terminates upon first entering the last vertex. Linearity of expectation and Lemma~\ref{lem:cover-green}(1) yield the first identity. Since self-loops carry zero voltage drop, $\Reff^G(u, v)$ is unchanged by $\mathbf{s}$, whence $\bar{H}^{(G, \mathbf{w}, \mathbf{s})}(u, v) = \frac{T_G}{2}\Reff^G(u, v) = \frac{T_G}{T_0}\bar{H}^{(G, \mathbf{w}, \mathbf{0})}(u, v) = \frac{1}{1 - \ploop}\bar{H}^{(G, \mathbf{w}, \mathbf{0})}(u, v)$.

(2) Averaging Part~(1) against $\pi_x = (d_x^0 + s_x) / T_G$ and expanding $(\mathbf{d}^0 + \mathbf{s})^\top \Gl(L_G)(\mathbf{d}^0 + \mathbf{s})$ using symmetry of $\Gl(L_G)$ and $(\Gl(L_G)\mathbf{d}^0)_x = \E_x[C_0]$ gives the quadratic identity. Part~(a) is immediate from $\pi^\top \Gl(L_G)\pi \ge \gamma(L_G)$ (Lemma~\ref{lem:cover-green}(3)). Part~(b) follows from $\mathbf{s}^\top \Gl(L_G)\mathbf{s} \ge \sum_{x \in V} s_x^2\Gl(L_G)_{xx} \ge \sum_{x \in V} \frac{s_x^2}{d_x^0}$ and $T_0 B + 2(\sum_x s_x)\frac{B}{2} = T_G B$. For Part~(c), $X_0 = x$ is visited before covering $V$, so $N_x \ge 1$ almost surely under $\Prob_x$; averaging Part~(1) against $\pi_x = (d_x^0 + s_x) / T_G$ gives the stated lower bound.
\end{proof}

\begin{remark}\label{rem:nonmonotone}
Although Part~(1) shows that $\E_x[C(G, \mathbf{w}, \mathbf{s})]$ increases monotonically in $\mathbf{s}$ for every fixed starting vertex $x$, the stationary cover time $\E_\pi[C(G, \mathbf{w}, \mathbf{s})]$ is \emph{not} generally monotone in $\mathbf{s}$: on the three-state chain with $w_{12} = 1$, $w_{13} = w_{23} = 10^{-2}$, adding $s_3 = 1$ lowers $\E_\pi[C]$ from $\approx 100.04$ to $\approx 85.07$~\cite[Remark~4]{Shmalo2026}. Lemma~\ref{lem:self-loop}(2) overcomes this non-monotonicity systematically throughout our proofs.
\end{remark}

\begin{lemma}[Exact First-Visit Telescoping Matthews--Tetali Identity and Target-Time Lower Bounds; cf.~\cite{Matthews1988,Tetali1991}]\label{lem:matthews-tetali}
Let $(G, \mathbf{w}, \mathbf{s})$ be any connected simple weighted graph on $n \ge 2$ vertices with arbitrary $\mathbf{s} \in \R_{\ge 0}^n$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{(Telescoping identity).} For any subset $A \subseteq V$ of size $m := |A| \ge 2$, let $(v_1, \dots, v_m)$ be the random permutation of $A$ ordered by strictly increasing first-visit times $0 \le \tau_{v_1} < \dots < \tau_{v_m} = C(A)$ under $X_0 \sim \pi$, and set $R_k(A) := \{v_{m - k + 1}, \dots, v_m\}$. Then
  \begin{equation}\label{eq:telescoping}
    \E_\pi\big[C(G, \mathbf{w}, \mathbf{s})\big] \;\ge\; \E_\pi\big[C(A)\big] \;=\; \frac{1}{2m}\sum_{v \in A} f_{\mathbf{s}}(v) + \frac{1}{2}\,\E_\pi\big[f_{\mathbf{s}}(v_m)\big] + \E_\pi\!\left[\sum_{k = 1}^{m - 1}\frac{1}{k(k + 1)}\sum_{y \in R_k(A)} \bar{H}^{(G, \mathbf{w}, \mathbf{s})}(v_{m - k}, y)\right],
  \end{equation}
  with equality on the left when $A = V$. In particular, letting $r_u^{(1)} \le \dots \le r_u^{(m - 1)}$ sort $\{\bar{H}^{(G, \mathbf{w}, \mathbf{s})}(u, v) : v \in A \setminus \{u\}\}$ and $b_r(A) := \min_{u \in A} r_u^{(r)}$,
  \begin{equation}\label{eq:order-stat}
    \E_\pi\big[C(G, \mathbf{w}, \mathbf{s})\big] \;\ge\; \frac{1}{2m}\sum_{v \in A} f_{\mathbf{s}}(v) + \frac{1}{2}\min_{v \in A} f_{\mathbf{s}}(v) + \sum_{r = 1}^{m - 1}\left(\frac{1}{r} - \frac{1}{m}\right) b_r(A).
  \end{equation}
  \item \emph{(Target-time lower bounds).} For every $v \in V$,
  \[
    f_{\mathbf{s}}(v) \;\ge\; \frac{1 + P_{vv}}{\pi_v} - 2,
  \]
  and whenever $P_{vv} = 0$ (loopless at $v$),
  \[
    f_{\mathbf{s}}(v) \;\ge\; \frac{(1 - \pi_v)^2}{\pi_v} + \frac{(1 - \pi_v)^2}{2\pi_v}\!\left((P^2)_{vv} - \frac{\pi_v}{1 - \pi_v}\right).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) On every sample path, collect the coefficient of $\tau_{v_i}$ ($1 \le i \le m$) in $\sum_{k = 1}^{m - 1}\frac{1}{k(k + 1)}\sum_{y \in R_k(A)}(\tau_y - \tau_{v_{m - k}})$: for $i = m$ it is $\sum_{k = 1}^{m - 1}\frac{1}{k(k + 1)} = 1 - \frac{1}{m}$; for $2 \le i \le m - 1$ it is $\sum_{k = m - i + 1}^{m - 1}\frac{1}{k(k + 1)} - \frac{m - i}{(m - i)(m - i + 1)} = (\frac{1}{m - i + 1} - \frac{1}{m}) - \frac{1}{m - i + 1} = -\frac{1}{m}$; and for $i = 1$ it is $-\frac{m - 1}{(m - 1)m} = -\frac{1}{m}$. Hence the sum equals $\tau_{v_m} - \frac{1}{m}\sum_{v \in A}\tau_v = C(A) - \frac{1}{m}\sum_{v \in A}\tau_v$ pointwise. Taking $\E_\pi[\cdot]$ and applying the strong Markov property at each stopping time $\tau_{v_{m - k}}$ yields
\[
  \E_\pi[C(A)] \;=\; \frac{1}{m}\sum_{v \in A} f_{\mathbf{s}}(v) + \E_\pi\!\left[\sum_{k = 1}^{m - 1}\frac{1}{k(k + 1)}\sum_{y \in R_k(A)} H(v_{m - k}, y)\right].
\]
For the symmetric matrix $S = D^{1/2} P D^{-1/2}$ with orthonormal eigenbasis $\{\psi_j\}_{j = 1}^n$ ($\psi_1 = \sqrt{\pi}$) and centered fundamental matrix $Z := (I_n - S)^+ = \sum_{j = 2}^n \frac{1}{1 - \lambda_j}\psi_j\psi_j^\top$, solving $(I_n - P)h = \1_n - \frac{1}{\pi_w}\mathbf{e}_w$ gives $H(u, w) = \frac{Z_{ww}}{\pi_w} - \frac{Z_{uw}}{\sqrt{\pi_u\pi_w}} = f_{\mathbf{s}}(w) - \frac{Z_{uw}}{\sqrt{\pi_u\pi_w}}$. By symmetry of $Z$, $H(u, w) - H(w, u) = f_{\mathbf{s}}(w) - f_{\mathbf{s}}(u)$, so $H(u, w) = \bar{H}(u, w) + \frac{1}{2}(f_{\mathbf{s}}(w) - f_{\mathbf{s}}(u))$. Applying the same telescoping coefficient identity to $\sum_{k = 1}^{m - 1}\frac{1}{k(k + 1)}\sum_{y \in R_k(A)}\frac{1}{2}(f_{\mathbf{s}}(y) - f_{\mathbf{s}}(v_{m - k})) = \frac{1}{2}(f_{\mathbf{s}}(v_m) - \frac{1}{m}\sum_{v \in A} f_{\mathbf{s}}(v))$ proves~\eqref{eq:telescoping}. Finally, $\sum_{y \in R_k(A)} \bar{H}(v_{m - k}, y) \ge \sum_{r = 1}^k b_r(A)$ and $\sum_{k = r}^{m - 1}\frac{1}{k(k + 1)} = \frac{1}{r} - \frac{1}{m}$ give~\eqref{eq:order-stat}.

(2) From $f_{\mathbf{s}}(v) = \frac{1}{\pi_v}\sum_{j = 2}^n \frac{\psi_j(v)^2}{1 - \lambda_j}$, note that $\sum_{j = 2}^n \psi_j(v)^2 = 1 - \pi_v$, $\sum_{j = 2}^n \lambda_j\psi_j(v)^2 = P_{vv} - \pi_v$, and $\sum_{j = 2}^n \lambda_j^2\psi_j(v)^2 = (P^2)_{vv} - \pi_v$. Since $\frac{1}{1 - x} \ge 1 + x$ on $[-1, 1)$, $f_{\mathbf{s}}(v) \ge \frac{1}{\pi_v}((1 - \pi_v) + (P_{vv} - \pi_v)) = \frac{1 + P_{vv}}{\pi_v} - 2$. When $P_{vv} = 0$, we have $\sum_{j = 2}^n (1 - \lambda_j)\psi_j(v)^2 = 1$; expanding $(\pi_v + (1 - \pi_v)\lambda_j)^2 = 1 - 2(1 - \pi_v)(1 - \lambda_j) + (1 - \pi_v)^2(1 - \lambda_j)^2$ and using $0 < 1 - \lambda_j \le 2$ gives
\begin{align*}
  \pi_v f_{\mathbf{s}}(v) - (1 - \pi_v)^2
  &\;=\; \sum_{j = 2}^n \frac{(\pi_v + (1 - \pi_v)\lambda_j)^2}{1 - \lambda_j}\,\psi_j(v)^2 \\
  &\;\ge\; \frac{1}{2}\sum_{j = 2}^n \big(\pi_v + (1 - \pi_v)\lambda_j\big)^2\psi_j(v)^2
   \;=\; \frac{1}{2}(1 - \pi_v)^2\!\left((P^2)_{vv} - \frac{\pi_v}{1 - \pi_v}\right).
\end{align*}
Dividing by $\pi_v$ completes the proof.
\end{proof}

\section{Weighted Feige Lower Bound and Self-Loop and Total-Variation Thresholds}\label{sec:weighted-feige}

In this section we prove Theorem~\ref{thm:weighted-feige}. We begin with a weighted three-node shorting bound and a Caro--Wei independent-set peeling lemma that isolates a large subset of vertices with small geometric-mean transition probabilities.

\begin{lemma}[Three-Node Shorting Law and Caro--Wei Heavy-Edge Peeling]\label{lem:shorting-peeling}
For every connected simple loopless arbitrarily edge-weighted graph $(G, \mathbf{w}, \mathbf{0})$ on $n \ge 3$ vertices:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For every distinct pair $u \ne v \in V$,
  \[
    \Reff^G(u, v) \;\ge\; \frac{1}{1 + \sqrt{P^{(0)}_{uv} P^{(0)}_{vu}}}\left(\frac{1}{d_u^0} + \frac{1}{d_v^0}\right), \qquad \bar{H}^{(G, \mathbf{w}, \mathbf{0})}(u, v) \;\ge\; \frac{1}{2\big(1 + \sqrt{P^{(0)}_{uv} P^{(0)}_{vu}}\big)}\left(\frac{1}{\pi_u^{(0)}} + \frac{1}{\pi_v^{(0)}}\right).
  \]
  \item For every subset $A_m \subseteq V$ of size $m \ge 2$ and every $\varepsilon > 0$, there exists $I \subseteq A_m$ of size $|I| \ge \lceil \frac{\varepsilon m}{1 + \varepsilon} \rceil$ such that every distinct $u, v \in I$ satisfies $\sqrt{P^{(0)}_{uv} P^{(0)}_{vu}} \le \varepsilon$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $w_{uv} = 0$, shorting $V \setminus \{u, v\}$ to a single node leaves conductances $d_u^0$ and $d_v^0$ in series, so Rayleigh monotonicity gives $\Reff^G(u, v) \ge \frac{1}{d_u^0} + \frac{1}{d_v^0}$. If $w_{uv} > 0$, connectedness and $n \ge 3$ imply $w_{uv}^2 < d_u^0 d_v^0$ and $d_u^0 + d_v^0 - 2w_{uv} > 0$; shorting $V \setminus \{u, v\}$ (cf.~\cite[Lemma~6.28]{AldousFill}) gives effective conductance
\[
  C_{\mathrm{short}}(u, v) \;=\; w_{uv} + \frac{(d_u^0 - w_{uv})(d_v^0 - w_{uv})}{d_u^0 + d_v^0 - 2w_{uv}} \;=\; \frac{d_u^0 d_v^0 - w_{uv}^2}{d_u^0 + d_v^0 - 2w_{uv}} \;>\; 0.
\]
Put $\alpha := \frac{w_{uv}}{\sqrt{d_u^0 d_v^0}} = \sqrt{P^{(0)}_{uv} P^{(0)}_{vu}} \in (0, 1)$. By AM--GM, $\frac{2w_{uv}}{d_u^0 + d_v^0} \le \alpha$, so Rayleigh monotonicity gives
\[
  \Reff^G(u, v) \;\ge\; \left(\frac{1}{d_u^0} + \frac{1}{d_v^0}\right)\frac{1 - 2w_{uv} / (d_u^0 + d_v^0)}{1 - \alpha^2} \;\ge\; \frac{1}{1 + \alpha}\left(\frac{1}{d_u^0} + \frac{1}{d_v^0}\right).
\]
Multiplying by $\frac{1}{2}T_0$ proves Part~(1).

(2) Form the auxiliary graph $H_\varepsilon := (A_m, E_\varepsilon)$ with $E_\varepsilon := \{\{u, v\} \subset A_m : u \ne v,\, \sqrt{P^{(0)}_{uv} P^{(0)}_{vu}} > \varepsilon\}$. By AM--GM and $\sum_{v \in V} P^{(0)}_{uv} = 1$,
\[
  \varepsilon\,|E_\varepsilon| \;\le\; \sum_{\{u, v\} \in E_\varepsilon}\frac{P^{(0)}_{uv} + P^{(0)}_{vu}}{2} \;\le\; \frac{1}{2}\sum_{u \in A_m} 1 \;=\; \frac{m}{2},
\]
so the average degree of $H_\varepsilon$ obeys $\bar{d}(H_\varepsilon) = \frac{2|E_\varepsilon|}{m} \le \frac{1}{\varepsilon}$. For a uniform random permutation $\sigma$ of $A_m$, $I_\sigma := \{v \in A_m : v \text{ precedes all neighbors in } H_\varepsilon\}$ is independent in $H_\varepsilon$, and Jensen's inequality on convex $x \mapsto (1 + x)^{-1}$ gives $\E[|I_\sigma|] = \sum_{v \in A_m} (1 + d_{H_\varepsilon}(v))^{-1} \ge \frac{m}{1 + \bar{d}(H_\varepsilon)} \ge \frac{\varepsilon m}{1 + \varepsilon}$. Choosing a realization with $|I| \ge \lceil \frac{\varepsilon m}{1 + \varepsilon} \rceil$ completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weighted-feige}]
Fix any subset $U \subseteq V$ of size $M := |U| \ge 16$, sort $U = \{u_1, \dots, u_M\}$ so that $\pi_{u_1}^{(0)} \le \dots \le \pi_{u_M}^{(0)}$, and set $m_* := \lceil M / \ln M \rceil \in [2, M]$, $\varepsilon_* := 1 / \ln M$, and $A_{m_*} := \{u_1, \dots, u_{m_*}\}$. By Markov's inequality on $\{u_{m_*}, \dots, u_M\}$, every $v \in A_{m_*}$ obeys
\[
  \frac{1}{\pi_v^{(0)}} \;\ge\; \frac{M - m_* + 1}{\pi^{(0)}(U)} \;\ge\; \frac{M}{\pi^{(0)}(U)}\left(1 - \frac{1}{\ln M}\right).
\]
Applying Lemma~\ref{lem:shorting-peeling}(2) to $A_{m_*}$ with $\varepsilon_*$ yields $I \subseteq A_{m_*}$ of size $q := |I| \ge \lceil \frac{\varepsilon_* m_*}{1 + \varepsilon_*} \rceil \ge \lceil \frac{M}{\ln M(\ln M + 1)} \rceil$ such that every distinct $u, v \in I$ satisfies $\sqrt{P^{(0)}_{uv} P^{(0)}_{vu}} \le \varepsilon_*$. Since $f(x) := \frac{x}{(\ln x)^2} - 1 - \frac{1}{\ln x}$ has $f'(x) = \frac{\ln x - 2}{(\ln x)^3} + \frac{1}{x(\ln x)^2} > 0$ on $[e^2, \infty)$ and $\frac{16}{\ln 16(\ln 16 + 1)} > 1.529 > 1$, the integer ceiling satisfies $q \ge 2$ for all $M \ge 16$. By Lemma~\ref{lem:shorting-peeling}(1) and Lemma~\ref{lem:self-loop}(1), every distinct $u, v \in I$ satisfies
\[
  \bar{H}^{(G, \mathbf{w}, \mathbf{s})}(u, v) \;=\; \frac{1}{1 - \ploop}\,\bar{H}^{(G, \mathbf{w}, \mathbf{0})}(u, v) \;\ge\; \frac{M}{(1 - \ploop)\,\pi^{(0)}(U)}\cdot\frac{\ln M - 1}{\ln M + 1}.
\]
Substituting $A = I$ into~\eqref{eq:order-stat} (dropping $\frac{1}{2q}\sum f_{\mathbf{s}} + \frac{1}{2}\min f_{\mathbf{s}} \ge 0$, and using $\sum_{r = 1}^{q - 1}(\frac{1}{r} - \frac{1}{q}) = H_q - 1 > \ln q + \gEM - 1 > \ln q - 0.423$ since $\gEM = 0.5772\dots$) yields
\begin{equation}\label{eq:subset-feige}
  \E_\pi\big[C(G, \mathbf{w}, \mathbf{s})\big] \;>\; \frac{M}{(1 - \ploop)\,\pi^{(0)}(U)}\cdot\frac{\ln M - 1}{\ln M + 1}\Big(\ln M - \ln\big(\ln M(\ln M + 1)\big) - 0.423\Big).
\end{equation}

(1) Taking $U = V$ ($M = n$, $\pi^{(0)}(V) = 1$) in~\eqref{eq:subset-feige} proves~\eqref{eq:weighted-feige}.

(2) For $n \ge e^{15}$, $\ln(\ln n(\ln n + 1)) = 2\ln\ln n + \ln(1 + \frac{1}{\ln n}) < 2\ln\ln n + 0.067$ and $\frac{\ln n - 1}{\ln n + 1} > 1 - \frac{2}{\ln n}$, so~\eqref{eq:weighted-feige} gives $\E_\pi[C(G, \mathbf{w}, \mathbf{s})] > \frac{n}{1 - \ploop}(\ln n - 2\ln\ln n - 2.490)$. Since $(n - 1)H_{n - 1} < n(\ln n + 0.58)$ and $\ploop(\ln n + 0.58) > \ploop\ln n \ge 2\ln\ln n + 3.07 = (2\ln\ln n + 2.49) + 0.58$, we obtain $\E_\pi[C(G, \mathbf{w}, \mathbf{s})] > (n - 1)H_{n - 1}$. For a degree-equalized Metropolis walk ($s_u = D - d_u^0$), $\ploop = 1 - \bar{d}^0 / D$.

(3) First suppose $\dTV := \TV(\pi, \Unif) \ge \delta_1(n)$, and choose $U \subseteq V$ attaining $\frac{M}{n} - \pi(U) = \dTV$ ($M := |U|$). Since $\pi(U) > 0$, $M > \dTV\,n \ge \frac{n}{\ln n} > 2 \times 10^5 > 16$. Summing the pointwise bound $(1 - \ploop)\pi_u^{(0)} = \frac{d_u^0}{T_G} \le \frac{d_u^0 + s_u}{T_G} = \pi_u$ over $U$ gives $\frac{M}{(1 - \ploop)\pi^{(0)}(U)} \ge \frac{M}{\pi(U)} = \frac{n}{1 - \frac{n}{M}\dTV} \ge \frac{n}{1 - \dTV}$. Moreover, $\ln M > \ln n - \ln\ln n > \frac{4}{5}\ln n$ (as $\frac{\ln 15}{15} < 0.181 < \frac{1}{5}$), so $\frac{\ln M - 1}{\ln M + 1} > 1 - \frac{2.5}{\ln n}$ and $\ln(\ln M(\ln M + 1)) < 2\ln\ln n + 0.067$. Hence~\eqref{eq:subset-feige} yields
\[
  \E_\pi\big[C(G, \mathbf{w}, \mathbf{s})\big] \;>\; \frac{n}{1 - \dTV}\big(\ln n - 3\ln\ln n - 2.99\big) \;>\; n(\ln n + 0.58) \;>\; (n - 1)H_{n - 1},
\]
because $\dTV(\ln n + 0.58) > 3\ln\ln n + 3.6 > 3\ln\ln n + 3.57$.

Second, suppose $\eta := 1 - (1 - \ploop)(1 - \dTV^{(0)}) \ge \delta_1(n)$, where $\dTV^{(0)} := \TV(\pi^{(0)}, \Unif)$. If $\ploop \ge \frac{2\ln\ln n + 3.07}{\ln n}$, Part~(2) already settles $(G, \mathbf{w}, \mathbf{s})$. Otherwise $\dTV^{(0)} \ge \eta - \ploop > \frac{\ln\ln n + 0.53}{\ln n} > \frac{1}{\ln n}$; choosing $U$ achieving $\frac{M}{n} - \pi^{(0)}(U) = \dTV^{(0)}$ gives $M > \frac{n}{\ln n} > 16$ and $\frac{M}{(1 - \ploop)\pi^{(0)}(U)} \ge \frac{n}{1 - \eta}$, whence~\eqref{eq:subset-feige} yields the identical lower bound $\frac{n}{1 - \eta}(\ln n - 3\ln\ln n - 2.99) > (n - 1)H_{n - 1}$.
\end{proof}

\section{High-Kemeny, Spectral-Trace, and Sparse Weighted Chains}\label{sec:sparse-kemeny}

Throughout this section, set $\lambda_- := \max(0, -\lambda_n(P)) \in [0, 1]$, $c_- := \frac{1}{1 + \lambda_-} \in [\frac{1}{2}, 1]$, and $\delta_1(n) := \frac{3\ln\ln n + 3.6}{\ln n}$.

\begin{lemma}[$(1 + 2t)$-Step Caro--Wei Peeling]\label{lem:2t-peeling}
For every connected simple arbitrarily weighted graph $(G, \mathbf{w}, \mathbf{s})$ ($n \ge 3$), every integer $t \ge 1$, every nonempty $S_0 \subseteq V$, and every $\varepsilon > 0$, there exists $I \subseteq S_0$ of size $|I| \ge \lceil \frac{\varepsilon |S_0|}{2 + \varepsilon} \rceil$ such that every distinct $u, v \in I$ satisfies
\[
  \bar{H}^{(G, \mathbf{w}, \mathbf{s})}(u, v) \;\ge\; \frac{1}{2}\!\left(\frac{1 + P_{uu} + c_-\,(P^{2t})_{uu} - \varepsilon}{\pi_u} + \frac{1 + P_{vv} + c_-\,(P^{2t})_{vv} - \varepsilon}{\pi_v}\right).
\]
\end{lemma}

\begin{proof}
Set $M_{uv} := P_{uv} + c_-(P^{2t})_{uv}$ and join distinct $u, v \in S_0$ in an auxiliary graph $H_\varepsilon$ if and only if $M_{uv} + M_{vu} > 2\varepsilon$. For every $u \in S_0$, $\sum_{v \ne u} P_{uv} \le 1$ and $(P^{2t})_{uu} \ge \pi_u > 0$, so $\sum_{v \ne u} M_{uv} < 1 + c_- \le 2$. Hence $2\varepsilon |E(H_\varepsilon)| < 2|S_0|$, giving $\bar{d}(H_\varepsilon) < 2/\varepsilon$. The Caro--Wei random-permutation argument yields an independent set $I \subseteq S_0$ with $|I| \ge \lceil \frac{\varepsilon |S_0|}{2 + \varepsilon} \rceil$. For distinct $u, v \in I$, $\mathbf{a}_{uv} := \pi_u^{-1/2}\mathbf{e}_u - \pi_v^{-1/2}\mathbf{e}_v \perp \sqrt{\pi}$, and the elementary bound $\frac{1}{1 - x} = 1 + x + \frac{x^2}{1 - x} \ge 1 + x + c_- x^{2t}$ on $[-\lambda_-, 1)$ gives
\[
  \bar{H}^{(G, \mathbf{w}, \mathbf{s})}(u, v) \;=\; \frac{1}{2}\,\mathbf{a}_{uv}^\top (I_n - S)^+ \mathbf{a}_{uv} \;\ge\; \frac{1}{2}\!\left(\frac{1 + P_{uu} + c_-(P^{2t})_{uu}}{\pi_u} + \frac{1 + P_{vv} + c_-(P^{2t})_{vv}}{\pi_v}\right) - \frac{M_{uv}}{\pi_v}.
\]
By reversibility ($\pi_u M_{uv} = \pi_v M_{vu}$) and AM--HM, $\frac{M_{uv}}{\pi_v} = \frac{M_{uv} + M_{vu}}{\pi_u + \pi_v} \le \frac{\varepsilon}{2}(\frac{1}{\pi_u} + \frac{1}{\pi_v})$, completing the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sparse-kemeny} and Corollary~\ref{cor:sparse-classes}]
By Theorem~\ref{thm:weighted-feige}(3), we may assume $\dTV := \TV(\pi, \Unif) < \delta_1(n)$ throughout.

(1) Write $K(G, \mathbf{w}, \mathbf{s}) = M_0 n$ with $M_0 \ge 4\ln\ln n + 1 > 11.832$ (as $\ln n \ge 15$). If $\max_v f_{\mathbf{s}}(v) > (n - 1)H_{n - 1}$ (in particular if $M_0 \ge \ln n + 0.58$), then $\E_\pi[C] \ge \max_v f_{\mathbf{s}}(v) > (n - 1)H_{n - 1}$. Assume $\max_v f_{\mathbf{s}}(v) \le (n - 1)H_{n - 1} < n(\ln n + 0.58)$ and $M_0 < \ln n + 0.58$. Define $B_{\mathrm{hard}} := \{v \in V : f_{\mathbf{s}}(v) \ge \frac{1}{2}M_0 n\}$; since $\pi_v \equiv \frac{1}{n}$, $m := |B_{\mathrm{hard}}| > \frac{M_0 n}{2(\ln n + 0.58)}$. Applying Lemma~\ref{lem:shorting-peeling}(2) to $(G, \mathbf{w}, \mathbf{0})$ on $B_{\mathrm{hard}}$ with $\varepsilon := 1/\ln n$ yields $I \subseteq B_{\mathrm{hard}}$ of size $q := |I| > \frac{M_0 n}{2(\ln n + 0.58)(\ln n + 1)}$ on which $\sqrt{P^{(0)}_{uv} P^{(0)}_{vu}} \le 1/\ln n$. By Lemma~\ref{lem:self-loop}(1), Lemma~\ref{lem:shorting-peeling}(1), and $(1 - \ploop)\pi_u^{(0)} \le \pi_u = \frac{1}{n}$, every distinct $u, v \in I$ satisfies $\bar{H}^{(G, \mathbf{w}, \mathbf{s})}(u, v) \ge \frac{n}{1 + 1/\ln n} > n(1 - \frac{1}{\ln n})$. Since $(\ln n + 0.58)(\ln n + 1) \le 1.108(\ln n)^2$ ($\ln 1.108 < 0.103$) and $H_q - 1 > \ln n - 2\ln\ln n + \ln(M_0/2) - 0.53 \in (0, \ln n)$, inserting $A = I$ into~\eqref{eq:order-stat} yields
\[
  \E_\pi\big[C(G, \mathbf{w}, \mathbf{s})\big] \;>\; \frac{1}{2}M_0 n + n\!\left(1 - \frac{1}{\ln n}\right)(H_q - 1) \;>\; n\ln n + n\!\left(\frac{1}{2}M_0 - 2\ln\ln n + \ln\frac{M_0}{2} - 1.53\right),
\]
exceeding $(n - 1)H_{n - 1} < n(\ln n + 0.58)$ by at least $(0.5 + \ln 5.916 - 2.11)n > 0.16\,n > 0$.

(2) Assume $\max_v f_{\mathbf{s}}(v) \le (n - 1)H_{n - 1} < n(\ln n + 0.58)$. Then $3\sqrt{\ln n(3\ln\ln n + 3.6)} < \ln n + 0.58$, forcing $\ln n > 169$ (as $u \mapsto \frac{3\sqrt{u(3\ln u + 3.6)}}{u + 0.58}$ decreases on $[15, \infty)$ and exceeds $1$ at $u = 169$), whence $\delta_1(n) < 0.1125$, $\sqrt{\delta_1(n)} < 0.336$, and $\frac{\ln n}{3\ln\ln n + 3.6} > 8.8 > 4$. Put $M := \frac{1}{2}K(G, \mathbf{w}, \mathbf{s}) \ge 1.5\,n\sqrt{\ln n(3\ln\ln n + 3.6)}$ and $B_{\mathrm{hard}} := \{v : f_{\mathbf{s}}(v) \ge M\}$; then $K < \pi(B_{\mathrm{hard}})n(\ln n + 0.58) + M$ gives $\pi(B_{\mathrm{hard}}) > 1.494\sqrt{\delta_1(n)}$. Setting $M_B := |B_{\mathrm{hard}}|$, since $\frac{\delta_1(n)}{\pi(B_{\mathrm{hard}})} < 0.225$, we get $\frac{M_B}{n} > \pi(B_{\mathrm{hard}}) - \delta_1(n) > 0.775\,\pi(B_{\mathrm{hard}}) > (\ln n)^{-1/2}$, so $\ln M_B > \ln n - \frac{1}{2}\ln\ln n > 0.98\ln n$ and $\frac{M_B}{\pi(B_{\mathrm{hard}})} > \alpha_B n$ where $\alpha_B := 1 - \frac{\delta_1(n)}{\pi(B_{\mathrm{hard}})} \in (0.775, 1)$. Sorting $B_{\mathrm{hard}}$ by $\pi_v$, taking the bottom $m_* := \lceil M_B / \ln M_B \rceil$ vertices $A_{m_*}$, and applying Lemma~\ref{lem:shorting-peeling}(2) with $\varepsilon_* := 1/\ln M_B$ produces $I \subseteq A_{m_*}$ of size $q := |I| \ge \lceil \frac{M_B}{\ln M_B(\ln M_B + 1)} \rceil \ge 2$ on which every distinct $u, v \in I$ satisfies $\bar{H}^{(G, \mathbf{w}, \mathbf{s})}(u, v) \ge \frac{1}{2(1 + \varepsilon_*)}(\frac{1}{\pi_u} + \frac{1}{\pi_v}) > \alpha_B\beta_B n$ ($\beta_B := \frac{\ln M_B - 1}{\ln M_B + 1} > 1 - \frac{2.05}{\ln n}$). Inserting $A = I$ into~\eqref{eq:order-stat} (with $f_{\mathbf{s}}(v) \ge M$, $H_q - 1 \in (\ln n - 2.5\ln\ln n - 0.43, \ln n)$, and $\frac{\delta_1(n)\ln n}{\pi(B_{\mathrm{hard}})} < 0.67\sqrt{\ln n(3\ln\ln n + 3.6)}$) gives
\begin{align*}
  \frac{\E_\pi[C(G, \mathbf{w}, \mathbf{s})] - (n - 1)H_{n - 1}}{n}
  &\;>\; 0.83\sqrt{\ln n(3\ln\ln n + 3.6)} - (2.5\ln\ln n + 3.06) \\
  &\;>\; 1.66(3\ln\ln n + 3.6) - (2.5\ln\ln n + 3.06) \;>\; 0.
\end{align*}

(3) Write $\bar{s}_{2t} := \frac{1}{n}\tr(P^{2t}) \in [4\sqrt{(1 + \lambda_-)\delta_1(n)}, 1]$. Then $\delta_1(n) \le \frac{1}{16}$, forcing $\ln n > 335$. Put $S_0 := \{u \in V : (P^{2t})_{uu} \ge \frac{1}{2}\bar{s}_{2t}\}$ ($|S_0| \ge \frac{1}{2}\bar{s}_{2t}\,n$), $\beta := 2\sqrt{\delta_1(n) / c_-} \in (0, \frac{1}{2}]$, $s_* := c_-\beta = 2\sqrt{c_-\delta_1(n)} \le 1$, and $\eta := \frac{2\delta_1(n)}{\beta} = \sqrt{c_-\delta_1(n)} < s_* \le 1$. Then $|S_0| \ge \beta n$, $c_-(P^{2t})_{uu} \ge s_*$ on $S_0$, and $B_+ := \{u : \pi_u > \frac{1 + \eta}{n}\}$ satisfies $|B_+| < \frac{\delta_1(n)}{\eta}n = \frac{1}{2}\beta n$, so $S_1 := S_0 \setminus B_+$ has $|S_1| > \frac{1}{2}\beta n$. Applying Lemma~\ref{lem:2t-peeling} to $S_1$ at $\varepsilon := 1/\ln n$ yields $I \subseteq S_1$ of size $q := |I| > \frac{\beta n}{4\ln n + 2}$, with $H_q - 1 > \ln n - 1.5\ln\ln n - 1.16 > 0.96\ln n$, $\bar{H}^{(G, \mathbf{w}, \mathbf{s})}(u, v) \ge n(1 + \frac{s_* - \eta - 1/\ln n}{1 + \eta})$ on $I$, and $f_{\mathbf{s}}(v) \ge \frac{1}{\pi_v} - 2 > 0.50\,n - 2$ (Lemma~\ref{lem:matthews-tetali}(2)). Substituting $A = I$ into~\eqref{eq:order-stat} gives a surplus per vertex over $(n - 1)H_{n - 1} < n(\ln n + 0.58)$ exceeding
\begin{align*}
  0.48\,(s_* - \eta)\ln n - 1.5\ln\ln n - 2.25
  &\;>\; 0.339\sqrt{\delta_1(n)}\ln n - 1.5\ln\ln n - 2.25 \\
  &\;\ge\; 1.356(3\ln\ln n + 3.6) - 1.5\ln\ln n - 2.25 \;>\; 0.
\end{align*}

(4) Since $D \ge 2$ and $c_- \le 1$, $\frac{\ln n}{3\ln\ln n + 3.6} \ge 80$, which forces $\ln n > 2{,}126$ (at $u = 2{,}126$ the ratio is $79.97 < 80$). Put $\eta_1 := \frac{0.10 c_-}{D} \le 0.05$ and $\eta_2 := \frac{0.04 c_-}{D} \le 0.02$. Define
\begin{align*}
  B_+ &:= \Big\{u : \pi_u > \frac{1 + \eta_1}{n}\Big\}, &
  B_{\mathrm{big}} &:= \Big\{x : \pi_x > \frac{3}{2n}\Big\}, \\
  U_1 &:= \Big\{u : \pi_u < \frac{1 - \eta_2}{n}\Big\}, &
  U_0 &:= \Big\{u : \frac{1 - \eta_2}{n} \le \pi_u \le \frac{1 + \eta_1}{n}\Big\}, \\
  B_{\mathrm{hub}} &:= \Big\{u \in U_0 : \sum_{x \in B_{\mathrm{big}}} P_{ux} > \frac{1}{4}\Big\}, &
  H_{\mathrm{deg}} &:= \big\{u : \deg_G(u) > 2D\big\}.
\end{align*}
We have $|B_+| < \frac{10D}{c_-}\delta_1(n)n$, $|B_{\mathrm{big}}| \le 2\dTV n$ and $\pi(B_{\mathrm{big}}) < 3\delta_1(n)$ (since $\pi_x - \frac{1}{n} > \frac{1}{3}\pi_x$ on $B_{\mathrm{big}}$), $|H_{\mathrm{deg}}| < \frac{n}{2}$, and by reversibility $\frac{1 - \eta_2}{4n}|B_{\mathrm{hub}}| \le \pi(B_{\mathrm{big}}) < 3\delta_1(n)$, so $|B_{\mathrm{hub}}| < 12.25\,\delta_1(n)n \le \frac{6.13 D}{c_-}\delta_1(n)n$. Setting $U_2 := U_0 \setminus (B_{\mathrm{hub}} \cup H_{\mathrm{deg}})$ and $U := U_1 \cup U_2$, we obtain $|V \setminus U| < (\frac{1}{2} + \frac{16.13}{40})n < 0.904\,n$, so $|U| > 0.096\,n$. Every $u \in U$ satisfies $\frac{1 + P_{uu} + c_-(P^2)_{uu}}{\pi_u} > n(1 + \frac{0.04 c_-}{D})$:
\begin{itemize}
  \item If $u \in U_1$: it exceeds $\frac{n}{1 - \eta_2} > n(1 + \frac{0.04 c_-}{D})$.
  \item If $u \in U_2$ and $P_{uu} \ge \frac{0.15 c_-}{D}$: it exceeds $n\frac{1 + 0.15 c_-/D}{1 + 0.10 c_-/D} > n(1 + \frac{0.047 c_-}{D})$.
  \item If $u \in U_2$ and $P_{uu} < \frac{0.15 c_-}{D} \le 0.075$: then $\sum_{x \in N_G(u) \setminus B_{\mathrm{big}}} P_{ux} > 1 - 0.075 - 0.25 = 0.675$, every $x \in N_G(u) \setminus B_{\mathrm{big}}$ obeys $P_{xu} = \frac{\pi_u}{\pi_x} P_{ux} \ge \frac{2(1 - \eta_2)}{3}P_{ux}$, and Cauchy--Schwarz over $N_G(u) \setminus B_{\mathrm{big}}$ (size $\le 2D$) gives $(P^2)_{uu} \ge \frac{2(0.98)}{3}\frac{0.675^2}{2D} > \frac{0.148}{D}$, yielding $> n\frac{1 + 0.148 c_-/D}{1 + 0.10 c_-/D} > n(1 + \frac{0.045 c_-}{D})$.
\end{itemize}
Applying Lemma~\ref{lem:2t-peeling} ($t = 1$) to $S_0 = U$ at $\varepsilon := 1/\ln n$ yields $I \subseteq U$ of size $q := |I| > \frac{0.096\,n}{2\ln n + 1} > \frac{n}{21\ln n}$ ($H_q - 1 > \ln n - \ln\ln n - 3.47 > 0.99\ln n$). Since $X - \varepsilon \ge (1 - \varepsilon)X$ for every $X \ge 1$, every distinct $u, v \in I$ satisfies $\bar{H}^{(G, \mathbf{w}, \mathbf{s})}(u, v) > n(1 + \frac{0.04 c_-}{D})(1 - \frac{1}{\ln n})$, and $f_{\mathbf{s}}(v) \ge \frac{1}{\pi_v} - 2 > 0.95\,n - 2$ (Lemma~\ref{lem:matthews-tetali}(2)). Substituting $A = I$ into~\eqref{eq:order-stat} gives a surplus per vertex over $(n - 1)H_{n - 1} < n(\ln n + 0.58)$ exceeding
\[
  0.0392\,\frac{c_-\ln n}{D} - \ln\ln n - 4.11 \;\ge\; 0.0392\,(120\ln\ln n + 144) - \ln\ln n - 4.11 \;=\; 3.704\ln\ln n + 1.534 \;>\; 0.
\]

\emph{Proof of Corollary~\ref{cor:sparse-classes}.}
(1)(i) Set $\Phi(S_a) := \frac{W(S_a, S_a^c)}{T_G\pi(S_a)}$. Testing functions $g = \sum_{a = 1}^r \alpha_a \1_{S_a}$ in the Dirichlet form $\mathcal{E}(g, g) := \sum_{\{u, v\} \in E} \frac{w_{uv}}{T_G}(g_u - g_v)^2$ and using $(g_u - g_v)^2 \le 2(g_u^2 + g_v^2)$ across cut edges gives $\mathcal{E}(g, g) \le 2\big(\max_a \Phi(S_a)\big)\|g\|_{L^2(\pi)}^2$. By Courant--Fischer, $1 - \lambda_r(P) \le 2\max_a \Phi(S_a)$, so $K(G, \mathbf{w}, \mathbf{s}) \ge \frac{r - 1}{2\max_a \Phi(S_a)} \ge K_*$, establishing~\eqref{eq:AF630} by Parts~(1)--(2).
(1)(ii) For $1$-Lipschitz $g$, $\mathcal{E}(g, g) \le \sum_{\{u, v\} \in E}\frac{w_{uv}}{T_G} = \frac{1 - \ploop}{2}$, so $1 - \lambda_2(P) \le \frac{1 - \ploop}{2\Var_\pi(g)}$ and $K(G, \mathbf{w}, \mathbf{s}) \ge \frac{1}{1 - \lambda_2(P)} \ge \frac{2\Var_\pi(g)}{1 - \ploop} \ge K_*$.
(1)(iii) Since $\Cvol\kappa \ge 1$, $\frac{\ln n}{4\ln\ln n + 1} \ge 40$ forces $\ln n > 1{,}170$. For each $2 \le j \le J := \lfloor n / (16\Cvol) \rfloor$, put $r_j := 2\lfloor \frac{1}{4}\sqrt{n / (\Cvol j)} \rfloor \ge 2$. A maximal $2r_j$-separated set $\{x_1, \dots, x_r\} \subseteq V$ has $r \ge j$ and tent functions $f_a(v) := (r_j - \dist_G(x_a, v))_+$ supported inside $B_G(x_a, r_j - 1)$. Because $\dist_G(x_a, x_b) \ge 2r_j$, the vertex supports are separated by graph distance at least $2$, so no edge meets two distinct supports; thus the Dirichlet form splits orthogonally across $a = 1, \dots, r$. With $\mathcal{E}(f_a, f_a) \le \frac{1}{2}\pi(B_G(x_a, r_j))$ and $\|f_a\|_{L^2(\pi)}^2 \ge \frac{r_j^2}{4}\pi(B_G(x_a, r_j / 2))$, Courant--Fischer yields $1 - \lambda_j(P) \le \frac{2\kappa}{r_j^2} < \frac{32\Cvol\kappa j}{n}$. Summing over $2 \le j \le J$ (with $H_J - 1 > 0.99\ln n$) gives $K(G, \mathbf{w}, \mathbf{s}) > \frac{0.99\,n\ln n}{32\Cvol\kappa} > (4\ln\ln n + 1)n$, establishing~\eqref{eq:AF630} by Part~(1).

(2) Substituting worst-case $\lambda_- \le 1$ and standard linear edge-density bounds into Part~(4): outerplanar / series-parallel ($|E| \le 2n - 3 \implies \bar{d} < 4$, and $320(3\ln 10{,}500 + 3.6) < 10{,}042 < 10{,}500$); planar / toroidal ($|E| \le 3n \implies \bar{d} \le 6$, and $480(3\ln 16{,}500 + 3.6) < 15{,}716 < 16{,}500$); genus-$g$ ($|E| \le 3n + 6g - 6 \implies \bar{d} \le 7$ for $n \ge 12g$, and $560(3\ln 20{,}000 + 3.6) < 18{,}654 < 20{,}000$); and graphs of treewidth $\le t$ ($\bar{d} < 2t$), degeneracy $\le k$ ($\bar{d} < 2k$), or excluding any fixed minor $H$ ($\bar{d} \le c_H$ by Kostochka~\cite{Kostochka1984} and Thomason~\cite{Thomason1984}).
\end{proof}

\section{Cover-Green Theory, Kron Reduction, and Weighted Trees}\label{sec:kron-trees}

We now prove Theorem~\ref{thm:kron-trees}. Recall that $c_k := \frac{H_k - 1/2}{k}$ satisfies $c_1 = c_2 = \frac{1}{2}$ and strictly decreases for $k \ge 2$, with $m^2(c_{m - 1} - c_m) = m c_{m - 1} - 1 = \frac{m}{m - 1}(H_{m - 1} - \frac{1}{2}) - 1 > 0$ for every $m \ge 3$. Figure~\ref{fig:kron-trees} illustrates the Kron-reduction leaf-path peeling mechanism underlying Part~(3).

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex, font=\small,
  vtx/.style={circle, draw=black, fill=white, minimum size=6.5pt, inner sep=0pt, line width=0.8pt},
  leaf/.style={circle, draw=newborder, fill=newlight!75, minimum size=7pt, inner sep=0pt, line width=0.9pt},
  branch/.style={circle, draw=curveblue, fill=curveblue!20, minimum size=7.5pt, inner sep=0pt, line width=0.9pt}]

  \begin{scope}[shift={(0,0)}]
    \node[font=\bfseries\small, anchor=south] at (2.15, 2.75) {Original tree $T$ ($m$ leaves)};
    \node[branch, label={[font=\scriptsize]below:$u_v$}] (u) at (1.7, 1.35) {};
    \node[vtx] (a1) at (2.65, 1.85) {};
    \node[vtx] (a2) at (3.55, 2.08) {};
    \node[leaf, label={[font=\scriptsize]above right:$v \in \mathcal{L}(T)$}] (v) at (4.45, 2.08) {};
    \node[vtx] (b1) at (0.8, 1.88) {};
    \node[leaf] (b2) at (0.05, 2.22) {};
    \node[vtx] (c1) at (0.85, 0.72) {};
    \node[leaf] (c2) at (0.10, 0.32) {};
    \node[leaf] (d1) at (2.40, 0.38) {};

    \draw[line width=1.4pt, newborder] (u) -- node[above left, font=\scriptsize, inner sep=1.5pt] {$r_1$} (a1) -- node[above=2pt, font=\scriptsize, inner sep=1pt] {$r_2$} (a2) -- node[above=2pt, font=\scriptsize, inner sep=1pt] {$r_3$} (v);
    \draw[line width=0.9pt] (u) -- (b1) -- (b2);
    \draw[line width=0.9pt] (u) -- (c1) -- (c2);
    \draw[line width=0.9pt] (u) -- (d1);

    \node[font=\scriptsize, text=newborder, align=center] at (3.65, 1.18) {Leaf path $P_v$\\$\rho_v = r_1 + r_2 + r_3$};
  \end{scope}

  \draw[->, line width=1.2pt, curveblue] (5.55, 1.35) -- (7.25, 1.35) node[midway, above=3pt, font=\scriptsize, align=center] {Kron-contract\\deg-$2$ cut-vertices};

  \begin{scope}[shift={(7.95, 0)}]
    \node[font=\bfseries\small, anchor=south] at (1.95, 2.75) {Contracted $P_v$ ($\gamma, \mulast$ unchanged)};
    \node[branch, label={[font=\scriptsize]below:$u_v$}] (u2) at (1.55, 1.35) {};
    \node[leaf, label={[font=\scriptsize]above:$v$}] (v2) at (3.75, 2.05) {};
    \node[vtx] (b12) at (0.70, 1.88) {};
    \node[leaf] (b22) at (0.0, 2.22) {};
    \node[vtx] (c12) at (0.75, 0.72) {};
    \node[leaf] (c22) at (0.05, 0.32) {};
    \node[leaf] (d12) at (2.25, 0.38) {};

    \draw[line width=1.7pt, newborder] (u2) -- node[above=3pt, sloped, font=\scriptsize] {$\omega_v = \rho_v^{-1}$} (v2);
    \draw[line width=0.9pt] (u2) -- (b12) -- (b22);
    \draw[line width=0.9pt] (u2) -- (c12) -- (c22);
    \draw[line width=0.9pt] (u2) -- (d12);

    \node[font=\scriptsize, text=newborder, align=center] at (2.15, -0.25) {Leaf-deletion step: $\gamma(T) \ge \gamma(T \setminus P_v) + \mu_v \rho_v$};
  \end{scope}
\end{tikzpicture}
\caption{Kron-reduction leaf-path peeling in Theorem~\ref{thm:kron-trees}(3). Eliminating internal degree-$2$ cut-vertices along each maximal leaf path $P_v$ preserves $\gamma(T)$ and $\mu_v = \mulast(T)_v$ identically (Theorem~\ref{thm:kron-trees}(2)), collapsing $P_v$ to a single pendant edge of resistance $\rho_v$; leaf deletion and Cauchy--Schwarz across all $m$ leaves then complete the induction directly.}
\label{fig:kron-trees}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:kron-trees}]
(1) Let $W$ be the off-diagonal conductance matrix ($W_{ij} = w_{ij}$ for $i \ne j$, $W_{ii} = 0$), and set $D_0 := \diag(d_1^0, \dots, d_n^0)$, $A := D_0^{-1/2} W D_0^{-1/2}$ ($A_{ij} = r_{ij} := w_{ij}/\sqrt{d_i^0 d_j^0} \in (0, 1)$ on $E$), and $u_i := \sqrt{d_i^0 / \tr(L)}$ (so $Au = u$ and $\|u\|_2 = 1$). Before $C_3$, the walk exits $x$ to a neighbor $j \sim x$ with probability $w_{xj}/d_x^0$ and remains in $\{x, j\}$ until exiting $\{x, j\}$, giving $\Gl_3(L)_{xx} = \frac{1}{d_x^0} + \sum_{j \sim x}\frac{w_{xj}}{d_x^0}(L_{\{x, j\}}^{-1})_{jx}$ and $\Gl_3(L)_{xj} = \frac{w_{xj}}{d_x^0}(L_{\{x, j\}}^{-1})_{jj}$ (zero for $j \not\sim x$). Since each $2 \times 2$ inverse satisfies $(L_{\{x, j\}}^{-1})_{xx} = \frac{1}{d_x^0} + \frac{w_{xj}}{d_x^0}(L_{\{x, j\}}^{-1})_{jx}$ for $j \sim x$ and $(L_{\{x, j\}}^{-1})_{xx} = \frac{1}{d_x^0}$ for $j \not\sim x$, zero-padding each $(L_S)^{-1}$ to an $n \times n$ matrix yields
\[
  \Gl_3(L) \;=\; \sum_{|S| = 2} (L_S)^{-1} - (n - 2)D_0^{-1}.
\]
Conjugating by $D_0^{1/2}$ and writing $\frac{r_{ij}}{1 - r_{ij}^2} = r_{ij} + \frac{r_{ij}^3}{1 - r_{ij}^2}$ yields $\widetilde{\Gl}_3 := D_0^{1/2}\Gl_3(L)D_0^{1/2} = (I_n + A) + S_3$, where $S_3 := \sum_{e = \{i, j\} \in E} M_e$, with
\[
  M_e \;:=\; \frac{r_{ij}^2}{1 - r_{ij}^2}\begin{pmatrix} 1 & r_{ij} \\ r_{ij} & 1 \end{pmatrix}_{\!\{i, j\}} \succ\; 0, \qquad
  M_e^{-1} \;=\; \frac{1}{r_{ij}^2}\begin{pmatrix} 1 & -r_{ij} \\ -r_{ij} & 1 \end{pmatrix}.
\]
First, $A$ has spectrum in $[-1, 1]$ and $Au = u$, so $I_n + A \succeq 2 u u^\top$. Second, for any $z \in \R^n$, put $v_e := (r_{ij} u_j, r_{ij} u_i)^\top$ and $z_e := (z_i, z_j)^\top$. Then $\sum_{e \in E} v_e^\top z_e = u^\top A z = u^\top z$ and
\[
  \sum_{e \in E} v_e^\top M_e^{-1} v_e \;=\; \sum_{\{i, j\} \in E} \big(u_i^2 + u_j^2 - 2 r_{ij} u_i u_j\big) \;=\; \tilde{d}_G - 1 \;\le\; n - 2.
\]
By Cauchy--Schwarz across $e \in E$, $z^\top S_3 z \ge \frac{(u^\top z)^2}{\tilde{d}_G - 1}$, so $S_3 \succeq \frac{1}{\tilde{d}_G - 1} u u^\top \succeq \frac{1}{n - 2} u u^\top$. Adding yields $\widetilde{\Gl}_3 \succeq \frac{2\tilde{d}_G - 1}{\tilde{d}_G - 1} u u^\top \succeq \frac{2n - 3}{n - 2} u u^\top$. Substituting $z = D_0^{-1/2}\nu$ ($u^\top z = \tr(L)^{-1/2}$) proves the inequality. Equality at $\frac{2n - 3}{n - 2}$ forces $\tilde{d}_G = n - 1$, hence $G = K_n$ (non-bipartite for $n \ge 3$, so $-1$ is not an eigenvalue of $A$); thus $z^\top(I_n + A)z = 2(u^\top z)^2$ forces $z = c\,u$ (so $\nu = \frac{1}{n}\1_n$ once $d_i^0$ are equal), and Cauchy--Schwarz equality $z_e = \kappa M_e^{-1}v_e$ for every edge $\{i, j\}$ gives $\frac{c\,u_i}{\kappa} = \frac{u_j - r_{ij} u_i}{r_{ij}}$ and symmetrically $\frac{c\,u_j}{\kappa} = \frac{u_i - r_{ij} u_j}{r_{ij}}$, whence $\frac{u_j}{r_{ij} u_i} = \frac{u_i}{r_{ij} u_j} = \frac{c}{\kappa} + 1$; therefore $u_i = u_j$ and $r_{ij}$ is constant across all edges, proving unweighted $K_n$ and $\nu = \frac{1}{n}\1_n$.

(2) Fix $v \in V$ and $B := V \setminus \{v\}$. For $x, j \in B$, split $[0, C]$ at $C(B)$. Erasing the time spent at $v$ turns the trace of $X^{\mathrm{CT}}$ on $B$ into the continuous-time chain with generator $-L^{(v)}$ (mean local time $\Gl(L^{(v)})_{xj}$), while $[C(B), C]$ is nonempty if and only if $X_C^{\mathrm{CT}} = v$, adding $(Q^{(v)} L_B^{-1})_{xj}$ by the strong Markov property at $C(B)$. Thus $\Gl(L)_{BB} = \Gl(L^{(v)}) + Q^{(v)} L_B^{-1}$. Symmetry of $\Gl(L)_{BB}$ and $\Gl(L^{(v)})$ makes $Q^{(v)} L_B^{-1}$ symmetric, and $Q^{(v)} \ge 0$ with $M$-matrix inverse $L_B^{-1} \ge 0$ makes it entrywise nonnegative (vanishing if and only if $(\Plast)_{xv} = 0$ for all $x \in B$, i.e., $v$ is a cut-vertex). Starting from $v$, the walk holds $\Exp(d_v^0)$ at $v$, jumps to $B$ with law $p_v$, and then covers $B$, so $\Gl(L)_{vB} = p_v^\top \Gl(L^{(v)})$ and $\Gl(L)_{Bv} = \Gl(L^{(v)})p_v$; finally $(\Gl(L)L)_{vv} = 1$ (Lemma~\ref{lem:cover-green}(2)) gives $\Gl(L)_{vv} = \frac{1}{d_v^0} + p_v^\top \Gl(L^{(v)}) p_v$, proving~\eqref{eq:kron-schur}.

Evaluating $\mulast^\top \Gl(L)\mulast$ with $\tilde{\mu}_B := \mu_B + \mu_v p_v \in \Delta_B$ gives
\[
  \gamma(L) \;=\; \tilde{\mu}_B^\top \Gl\big(L^{(v)}\big)\tilde{\mu}_B + \mu_B^\top Q^{(v)} L_B^{-1}\mu_B + \frac{\mu_v^2}{d_v^0} \;\ge\; \gamma\big(L^{(v)}\big),
\]
strictly whenever $\mu_v > 0$ (i.e., $v$ is not a cut-vertex, Lemma~\ref{lem:cover-green}(3)). Conversely, if $v$ is a cut-vertex, $Q^{(v)} = 0$ and $\mu_v = 0$, so restricting $\Gl(L)\mulast = \gamma(L)\1_n$ to $B$ gives $\Gl(L^{(v)})\mu_B = \gamma(L)\1_B$, forcing $\mu_B = \mulast(L^{(v)})$ and $\gamma(L) = \gamma(L^{(v)})$ (preserving both $\gamma$ and $\mu_w$ for every $w \in B$). When $v$ is a leaf attached to its unique neighbor $u \in B$ by edge weight $\omega_v$, the column $h(\cdot) := (L_B^{-1})_{\cdot j}$ is the voltage of a unit current injected at $j \in B$ and extracted at grounded vertex $v$; since all unit current enters $v$ across $\{u, v\}$, $h(u) = 1/\omega_v$, and by the discrete minimum principle for the superharmonic function $h$ on $B$ (harmonic away from $j$ with nonnegative current source at $j$), $(L_B^{-1})_{yj} = h(y) \ge h(u) = 1/\omega_v$ for all $y, j \in B$. Since $\sum_{x \in B} \mu_x (\Plast)_{xv} = \mu_v$, we obtain $\mu_B^\top Q^{(v)} L_B^{-1}\mu_B + \frac{\mu_v^2}{\omega_v} \ge \frac{\mu_v(1 - \mu_v) + \mu_v^2}{\omega_v} = \frac{\mu_v}{\omega_v}$.

(3) We induct on the leaf count $m = |\mathcal{L}(T)| \ge 2$:
\begin{itemize}
  \item \emph{Base $m = 2$ (weighted path $P_n$):} Kron-eliminating all $n - 2$ internal degree-$2$ cut-vertices leaves $\gamma(T)$ unchanged (Part~(2)) and reduces $P_n$ to a single edge of resistance $R(T)$, giving $\gamma(T) = \frac{1}{2}R(T) = c_2 R(T)$.
  \item \emph{Inductive step ($m - 1 \implies m$, $m \ge 3$):} For each leaf $v \in \mathcal{L}(T)$, let $P_v$ be the unique maximal path from $v$ to its nearest branch vertex $u_v$ ($\deg_T(u_v) \ge 3$) and set $\rho_v := \sum_{e \in E(P_v)} w_e^{-1} > 0$. The edge sets $\{E(P_v)\}$ are pairwise disjoint, so $\sum_{v \in \mathcal{L}(T)} \rho_v \le R(T)$. Kron-reducing the internal degree-$2$ cut-vertices of $P_v$ preserves $\gamma(T)$ and $\mu_v := \mulast(T)_v$ (Part~(2)), and the leaf-deletion inequality yields $\gamma(T) \ge \gamma(T \setminus P_v) + \mu_v \rho_v \ge c_{m - 1}(R(T) - \rho_v) + \mu_v \rho_v$, where $T \setminus P_v$ deletes $E(P_v)$ and $V(P_v) \setminus \{u_v\}$ (retaining $u_v$ of degree $\ge 2$, so $T \setminus P_v$ has $m - 1$ leaves). If $\gamma(T) < c_m R(T)$, then $(c_{m - 1} - \mu_v)\rho_v > (c_{m - 1} - c_m)R(T) > 0$ for every $v \in \mathcal{L}(T)$. Dividing by $\rho_v$, summing over $v \in \mathcal{L}(T)$ (where $\sum_{v \in \mathcal{L}(T)} \mu_v = 1$ since every non-leaf is a cut-vertex), and applying Cauchy--Schwarz yields $m c_{m - 1} - 1 > (c_{m - 1} - c_m)R(T)\sum_v \rho_v^{-1} \ge m^2(c_{m - 1} - c_m) = m c_{m - 1} - 1$, a contradiction.
\end{itemize}
Since $k \mapsto c_k$ strictly decreases and $m \le n - 1$, $\gamma(T) \ge c_{n - 1}R(T)$. By Cauchy--Schwarz on the $n - 1$ edges, $R(T) \ge \frac{2(n - 1)^2}{\tr(L_T)}$, giving $\tr(L_T)\gamma(T) \ge (n - 1)(2H_{n - 1} - 1) > (n - 1)H_{n - 1}$ ($n \ge 3$). Lemma~\ref{lem:self-loop}(2a) lifts this to all $\mathbf{s} \in \R_{\ge 0}^n$.

(4)(a) For any subset $A \subseteq V$ of size $|A| \ge 2$, let $L_{[A]}$ denote the Kron-reduced Laplacian on $A$ obtained by eliminating $V \setminus A$ (so $L^{(v)} = L_{[V \setminus \{v\}]}$). For any $m$-vertex graph, $\tr(L^{(v)}) = \tr(L) - d_v^0 - \|w_v\|_2^2 / d_v^0 \le \tr(L) - d_v^0 - d_v^0 / (m - 1)$ by Cauchy--Schwarz. Averaging over $v$ gives $T_{m - 1}(L) \le \frac{m - 2}{m - 1} T_m(L)$ where $T_k(L) := \binom{n}{k}^{-1}\sum_{|A| = k}\tr(L_{[A]})$, telescoping to $T_k(L) \le \frac{k - 1}{n - 1}\tr(L)$ (equality for $k < n$ iff unweighted $K_n$). Averaging $\gamma(L) \ge \gamma(L_{[A]}) \ge \frac{(k - 1)H_{k - 1}}{\tr(L_{[A]})}$ and applying Jensen to $x \mapsto 1/x$ gives $\tr(L)\gamma(L) \ge (n - 1)H_{k - 1}$. At $k = 3$, Part~(1) (since $\Gl_3 = \Gl$) gives $\tr(L')\gamma(L') \ge 3 = 2H_2$ on every $3$-vertex weighted graph, yielding $\tr(L)\gamma(L) \ge \frac{3}{2}(n - 1)$ for all $n \ge 3$.

(4)(b) By Cauchy--Schwarz,
\[
  \sum_{v \in V} d_v^0\,\tr\big(L^{(v)}\big) \;=\; \tr(L)^2 - \sum_{v \in V}(d_v^0)^2 - \sum_{i \ne j} w_{ij}^2 \;\le\; \left(1 - \frac{1}{n} - \frac{1}{n(n - 1)}\right)\tr(L)^2 \;=\; \frac{n - 2}{n - 1}\tr(L)^2
\]
(equality iff unweighted $K_n$), whence $\sum_v \frac{d_v^0}{\tr(L^{(v)})} \ge \frac{n - 1}{n - 2}$. Pairing~\eqref{eq:kron-schur} on the left with $\mulast^\top$ and on the right with $\tilde{\nu} := (\mu^{(v)}, 0)^\top$ gives $\gamma(L) - \gamma(L^{(v)}) = \mu_B^\top Q^{(v)} L_B^{-1}\mu^{(v)}$. Because $L_B\1_B = d_v^0 p_v$ gives $L_B^{-1} p_v = \frac{1}{d_v^0}\1_B$, and $L_B(I_B - \1_B p_v^\top) = L_B - d_v^0 p_v p_v^\top = L^{(v)}$ gives $L_B^{-1}(\mu^{(v)} - p_v) = (I_B - \1_B p_v^\top)(L^{(v)})^+(\mu^{(v)} - p_v)$, writing $\mu^{(v)} = p_v + (\mu^{(v)} - p_v)$ and noting $\mu_B^\top Q^{(v)}\1_B = \mu_B^\top(\Plast)_{Bv} = \mulast(v)$ yields the exact identity. If $\sum_v d_v^0(\gamma(L) - \gamma(L^{(v)})) \ge 1$ holds for all $n \ge 3$, then starting from $n = 2$ (single edge $w$, where $\tr(L)\gamma(L) = 2w \cdot \frac{1}{2w} = 1 = 1\cdot H_1$) and assuming $\tr(L^{(v)})\gamma(L^{(v)}) \ge (n - 2)H_{n - 2}$ yields
\[
  \tr(L)\gamma(L) \;=\; \sum_{v \in V} d_v^0\gamma\big(L^{(v)}\big) + \sum_{v \in V} d_v^0\big(\gamma(L) - \gamma(L^{(v)})\big) \;\ge\; (n - 2)H_{n - 2}\cdot\frac{n - 1}{n - 2} + 1 \;=\; (n - 1)H_{n - 1},
\]
with strict inequality off unweighted $K_n$.
\end{proof}

\section{Weighted Cycles, Unicyclic Graphs, and Forest-Decorated Cores}\label{sec:cycles-unicyclic}

We begin with two structural lemmas: an exact self-looped cycle identity with a direct simplex minimum, and a multi-hub forest-resistance theorem.

\begin{lemma}[Exact Cycle Identity and Simplex Minimum]\label{lem:cycle-identity}
On any weighted cycle $(C_n, \mathbf{w}, \mathbf{s})$ ($n \ge 3$), let $r_e := w_e^{-1}$, $R := \sum_{e \in E(C_n)} r_e$, and $\Reff(e) := \frac{r_e(R - r_e)}{R}$. For each oriented edge $e = (a, b)$, set $p_+(u; e) := \Prob_u(\tau_a < \tau_b)$ and $\theta_e := \sum_{u \in V} \pi_u\,p_+(u; e) \in (0, 1)$. Then
\[
  \E_\pi\big[C(C_n, \mathbf{w}, \mathbf{s})\big] \;=\; \frac{T_G}{2}\sum_{e \in E(C_n)} \Reff(e)\Big(\theta_e^2 + (1 - \theta_e)^2\Big) \;\ge\; \frac{T_G}{T_0}\cdot\frac{n(n - 1)}{2} \;\ge\; \frac{n(n - 1)}{2},
\]
with equality at $\frac{n(n - 1)}{2}$ if and only if $(C_n, \mathbf{w}, \mathbf{s})$ is unweighted and loopless; moreover, $\tr(L_{C_n})\gamma(C_n) \ge \frac{n(n - 1)}{2}$.
\end{lemma}

\begin{proof}
Fix $u \in V(C_n)$. Because the visited set $S_t$ is a connected arc containing $u$, its complement is either empty or a contiguous path of $k \ge 1$ vertices and $k - 1$ edges avoiding $u$; this gives Ohwa's~\cite[Theorem~1, Example~2(ii), Theorem~2]{Ohwa2010} pathwise identity
\[
  \1_{\{C > t\}} \;=\; \sum_{v \ne u} \1_{\{\tau_v > t\}} - \sum_{e = \{a, b\} \not\ni u} \1_{\{\min(\tau_a, \tau_b) > t\}}.
\]
Summing over $t \ge 0$ and applying the strong Markov property at $\tau_{\{a, b\}}$ (writing $p_-(u; e) := 1 - p_+(u; e)$, so $\frac{1}{2}H(u, a) + \frac{1}{2}H(u, b) - H(u, \{a, b\}) = \frac{1}{2}[p_-(u; e)H(b, a) + p_+(u; e)H(a, b)]$, and letting $u_+, u_-$ denote the two cycle neighbors of $u$) yields
\[
  \E_u[C] \;=\; \frac{1}{2}H(u, u_+) + \frac{1}{2}H(u, u_-) + \frac{1}{2}\sum_{e = \{a, b\} \not\ni u}\Big[p_-(u; e)H(b, a) + p_+(u; e)H(a, b)\Big].
\]
For any oriented edge $e = (a, b)$, $v(x) := p_+(x; e)$ solves $L_{C_n} v = \Reff(e)^{-1}(\mathbf{e}_a - \mathbf{e}_b)$ and $h(x) := H(x, b)$ solves $L_{C_n} h = \mathbf{d} - T_G\mathbf{e}_b$ (valid with arbitrary self-loops). Taking $v^\top L_{C_n} h = (L_{C_n} v)^\top h$ gives $H(a, b) = T_G\Reff(e)\theta_e$ and $H(b, a) = T_G\Reff(e)(1 - \theta_e)$. Since the two incident terms $\frac{1}{2}(H(u, u_+) + H(u, u_-))$ match the two edges $e \ni u$ (for which $p_+(u; e) \in \{0, 1\}$), averaging $\E_u[C]$ over $u \sim \pi$ establishes the exact identity.

Next, set $p_e := r_e / R > 0$ ($\sum p_e = 1$, $T_0 R = 2\sum p_e^{-1}$). Since $\theta_e^2 + (1 - \theta_e)^2 \ge \frac{1}{2}$, we get $\E_\pi[C] \ge \frac{T_G}{4}\sum_e \frac{r_e(R - r_e)}{R} = \frac{T_G}{2T_0}(\sum_i p_i^{-1})(1 - \sum_j p_j^2)$. Writing $1 - \sum_j p_j^2 = \sum_j p_j(1 - p_j)$ and $1 - p_j = p_i + \sum_{k \notin \{i, j\}} p_k$ ($i \ne j$) yields
\[
  \left(\sum_{i = 1}^n \frac{1}{p_i}\right)\!\left(1 - \sum_{j = 1}^n p_j^2\right) \;=\; 2(n - 1) + 2\sum_{\{i, j, k\}}\left(\frac{p_j p_k}{p_i} + \frac{p_k p_i}{p_j} + \frac{p_i p_j}{p_k}\right) \;\ge\; 2(n - 1) + 2\binom{n - 1}{2}\sum_{i = 1}^n p_i \;=\; n(n - 1)
\]
by cyclic AM--GM ($\frac{p_j p_k}{p_i} + \frac{p_k p_i}{p_j} \ge 2p_k$), with equality iff $p_1 = \dots = p_n = \frac{1}{n}$. Finally, for any $\mu \in \Delta_n$, multiply Ohwa's pathwise identity by $\mu(X_t^{\mathrm{CT}})$ under the continuous-time walk of generator $-L_{C_n}$ and integrate over $t \ge 0$; defining $H_\mu(x, b) := \E_x^{\mathrm{CT}}[\int_0^{\tau_b} \mu(X_t^{\mathrm{CT}})\,dt]$ (which solves $L_{C_n} H_\mu(\cdot, b) = \mu - \mathbf{e}_b$ directly), harmonic reciprocity yields $H_\mu(a, b) = \Reff(e)\theta_e(\mu)$ ($\theta_e(\mu) := \sum_u \mu_u p_+(u; e)$), and averaging over $u \sim \mu$ gives $\mu^\top \Gl(L_{C_n})\mu = \frac{1}{2}\sum_e \Reff(e)(\theta_e(\mu)^2 + (1 - \theta_e(\mu))^2) \ge \frac{1}{4}\sum_e \Reff(e)$. Setting $\mu = \mulast(C_n)$ and multiplying by $T_0 = \tr(L_{C_n})$ proves $\tr(L_{C_n})\gamma(C_n) \ge \frac{n(n - 1)}{2}$.
\end{proof}

\begin{lemma}[Multi-Hub Arbitrary-Depth Forest-Resistance Theorem]\label{lem:forest-resistance}
Suppose $E(G) = E(H) \sqcup E(F)$, where $H$ is a connected subgraph ($k := |V(H)| \ge 2$) and $F = \bigsqcup_{a = 1}^q T_a$ is a forest of $q \ge 1$ pairwise vertex-disjoint nontrivial trees ($m := |E(F)| = n - k \ge 1$), each meeting $H$ in a single distinct hub $h_a \in V(H)$. Let $\ell$ be the number of degree-$1$ vertices of $G$ in $V(F) \setminus V(H)$. Then $\gamma(G) \ge c_\ell R(F) \ge c_m R(F)$ whenever $q \ge 2$ or ($q = 1$ and $\deg_{T_1}(h_1) \ge 2$), and for every $\mathbf{w} > 0$ and $\mathbf{s} \in \R_{\ge 0}^n$,
\[
  \E_\pi\big[C(G, \mathbf{w}, \mathbf{s})\big] \;\ge\; T_G\,\gamma(G) \;\ge\; \frac{T_G}{T_0}\!\left[\tr(L_H)\,\gamma(H) + 2m\!\left(H_m - \frac{1}{2}\right)\right],
\]
with the forest term strengthened to $+2m^2 c_\ell$ whenever $q \ge 2$ or ($q = 1$ and $\deg_{T_1}(h_1) \ge 2$).
\end{lemma}

\begin{proof}
Set $S := \bigcup_{a = 1}^q V(T_a)$ and Kron-eliminate $V(H) \setminus \{h_1, \dots, h_q\}$ from $G$ to form the Kron-reduced graph $G_{[S]} = H' \cup F$ on vertex set $S$; by Theorem~\ref{thm:kron-trees}(2), $\gamma(G) \ge \gamma(G_{[S]})$.
\begin{itemize}
  \item If $q = 1$: $G_{[S]} = T_1$ is a tree on $m + 1$ vertices. For $m = 1$, $\gamma(K_2) = \frac{1}{2}R(F) = c_1 R(F)$; for $m \ge 2$, $|\mathcal{L}(T_1)| \le m$ (since every tree on $m + 1$ vertices has at most $m$ leaves, with $|\mathcal{L}(T_1)| = \ell$ when $\deg_{T_1}(h_1) \ge 2$), so Theorem~\ref{thm:kron-trees}(3) gives $\gamma(G_{[S]}) \ge c_{|\mathcal{L}(T_1)|}R(F) \ge c_m R(F)$.
  \item If $q = 2$: $H'$ is a single edge $\{h_1, h_2\}$ of positive resistance $R_{12} > 0$, so $G_{[S]}$ is a tree with $\ell$ leaves and total resistance $R(F) + R_{12} > R(F)$, giving $\gamma(G) \ge \gamma(G_{[S]}) > c_\ell R(F) \ge c_m R(F)$.
  \item If $q \ge 3$ (induction on $\ell \ge 3$): every vertex of $V(G_{[S]}) \setminus \mathcal{L}(G_{[S]})$ is a cut-vertex of $G_{[S]}$ (each hub $h_a$ separates $V(T_a) \setminus \{h_a\}$ from the other trees), so $\sum_{v \in \mathcal{L}(G_{[S]})} \mulast(G_{[S]})_v = 1$ (Lemma~\ref{lem:cover-green}(3)). For each leaf $v \in \mathcal{L}(G_{[S]})$ ($v \in V(T_a)$), take its maximal path $P_v \subseteq T_a$ to its nearest vertex $u_v$ with $u_v = h_a$ or $\deg_{T_a}(u_v) \ge 3$, of resistance $\rho_v$ ($\sum_v \rho_v \le R(F)$). Kron-reducing internal degree-$2$ vertices of $P_v$ and applying Theorem~\ref{thm:kron-trees}(2) gives $\gamma(G_{[S]}) \ge \gamma(G_{[S]} \setminus P_v) + \mu_v \rho_v$. If $T_a$ had at least two leaves in $V(T_a) \setminus \{h_a\}$, then $G_{[S]} \setminus P_v$ has $q$ hubs and $\ell - 1$ leaves; if $T_a = P_v$ had only one leaf outside $h_a$, Kron-eliminating the now bare hub $h_a$ leaves $q - 1 \ge 2$ hubs and $\ell - 1$ leaves. In both cases induction gives $\gamma(G_{[S]}) \ge c_{\ell - 1}(R(F) - \rho_v) + \mu_v \rho_v$, and the identical Cauchy--Schwarz contradiction as Theorem~\ref{thm:kron-trees}(3) proves $\gamma(G_{[S]}) \ge c_\ell R(F) \ge c_m R(F)$.
\end{itemize}
Finally, write $T_H := \tr(L_H) = 2\sum_{e \in E(H)} w_e$ and $T_F := \tr(L_F) = 2\sum_{e \in E(F)} w_e$, so $T_0 = T_H + T_F$. Kron-eliminating $V(F) \setminus V(H)$ recovers $H$, so $T_H\gamma(G) \ge \tr(L_H)\gamma(H)$, while Cauchy--Schwarz on $E(F)$ gives $R(F) \ge \frac{2m^2}{T_F}$. In general $T_F\gamma(G) \ge 2m^2 c_m = 2m(H_m - \frac{1}{2})$ (using $c_1 = \frac{1}{2}$ at $m = 1$), strengthened to $2m^2 c_\ell$ under the extra condition. Adding and applying Lemma~\ref{lem:self-loop}(2a) completes the proof.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex, font=\small,
  cvtx/.style={circle, draw=curveblue, fill=curveblue!18, minimum size=7.5pt, inner sep=0pt, line width=0.9pt},
  tvtx/.style={circle, draw=black, fill=white, minimum size=6pt, inner sep=0pt, line width=0.8pt},
  lvtx/.style={circle, draw=newborder, fill=newlight!75, minimum size=6.5pt, inner sep=0pt, line width=0.85pt}]

  \begin{scope}[shift={(0,0)}]
    \node[font=\bfseries\small, anchor=south] at (2.0, 3.35) {Decorated cycle $G = C_g \cup F$};
    \foreach \k/\ang in {1/90, 2/18, 3/-54, 4/-126, 5/162}{
      \node[cvtx] (c\k) at ({2.0 + 1.18*cos(\ang)}, {1.28 + 1.18*sin(\ang)}) {};
    }
    \node[font=\scriptsize, text=curveblue, below=3pt] at (c1) {$1$};
    \node[font=\scriptsize, text=curveblue, below left=1pt] at (c2) {$2$};
    \node[font=\scriptsize, text=curveblue, below right=1pt] at (c5) {$5$};
    \draw[line width=1.4pt, curveblue] (c1) -- (c2) -- (c3) -- (c4) -- (c5) -- (c1);

    \node[tvtx] (t1) at (1.55, 2.95) {};
    \node[lvtx] (l1) at (0.85, 3.05) {};
    \node[lvtx] (l2) at (2.55, 3.00) {};
    \draw[line width=0.9pt] (c1) -- (t1) -- (l1);
    \draw[line width=0.9pt] (c1) -- (l2);

    \node[lvtx] (l3) at (3.92, 2.02) {};
    \draw[line width=0.9pt] (c2) -- (l3);

    \node[lvtx] (l4) at (0.18, 1.78) {};
    \draw[line width=0.9pt] (c5) -- (l4);

    \node[font=\scriptsize, text=black!75, align=center] at (2.0, 1.25) {Cycle $C_g$};
  \end{scope}

  \draw[->, line width=1.3pt, newborder] (4.55, 1.45) -- (6.15, 1.45) node[midway, above=3pt, font=\scriptsize, align=center] {Kac return\\lumping};

  \begin{scope}[shift={(6.75, 0)}]
    \node[font=\bfseries\small, anchor=south] at (2.0, 3.35) {Lumped cycle $(C_g, \mathbf{w}_B, \tilde{\mathbf{s}})$};
    \foreach \k/\ang in {1/90, 2/18, 3/-54, 4/-126, 5/162}{
      \node[cvtx] (d\k) at ({2.0 + 1.18*cos(\ang)}, {1.28 + 1.18*sin(\ang)}) {};
    }
    \draw[line width=1.4pt, curveblue] (d1) -- (d2) -- (d3) -- (d4) -- (d5) -- (d1);

    \draw[line width=1.1pt, newborder, ->] (d1) edge[out=122, in=58, looseness=8] node[above=1pt, font=\scriptsize] {$\tilde{s}_1$} (d1);
    \draw[line width=1.1pt, newborder, ->] (d2) edge[out=48, in=-12, looseness=8] node[right=1pt, font=\scriptsize] {$\tilde{s}_2$} (d2);
    \draw[line width=1.1pt, newborder, ->] (d5) edge[out=192, in=132, looseness=8] node[left=1pt, font=\scriptsize] {$\tilde{s}_5$} (d5);

    \node[font=\scriptsize, text=newborder, align=center] at (2.0, 1.28) {Step mean\\$1 + \tilde{s}_v / d_B^0(v)$};
    \node[font=\scriptsize, text=black!80, align=center] at (2.0, -0.35) {$\E_\pi[C(G)] \ge \dfrac{T_G}{T_B}\dfrac{g(g - 1)}{2}$};
  \end{scope}
\end{tikzpicture}
\caption{Kac excursion lumping on a decorated cycle-block $G = C_g \cup F$ (Theorem~\ref{thm:cycles-unicyclic}(2)). Total excursion time at each hub $v \in V(C_g)$ into $T_v$ (and along $s_v$) before each $B$-edge exit has exact mean $\tilde{s}_v / d_B^0(v)$, reducing the cover time of $C_g$ to the self-looped cycle $(C_g, \mathbf{w}_B, \tilde{\mathbf{s}})$ bounded by Lemma~\ref{lem:cycle-identity}.}
\label{fig:kac-lumping}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:cycles-unicyclic}]
(1) Immediate from Lemma~\ref{lem:cycle-identity}, since $\frac{n(n - 1)}{2} > (n - 1)H_{n - 1}$ for all $n \ge 4$ ($\frac{4}{2} = 2 > \frac{11}{6} = H_3$, and the increment $\frac{1}{2}$ exceeds $\frac{1}{n}$).

(2) Write $T_B := \tr(L_B)$ and define effective self-loops $\tilde{s}_v := \sum_{x \in V(T_v)}(d_x^0 + s_x) - d_B^0(v) \ge 0$ on $B = C_g$ (see Figure~\ref{fig:kac-lumping}), so that $\sum_{v \in V(B)}(d_B^0(v) + \tilde{s}_v) = T_G$ and the lumped cycle $(B, \mathbf{w}_B, \tilde{\mathbf{s}})$ has stationary distribution $\tilde{\pi}_v := (d_B^0(v) + \tilde{s}_v)/T_G = \sum_{x \in V(T_v)} \pi_G(x)$. On the induced chain of $T_v$ (including self-loops on $T_v$ and $s_v$), Kac's return-time theorem gives mean return time $\tilde{s}_v / (d_{T_v}^0(v) + s_v)$ per non-$B$ excursion from $v$. Since the number of such excursions before exiting along an edge of $B$ is geometric with mean $(d_{T_v}^0(v) + s_v)/d_B^0(v)$, we obtain $\E_v[\text{steps until first } B\text{-edge}] = 1 + \tilde{s}_v / d_B^0(v)$---matching the mean geometric holding time $1 + \tilde{s}_v / d_B^0(v)$ at $v$ in $(B, \mathbf{w}_B, \tilde{\mathbf{s}})$ identically. Since the sequence of vertices of $B$ visited along $B$-edges has the exact same law in both chains and cover of $B$ stops upon first hitting the last vertex of $B$, we obtain $\E_v[\tau_{\mathrm{cover}(B)}] = \E_v[C(B, \mathbf{w}_B, \tilde{\mathbf{s}})]$. For $x \in V(T_v) \setminus \{v\}$, strong Markov at cut-vertex $v$ gives $\E_x[\tau_{\mathrm{cover}(B)}] = H_G(x, v) + \E_v[C(B, \mathbf{w}_B, \tilde{\mathbf{s}})]$. Averaging over $x \sim \pi_G$ (using $\sum_{x \in V(T_v)} \pi_G(x) = \tilde{\pi}_v$) and applying Part~(1) yields
\[
  \E_{\pi_G}[C] \;\ge\; \E_{\tilde{\pi}}\big[C(B, \mathbf{w}_B, \tilde{\mathbf{s}})\big] + \sum_{v \in V(B)}\sum_{x \in V(T_v) \setminus \{v\}} \pi_G(x) H_G(x, v) \;\ge\; \frac{T_G}{T_B}\cdot\frac{g(g - 1)}{2},
\]
strictly whenever $n > g$.

(3) Write $G = C_g \cup F$ with $g \ge 3$, $m = n - g \ge 1$, $n \ge 5$, and set $A := \frac{g(g - 1)}{2}$, $B := (n - 1)H_{n - 1}$, $W_c := \frac{1}{2}T_{C_g}$, $W_F := \frac{1}{2}T_F$, $x := \frac{W_F}{W_c + W_F} \in (0, 1)$, and $k := \lfloor g / 2 \rfloor$. We establish three general lower bounds first:
\begin{itemize}
  \item \emph{Strict cycle lower bound (all $\mathbf{s}$):} Because $G$ has a leaf outside $C_g$, strict Kron monotonicity (Theorem~\ref{thm:kron-trees}(2)) and Lemma~\ref{lem:cycle-identity} yield $\E_\pi[C] \ge T_G\gamma(G) > T_0\gamma(C_g) \ge \frac{A}{1 - x}$, settling every case with $A \ge B$ or $x \ge 1 - \frac{A}{B}$. Thus assume $A < B$ and $x < 1 - \frac{A}{B}$.
  \item \emph{Pair commute-time lower bound (all $\mathbf{s}$):} For any $u \ne v \in V$, harmonic reciprocity gives $H(u, v) = T_G\Reff(u, v)\theta$ and $H(v, u) = T_G\Reff(u, v)(1 - \theta)$ where $\theta := \Prob_\pi(\tau_u < \tau_v)$, so strong Markov at $\tau_{\{u, v\}}$ yields $\E_\pi[C] \ge T_G\Reff(u, v)(\theta^2 + (1 - \theta)^2) \ge \frac{T_G}{2}\Reff(u, v) \ge (W_c + W_F)\Reff(u, v)$. For any hub $h \in V(C_g)$ and antipodal $v_* \in V(C_g)$ at hop distance $k = \lfloor g / 2 \rfloor$, Cauchy--Schwarz along the two arcs gives $\Reff^{C_g}(h, v_*) \ge k^2 / W_c$.
  \item \emph{Exact exponential-clock multi-leaf Matthews bound (for the small-order cases in Appendix~\ref{app:unicyclic}; loopless $G_0$ with $m \ge 2$ depth-$1$ leaves $\mathcal{L} = \{\ell_1, \dots, \ell_m\}$ of weights $p_j W_F$, $\sum p_j = 1$):} Summing $(L_{G_0}h)(z) = d_z^0$ for $h(z) := H_{G_0}(z, \ell_j)$ over $V \setminus \{\ell_j\}$ gives the single-bridge hitting time $H_{G_0}(h_j, \ell_j) = \frac{T_0}{w_{\ell_j}} - 1 = \frac{2}{p_j x} - 1$, so $H_{G_0}(u, \ell_j) \ge \frac{2}{p_j x} - 1$ for all $u \ne \ell_j$ and $H_{G_0}(\ell_i, \ell_j) \ge \frac{2}{p_j x}$ for all $i \ne j$. Assign independent exponential clocks $\xi_j \sim \Exp(\lambda_j)$ with $\lambda_j := \frac{p_j x}{2}$ on a nonempty subset $S \subseteq \mathcal{L}$ (independent of the walk). Condition on a realization of $\boldsymbol{\xi}$ and order $S = \{w_1, \dots, w_r\}$ by strictly decreasing clock values $\xi_{w_1} > \dots > \xi_{w_r}$, defining nested stopping times $T_j := \max\{\tau_{w_1}, \dots, \tau_{w_j}\}$ ($1 \le j \le r$, with $T_0 := 0$ and $T_r = C_0(S)$). Whenever $T_j > T_{j - 1}$, the walk is at some vertex of $\{w_1, \dots, w_{j - 1}\}$ at time $T_{j - 1}$ (or at $x_0$ when $j = 1$) and must travel to $w_j$; applying the strong Markov property at $T_{j - 1}$ gives $\E_{x_0}[T_j - T_{j - 1} \mid \mathcal{F}_{T_{j - 1}}] \ge (\frac{1}{\lambda_{w_j}} - \1_{\{j = 1,\, x_0 \notin \mathcal{L}\}})\1_{\{T_j > T_{j - 1}\}}$. Now observe that if $(u_1, \dots, u_r)$ is the walk's discovery order of $S$ ($\tau_{u_1} < \dots < \tau_{u_r}$), then $T_j > T_{j - 1}$ occurs precisely when $w_j$ is visited strictly after every vertex with a larger clock value---equivalently, $w_j = u_a$ satisfies $\xi_{u_a} = \max\{\xi_{u_a}, \dots, \xi_{u_r}\}$ (a right-to-left record of $\boldsymbol{\xi}$ along $(u_1, \dots, u_r)$). For $F(U) := \E[\max_{v \in U}\xi_v]$, the identity $F(U) - F(U \setminus \{v\}) = \int_0^\infty e^{-\lambda_v u}\prod_{w \in U \setminus \{v\}}(1 - e^{-\lambda_w u})\,du = \lambda_v^{-1}\Prob(\xi_v = \max_U \xi)$ telescopes across $a = 1, \dots, r$ to give $\E_{\boldsymbol{\xi}}[\sum_{\text{records } v}\lambda_v^{-1}] = F(S)$ identically for every discovery order $(u_1, \dots, u_r)$. By strict concavity of $\lambda \mapsto \ln(1 - e^{-\lambda u})$ and Jensen's inequality, $F(S) = \int_0^\infty(1 - \prod_{v \in S}(1 - e^{-\lambda_v u}))\,du \ge \frac{|S|}{\sum_{v \in S}\lambda_v}H_{|S|}$. Taking $S = \mathcal{L}$ for $x_0 \notin \mathcal{L}$ gives $\E_{x_0}[C_0(\mathcal{L})] \ge \frac{2m H_m}{x} - 1$, and taking $S = \mathcal{L} \setminus \{\ell_i\}$ for $x_0 = \ell_i \in \mathcal{L}$ gives $\E_{\ell_i}[C_0(\mathcal{L})] \ge \frac{2(m - 1)H_{m - 1}}{(1 - p_i)x} > \frac{2(m - 1)H_{m - 1}}{x}$. Averaging against $\pi^{(0)}$ (with $\pi^{(0)}(\ell_i) = \frac{p_i x}{2}$ and $\sum_i \frac{p_i}{1 - p_i} \ge \frac{m}{m - 1}$ by Cauchy--Schwarz) uses $-m H_m + m H_{m - 1} = -1$ to yield
  \begin{equation}\label{eq:multi-leaf}
  \begin{aligned}
    \E_{\pi^{(0)}}[C_0] &\;\ge\; \left(1 - \frac{x}{2}\right)\!\left(\frac{2m H_m}{x} - 1\right) + \sum_{i = 1}^m \frac{p_i x}{2}\cdot\frac{2(m - 1)H_{m - 1}}{(1 - p_i)x} \;\ge\; \frac{2m H_m}{x} - 2 + \frac{x}{2}, \\
    \min_{x_0 \in V}\E_{x_0}[C_0] &\;\ge\; \frac{2(m - 1)H_{m - 1}}{x}
  \end{aligned}
  \end{equation}
  (since for non-leaf starts, $\frac{2m H_m}{x} - 1 \ge \frac{2(m - 1)H_{m - 1}}{x}$ follows from $2m H_m - 2(m - 1)H_{m - 1} = 2H_{m - 1} + 2 > x$).
\end{itemize}
Now consider the main bulk ($g \ge 3, m \ge 4$ and $g \ge 6, m = 3$). By Lemma~\ref{lem:cycle-identity} and Lemma~\ref{lem:forest-resistance}, $\E_\pi[C] \ge B + F(g, m)$, where $F(g, m) := A + 2m(H_m - \frac{1}{2}) - B$. Its forward differences satisfy
\[
  \Delta_m F(g, m) \;=\; 2H_m - H_{g + m - 1} \;>\; H_m - 1 \;>\; 0 \quad (m \ge g \ge 3),
\]
\[
  \Delta_g F(g, m) \;=\; g - 1 - H_{g + m - 1} \;\ge\; g - 1 - H_{2g} \;>\; 0 \quad (g \ge \max(4, m - 1), \text{ since } 3 - H_8 > 0.28).
\]
Starting from $F(4, 4) = \frac{31}{60} > 0$, the alternating diagonal step $(g, g) \xrightarrow{\Delta_m} (g, g + 1) \xrightarrow{\Delta_g} (g + 1, g + 1)$ ($g \ge 4$) shows $F(g, g) > 0$ for all $g \ge 4$, whence $\Delta_m > 0$ settles all $m \ge g \ge 4$ and $\Delta_g > 0$ settles all $g \ge m \ge 4$. Together with the explicit base values $F(3, 4) = \frac{29}{30} > 0$ (extended to $m \ge 4$ by $\Delta_m > 0$) and $F(6, 3) = \frac{44}{35} > 0$ (extended to $g \ge 6$ by $\Delta_g > 0$), this settles every $(g, m)$ except $m \in \{1, 2, 3\}$ with small $g$ (since $A \ge B$ already settles $g \ge 6$ at $m = 1$ and $g \ge 8$ at $m = 2$), leaving only ten finite pairs verified in Appendix~\ref{app:unicyclic}.

(4) By Lemma~\ref{lem:forest-resistance}, $T_0\gamma(G) \ge \tr(L_H)\gamma(H) + 2m(H_m - \frac{1}{2})$.
\begin{itemize}
  \item[(a)] If $\tr(L_H)\gamma(H) \ge (k - 1)H_{k - 1}$, then
  \[
    T_0\gamma(G) - (n - 1)H_{n - 1} \;\ge\; m(2H_m - H_{n - 1} - 1) - (k - 1)(H_{n - 1} - H_{k - 1}) \;>\; m(2H_m - H_{n - 1} - 2),
  \]
  since $(k - 1)\sum_{j = k}^{n - 1}\frac{1}{j} < m$. Because $H_m > \ln m + \gEM$ and $H_{n - 1} < \ln(n - 1) + \gEM + \frac{1}{2(n - 1)}$, whenever $m^2 \ge 5(n - 1)$ and $n \ge 4$, we obtain $2H_m - H_{n - 1} - 2 > \ln 5 + \gEM - 2 - \frac{1}{6} > 0.019 > 0$.
  \item[(b)] For completely arbitrary $H$ ($k \ge 2$): first assume $m \ge \frac{2}{3}(n - 1)$ ($n \ge 4$). If $k = 2$, then $H = K_2$ and $G$ is a tree on $n \ge 4$ vertices, settled strictly by Theorem~\ref{thm:kron-trees}(3) (covering all $n \in \{4, 5, 6\}$ automatically). Otherwise $k \ge 3$, forcing $n = k + m \ge 3 + \frac{2}{3}(n - 1)$, so $n \ge 7$. Putting $\alpha := \frac{m}{n - 1} \in [\frac{2}{3}, 1)$ (so $k - 1 = (1 - \alpha)(n - 1)$), Theorem~\ref{thm:kron-trees}(4a) gives $\tr(L_H)\gamma(H) \ge \frac{3}{2}(k - 1)$, and $H_m \ge H_{n - 1} + \ln\alpha$ gives
  \[
    \frac{T_0\gamma(G)}{n - 1} \;\ge\; \frac{3}{2}(1 - \alpha) + 2\alpha\!\left(H_{n - 1} + \ln\alpha - \frac{1}{2}\right) \;=\; \frac{3}{2} + 2\alpha H_{n - 1} - \frac{5}{2}\alpha + 2\alpha\ln\alpha.
  \]
  Its derivative $2H_{n - 1} - \frac{1}{2} + 2\ln\alpha \ge 2H_6 - \frac{1}{2} - 2\ln\frac{3}{2} > 3.5 > 0$ is strictly positive on $[\frac{2}{3}, 1]$, so at $\alpha = \frac{2}{3}$ we obtain $\frac{T_0\gamma(G)}{n - 1} - H_{n - 1} \ge \frac{1}{3}H_{n - 1} - \frac{4}{3}\ln\frac{3}{2} - \frac{1}{6} \ge \frac{49}{60} - 0.7073 > 0.109 > 0$. Second, if $m \ge \frac{n - 1}{2}(1 + \frac{1}{H_{n - 1}})$: for $n \le 11$, $H_{n - 1} \le H_{10} < 3$ implies $m \ge \frac{2}{3}(n - 1)$, already handled above; for $n \ge 12$ and $\alpha \in [\frac{1}{2}(1 + \frac{1}{H_{n - 1}}), \frac{2}{3})$, we have $k = n - m > \frac{1}{3}(n - 1) + 1 > 4$ ($k \ge 3$), $2\alpha H_{n - 1} \ge H_{n - 1} + 1$, and $2\alpha\ln(1/\alpha) \le \frac{2}{e} < 0.736$, giving $\frac{T_0\gamma(G)}{n - 1} - H_{n - 1} > 2.5 - \frac{5}{3} - 0.736 > 0.097 > 0$. Finally, any $h \ge 2$ corona (or tree-corona with $\ge h$ forest edges per base vertex) satisfies $m \ge hk$, so $\frac{m}{n - 1} \ge \frac{hk}{(h + 1)k - 1} > \frac{h}{h + 1} \ge \frac{2}{3}$.
\end{itemize}
Lemma~\ref{lem:self-loop}(2a) lifts both parts to arbitrary $\mathbf{s} \in \R_{\ge 0}^n$.
\end{proof}

\section{Rank-One Weighted Complete Graphs}\label{sec:rank1}

We now prove Theorem~\ref{thm:rank1}. Recall that for $\mathbf{a} \in \Delta_n^\circ$ and $\mathbf{s} = (\lambda_1 a_1^2, \dots, \lambda_n a_n^2) \in \R_{\ge 0}^n$, $K_n(\mathbf{a}, \mathbf{s})$ has $w_{ij} = a_i a_j$ ($i \ne j$), $w_{ii} = \lambda_i a_i^2$, $d_x = a_x(1 - a_x + \lambda_x a_x)$, $M_2(\mathbf{a}) = \sum_x a_x^2$, $M_3(\mathbf{a}) = \sum_x a_x^3$, and $T = \sum_x d_x = 1 - M_2(\mathbf{a}) + \sum_x \lambda_x a_x^2$. Note that the special slice $\lambda_i \equiv 1$ ($P_{ij} = a_j$) is the classical i.i.d.\ coupon-collector process, whose cover time satisfies $\E_\pi[C] \ge nH_n - 1 > (n - 1)H_{n - 1}$ by Jensen's inequality; the loopless case $\mathbf{s} = \mathbf{0}$ (and general $\mathbf{s} \ge \mathbf{0}$) deletes consecutive repeats and attains exact equality $(n - 1)H_{n - 1}$ at uniform $\mathbf{a}$. Figure~\ref{fig:newton-circle} illustrates the Newton-circle geometry of the final simplex maximization step.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex, font=\small]
  \begin{scope}[shift={(0,0)}]
    \coordinate (A) at (0, 0);
    \coordinate (B) at (4.4, 0);
    \coordinate (C) at (2.2, 3.81);
    \coordinate (O) at (2.2, 1.27);

    \fill[openfill!65] (A) -- (B) -- (C) -- cycle;
    \draw[black!75, line width=0.9pt] (A) -- (B) -- (C) -- cycle;

    \node[below left=1pt, font=\scriptsize] at (A) {$(0, 1, 0)$};
    \node[below right=1pt, font=\scriptsize] at (B) {$(0, 0, 1)$};
    \node[above=1pt, font=\scriptsize] at (C) {$(1, 0, 0)$};

    \def\rad{1.05}
    \draw[curveblue, line width=1.25pt] (O) circle (\rad);

    \draw[black!45, dashed, line width=0.65pt] (O) -- ($(O) + (90:\rad+0.32)$);
    \draw[black!45, dashed, line width=0.65pt] (O) -- ($(O) + (210:\rad+0.32)$);
    \draw[black!45, dashed, line width=0.65pt] (O) -- ($(O) + (330:\rad+0.32)$);

    \fill[newborder] ($(O) + (90:\rad)$) circle (3.0pt);
    \node[font=\scriptsize\bfseries, text=newborder, align=left, anchor=west] (astar) at (3.35, 2.76) {$\mathbf{a}^*$ ($\theta = 0$)\\$a_2^* = a_3^*$ ($m = 3$)};
    \draw[->, newborder, line width=0.75pt] (astar.west) to[out=190, in=20] ($(O) + (85:\rad+0.08)$);

    \fill[accentamber] ($(O) + (135:\rad)$) circle (2.6pt);
    \draw[->, accentamber, line width=1.15pt] ($(O) + (135:\rad)$) arc (135:98:\rad);
    \node[font=\scriptsize, text=accentamber, align=right, anchor=east] (pertlbl) at (0.65, 2.60) {Perturb $\theta \to 0$\\increases $\cos(3\theta)$};
    \draw[->, accentamber, line width=0.7pt] (pertlbl.east) to[out=0, in=145] ($(O) + (135:\rad+0.09)$);

    \fill[black] (O) circle (1.8pt);
    \node[below=7pt, font=\scriptsize, text=black!75, fill=openfill!65, inner sep=1.2pt] at (O) {$(\mu,\mu,\mu)$};
  \end{scope}

  \begin{scope}[shift={(6.75, 0.35)}]
    \draw[->, line width=0.8pt] (0, 1.35) -- (4.85, 1.35) node[right, font=\scriptsize] {$\theta$};
    \draw[->, line width=0.8pt] (0, 0.05) -- (0, 2.95) node[above, font=\scriptsize] {$\cos(3\theta)$};
    \draw[curveblue, line width=1.3pt] plot[domain=0:4.2, samples=160] (\x, {1.35 + 0.95*cos(3*\x*360/4.2)});

    \node[below left=1.5pt, font=\scriptsize] at (0, 1.35) {$0$};
    \fill[newborder] (0, 2.30) circle (2.4pt);
    \foreach \x/\lbl in {1.4/$\frac{2\pi}{3}$, 2.8/$\frac{4\pi}{3}$, 4.2/$2\pi$}{
      \draw (\x, 1.35) -- (\x, 1.25);
      \node[below=1pt, font=\scriptsize, fill=white, inner sep=1pt] at (\x, 1.23) {\lbl};
      \fill[newborder] (\x, 2.30) circle (2.4pt);
    }
    \node[font=\scriptsize, text=newborder, align=center] at (2.45, 2.75) {Maxima at $a_2^* = a_m^*$ ($\cos 3\theta = 1$)};
    \node[font=\scriptsize, text=black!75, align=center] at (2.35, -0.15) {$x^3 + y^3 + z^3 = \mathrm{const} + \frac{3}{4}\rho^3\cos(3\theta)$};
  \end{scope}
\end{tikzpicture}
\caption{Newton-circle geometry in Theorem~\ref{thm:rank1}. On any $3$-coordinate slice $x + y + z = 3\mu$, $x^2 + y^2 + z^2 = 3\mu^2 + \frac{3}{2}\rho^2$, the cubic sum $M_3$ varies as $\frac{3}{4}\rho^3\cos(3\theta)$ (right), driving any maximizer $\mathbf{a}^*$ to have all remaining positive coordinates equal ($a_2^* = \dots = a_m^*$).}
\label{fig:newton-circle}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:rank1}]
\emph{Step 1: Exact discrete-time Poissonization identity.} Fix $x \in V$. By Lemma~\ref{lem:self-loop}(1) and $d_i^0 = a_i(1 - a_i)$, we have
\[
  \E_x\big[C(K_n(\mathbf{a}, \mathbf{s}))\big] \;=\; \sum_{i = 1}^n \frac{1 - a_i + \lambda_i a_i}{1 - a_i}\,\E_x[N_i].
\]
Realize the embedded loopless jump chain $(Y_r)$ by setting $Z_0 := x$, drawing $Z_1, Z_2, \dots \stackrel{\text{i.i.d.}}{\sim} \mathbf{a}$, and deleting consecutive repeats. Each pre-cover visit to $i$ corresponds bijectively to an index $m \ge 0$ with $\{Z_0, \dots, Z_m\} \ne V$, $Z_m = i$, and $Z_{m + 1} \ne i$. Because $Z_{m + 1}$ is independent of $(Z_0, \dots, Z_m)$ with $\Prob(Z_{m + 1} \ne i) = 1 - a_i$, Tonelli's theorem gives
\[
  \E_x[N_i] \;=\; (1 - a_i)\!\left(\1_{\{i = x\}} + a_i\sum_{r = 0}^\infty \Prob\big(\{Z_1, \dots, Z_r\} \nsupseteq V \setminus \{x, i\}\big)\right).
\]
Inserting $1 = \int_0^\infty \frac{u^r}{r!}e^{-u}\,du$ and applying Poisson thinning yields
\[
  \sum_{r = 0}^\infty \Prob\big(\{Z_1, \dots, Z_r\} \nsupseteq V \setminus \{x, i\}\big) \;=\; I_{x, i} \;:=\; \int_0^\infty \left(1 - \prod_{k \notin \{x, i\}}(1 - e^{-a_k u})\right) du.
\]
The factor $(1 - a_i)$ cancels identically; averaging over $\pi_x = d_x / T$ gives
\[
  \E_\pi\big[C(K_n(\mathbf{a}, \mathbf{s}))\big] \;=\; \frac{1}{T}\sum_{x = 1}^n d_x(1 - a_x + \lambda_x a_x) + \frac{1}{T}\sum_{x = 1}^n \sum_{i = 1}^n d_x d_i\,I_{x, i}.
\]

\emph{Step 2: Strict concavity and Jensen bounds.} Because $a \mapsto \ln(1 - e^{-au})$ is strictly concave on $(0, \infty)$ for every $u > 0$, Jensen's inequality gives $\int_0^\infty (1 - \prod_{k \in S}(1 - e^{-a_k u}))\,du \ge \frac{|S|}{\sum_{k \in S} a_k}H_{|S|}$ for every nonempty $S \subsetneq V$. Hence $I_{x, x} \ge \frac{n - 1}{1 - a_x}H_{n - 1}$ and $I_{x, i} \ge \frac{n - 2}{1 - a_x - a_i}H_{n - 2}$ ($x \ne i$). Splitting $(n - 1)H_{n - 1} = (n - 1)H_{n - 2} + 1$ yields
\[
  \E_\pi[C] - (n - 1)H_{n - 1} \;\ge\; \underbrace{\left[\frac{1}{T}\sum_{x = 1}^n \left(d_x(1 - a_x + \lambda_x a_x) + \frac{d_x^2}{1 - a_x}\right) - 1\right]}_{\mathcal{E}_0} + \frac{H_{n - 2}}{T}\,D(\boldsymbol{\lambda}; \mathbf{a}),
\]
where $D(\boldsymbol{\lambda}; \mathbf{a}) := (n - 1)\sum_x \frac{d_x^2}{1 - a_x} + (n - 2)\sum_{x \ne i}\frac{d_x d_i}{1 - a_x - a_i} - (n - 1)T$. Since $d_x(1 - a_x + \lambda_x a_x) + \frac{d_x^2}{1 - a_x} = d_x + \lambda_x a_x^2 + \frac{\lambda_x^2 a_x^3}{1 - a_x} \ge d_x + \lambda_x a_x^2$, we have $\mathcal{E}_0 \ge \frac{1}{T}\sum_{x = 1}^n \lambda_x a_x^2$.

\emph{Step 3: Exact quadratic expansion in $\boldsymbol{\lambda} \ge 0$.} Expanding $d_x = a_x(1 - a_x) + \lambda_x a_x^2$ decomposes $D = D^{(0)} + D^{(1)} + D^{(2)}$:
\begin{itemize}
  \item \emph{Degree $0$:} Using $(1 - a_x)(1 - a_i) = (1 - a_x - a_i) + a_x a_i$ and Cauchy--Schwarz on
  \[
    (n - 2)\sum_{x \ne i}\frac{a_x^2 a_i^2}{1 - a_x - a_i} \;\ge\; \frac{(n - 2)\big(\sum_{x \ne i} a_x a_i\big)^2}{\sum_{x \ne i}(1 - a_x - a_i)} \;=\; \frac{(n - 2)(1 - M_2)^2}{(n - 1)(n - 2)} \;=\; \frac{(1 - M_2)^2}{n - 1}
  \]
  gives $D^{(0)}(\mathbf{a}) \ge B_{\mathrm{CS}}(\mathbf{a})$.
  \item \emph{Degree $1$:} Since $\frac{1 - a_i}{1 - a_x - a_i} > 1$ for $i \ne x$, the coefficient of $\lambda_x a_x^2$ strictly exceeds $2(n - 1)a_x + 2(n - 2)(1 - a_x) - (n - 1) = n - 3 + 2a_x > 0$ for all $n \ge 3$.
  \item \emph{Degree $2$:} Clearly $D^{(2)}(\boldsymbol{\lambda}; \mathbf{a}) \ge 0$ term-by-term.
\end{itemize}

\emph{Step 4: Newton-circle positivity of $B_{\mathrm{CS}}(\mathbf{a})$.} Clearly $B_{\mathrm{CS}}(\frac{1}{n}\1) = 0$. For any non-uniform $\mathbf{a} \in \Delta_n^\circ$, we have $Q_0 := M_2(\mathbf{a}) \in (\frac{1}{n}, 1)$. Maximize continuous $M_3(\mathbf{x}) = \sum x_k^3$ over compact $\mathcal{K}_{Q_0} := \{\mathbf{x} \in \Delta_n : \sum x_k^2 = Q_0\}$ at a point $\mathbf{a}^*$ sorted as $a_1^* \ge \dots \ge a_m^* > 0 = a_{m + 1}^* = \dots = a_n^*$ ($2 \le m \le n$). If $m \ge 3$ and $a_2^* > a_m^* > 0$, parametrizing the circle $x + y + z = 3\mu$, $x^2 + y^2 + z^2 = 3\mu^2 + \frac{3}{2}\rho^2$ on the three coordinates $(a_1^*, a_2^*, a_m^*)$ by $(\mu + \rho\cos\theta, \mu + \rho\cos(\theta - \frac{2\pi}{3}), \mu + \rho\cos(\theta + \frac{2\pi}{3}))$ yields $x^3 + y^3 + z^3 = \mathrm{const} + \frac{3}{4}\rho^3\cos(3\theta)$. Because $a_1^* \ge a_2^* > a_m^*$, we have $\cos(3\theta_0) < 1$, so a small perturbation increases $M_3$ while keeping all coordinates positive, contradicting maximality. Hence $a_2^* = \dots = a_m^*$. Writing $a_1^* = \frac{1 + (m - 1)t}{m}$ and $a_2^* = \frac{1 - t}{m}$ ($t \in [0, 1)$, with $t > 0$ when $m = n$) factors identically as
\[
  B_{\mathrm{CS}}(\mathbf{a}) \;\ge\; B_{\mathrm{CS}}(\mathbf{a}^*) \;=\; \frac{m - 1}{m^2}(1 - t)\!\left[(n - 1 - m)(1 + t) + (n - 1)(m - 2)t^2 + \frac{m - 1}{n - 1}(1 - t)(1 + t)^2\right].
\]
For $2 \le m \le n - 1$, every bracketed term is nonnegative and the last is strictly positive; for $m = n$, the bracket simplifies to $t^2(n^2 - 3n + 1 - t) > 0$ for every $n \ge 3$ and $t \in (0, 1)$.
\end{proof}

\section{Dense Regular Graphs Above Dirac's Threshold and Linear-Degree Expanders}\label{sec:dirac-expander}

Let $G$ be a connected simple unweighted $d$-regular graph on $n$ vertices ($1 \le d \le n - 2$), with transition matrix $P_G = \frac{1}{d}A_G$, $\lambda := \max(|\lambda_2(P_G)|, |\lambda_n(P_G)|) \in (0, 1]$, complement $H := K_n \setminus G$ ($h := n - 1 - d$ regular), common non-neighbors $\lambda_H(x, y) := |N_H(x) \cap N_H(y)|$, and common neighbors $\cn_G(x, y) := |N_G(x) \cap N_G(y)|$. For any $S \subset V$ ($|S| = s$), put $V' := V \setminus S$, $m' := n - s$, $Q_S := (P_G)_{V', V'}$, and $U_t := \sum_{x \in V}\1_{\{\tau_x > t\}}$.

For any symmetric matrix $M_{xy} \ge 0$ with $M_{xx} = 0$, define the pair-weighted telescoping functional from~\eqref{eq:telescoping} ($A = V$) by
\[
  S(M) \;:=\; \E_\pi\!\left[\sum_{k = 1}^{n - 1}\frac{1}{k(k + 1)}\sum_{y \in R_k} M_{v_{n - k}, y}\right].
\]
Re-indexing by unordered pairs $\{x, y\}$ at $K_{x, y} := U_{\tau_x \wedge \tau_y}$ and applying the exact summation-by-parts identity $\frac{1}{K(K + 1)} = \frac{1}{n(n - 1)} + \sum_{r = K}^{n - 2}\frac{2}{r(r + 1)(r + 2)}$ yields
\begin{equation}\label{eq:pair-reindex}
  S(M) \;=\; \frac{1}{n(n - 1)}\sum_{\{x, y\}} M_{xy} + \sum_{r = 1}^{n - 2}\frac{2}{r(r + 1)(r + 2)}\sum_{\{x, y\}} M_{xy}\,\Prob_\pi\big(\{x, y\} \subseteq R_{r + 1}\big).
\end{equation}

We state two technical lemmas (proved in full in Appendix~\ref{app:dirac}) that control sub-Markov avoidance probabilities and convert them into a uniform upper bound on $S(M)$ and a lower bound on the missing-edge functional $\widetilde{G}_{\mathrm{miss}} := S(\1_{E(H)})$.

\begin{lemma}[Universal $s$-Vertex Sub-Markov Bounds]\label{lem:submarkov}
Let $t \ge 2$ be an even integer and $p := (1 - \frac{1}{n - 1})^t$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{(Dirac regime: $1 \le h \le (\frac{1}{2} - \delta)n$, $\delta \in (0, \frac{1}{2})$, $n \ge \max(400, \frac{6}{\delta})$).} For every $S \subset V$ of size $s \in \{1, 2, 3\}$, $\Prob_\pi(\bigcap_{v \in S}\{\tau_v > t\}) \ge \frac{n - s}{n}p^s(1 - \frac{1.6 s(s - 1)t}{n^2})$; for every $s \in \{1, 2, 3, 4\}$, $\Prob_\pi(\bigcap_{v \in S}\{\tau_v > t\}) \le \frac{n - s}{n}p^s\exp(\frac{1.30 s^2 t}{\delta n^2})$.
  \item \emph{(Linear-degree expander regime: $d \ge \alpha n$, $\lambda \le 1 - \ggap$, $\alpha, \ggap \in (0, 1)$, $n \ge \max(400, \frac{6}{\ggap})$).} For every $x \in V$, $\Prob_\pi(\tau_x > t) \ge \frac{n - 1}{n}p$; for every $S \subset V$ of size $s \in \{1, 2\}$, $\Prob_\pi(\bigcap_{v \in S}\{\tau_v > t\}) \le \frac{n - s}{n}p^s\exp(\frac{3.05 s^2 t}{\alpha\ggap n^2})$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Uniform Pair-Sum Bound and Missing-Edge Lower Bound]\label{lem:window-bounds}
Assume $n \ge 10^7$ and the sub-Markov upper factors of Lemma~\ref{lem:submarkov} satisfy $\le 1.000002$ ($s = 1$) and $\le 1.000007$ ($s = 2$) for all even $t < n\ln n$ (which holds whenever $\frac{\ln n}{\delta n} \le 1.2 \times 10^{-6}$ in the Dirac regime, or $\frac{\ln n}{\alpha\ggap n} \le 5 \times 10^{-7}$ in the expander regime).
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Any symmetric $M$ with $0 \le M_{xy} \le B_0$ ($M_{xx} = 0$) and $\sum_{\{x, y\}} M_{xy} \le \frac{n D_0}{2}$ obeys
  \begin{equation}\label{eq:uniform-SM}
    S(M) \;\le\; \big(3.390 + 0.0016\ln n\big)B_0 + 1.1665\,\frac{D_0}{n}\ln n
  \end{equation}
  (strict whenever $B_0 + D_0 > 0$).
  \item In the Dirac regime with $n > 3 \times 10^7$ and $\frac{\ln n}{\delta n} < 1.2 \times 10^{-6}$, the missing-edge sum $\widetilde{G}_{\mathrm{miss}} := S(\1_{E(H)})$ obeys
  \begin{equation}\label{eq:gmiss-lower}
    \widetilde{G}_{\mathrm{miss}} \;>\; \big(0.775\ln n - 4.91\big)\frac{h}{n}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:dirac-expander}]
(1) Put $m := n - h > \frac{n}{2}$. Since $d > \frac{n}{2} - 1$, every pair of non-adjacent vertices shares at least one common neighbor, so $G$ is connected. Because $\delta \in (0, \frac{1}{2})$, the hypothesis $n \ge \frac{10^6}{\delta}\ln\frac{10^7}{\delta}$ gives $n > 2 \times 10^6\ln(2 \times 10^7) > 3.36 \times 10^7 > 3 \times 10^7$ and (using $0.05 u - \ln u + \ln 10 > 0$) $\frac{\ln n}{\delta n} < 1.2 \times 10^{-6}$, so Lemma~\ref{lem:window-bounds} applies.

On $\1_n^\perp$, $L_G = m(I_n + B)$ where $B := \frac{1}{m}A_H|_{\1_n^\perp}$ has spectrum in $[-\frac{h}{m}, \frac{h}{m}] \subset (-1, 1)$. Using $\frac{1}{1 + x} \ge 1 - x + \frac{m}{n}x^2$ on $[-\frac{h}{m}, \frac{h}{m}]$ gives the PSD resistance lower bound
\[
  L_G^+ \;\succeq\; \frac{1}{m}P_{\1^\perp} - \frac{1}{m^2}A_H P_{\1^\perp} + \frac{1}{n m^2}A_H^2 P_{\1^\perp}.
\]
Evaluating $\frac{n(m - 1)}{2}(\mathbf{e}_u - \mathbf{e}_v)^\top L_G^+(\mathbf{e}_u - \mathbf{e}_v)$ gives
\[
  \bar{H}^G(u, v) - (n - 1) \;\ge\; \frac{n(m - 1)}{m^2}\1_{\{uv \in E(H)\}} - \frac{m - 1}{m^2}\lambda_H(u, v) - \frac{h}{m^2}.
\]
Taking the trace of $L_G^+$ yields $K(G) = (m - 1)\tr(L_G^+) \ge \frac{(n - 1)^2}{n} + \frac{h}{n} - \frac{h}{m^2}$, while Lemma~\ref{lem:matthews-tetali}(2) (writing $f(v) := f_{\mathbf{0}}(v)$ and using $(P_G^2)_{vv} = 1 / d$) gives $f(v) \ge \frac{(n - 1)^2}{n} + \frac{(n - 1)^2}{2n}(\frac{1}{d} - \frac{1}{n - 1}) > \frac{(n - 1)^2}{n} + \frac{h}{2n}$. Substituting into~\eqref{eq:telescoping} ($A = V$) and noting that
\[
  \frac{1}{2}K(G) + \frac{1}{2}\min_v f(v) - \frac{(n - 1)^2}{n} - \frac{h}{m^2}(H_n - 1) \;\ge\; \frac{3h}{4n} - \frac{h}{m^2}\!\left(H_n - \frac{1}{2}\right) \;>\; \frac{0.74\,h}{n}
\]
(as $m > n/2$ and $n > 3 \times 10^7$), we obtain
\[
  \E_\pi[C(G)] - (n - 1)H_{n - 1} \;>\; \frac{0.74\,h}{n} + \frac{n(m - 1)}{m^2}\big(\widetilde{G}_{\mathrm{miss}} - L_\lambda\big),
\]
where $L_\lambda := S(\frac{1}{n}\lambda_H)$. Applying~\eqref{eq:uniform-SM} to $M_{xy} = \frac{1}{n}\lambda_H(x, y)$ ($B_0 = h/n$, $D_0 = h^2/n$) gives $L_\lambda < (3.390 + 0.0016\ln n)\frac{h}{n} + 1.1665\frac{h^2\ln n}{n^2}$. Subtracting from~\eqref{eq:gmiss-lower} yields
\[
  \widetilde{G}_{\mathrm{miss}} - L_\lambda \;>\; \left[\left(0.7734 - 1.1665\,\frac{h}{n}\right)\ln n - 8.30\right]\frac{h}{n}.
\]
Since $h/n < \frac{1}{2}$, $0.7734 - 1.1665(h/n) > 0.190$, which makes the bracket strictly positive for all $n \ge e^{44}$. Evaluating the bracket and $\frac{10^6}{\delta}\ln\frac{10^7}{\delta}$ at $h/n \le \frac{1}{4}, \frac{1}{3}, 0.45$ ($\delta = 0.25, \frac{1}{6}, 0.05$) yields the concrete thresholds $n \ge 10^8$, $2.5 \times 10^9$, and $e^{34}$.

(2) If $d \ge 0.55 n - 1$, Part~(1) already establishes~\eqref{eq:AF630} for all $n \ge e^{34}$. Assume $\alpha n \le d \le 0.60 n$ and put $\alpha_d := d/n \le 0.60$. Under $n \ge \frac{3 \times 10^6}{\alpha\ggap}\ln\frac{3 \times 10^7}{\alpha\ggap}$, we have $\frac{\ln n}{\alpha\ggap n} < 5 \times 10^{-7}$, so~\eqref{eq:uniform-SM} applies via Lemma~\ref{lem:submarkov}(2). On $\1_n^\perp$, $\frac{1}{1 - x} \ge 1 + x + \frac{1}{1 + \lambda}x^2$ gives
\[
  \bar{H}^G(u, v) - (n - 1) \;\ge\; \left(1 + \frac{1}{(1 + \lambda)\alpha_d}\right) - \frac{1}{\alpha_d}M^{(1)}_{uv} - \frac{1}{(1 + \lambda)\alpha_d}M^{(2)}_{uv},
\]
where $M^{(1)}_{uv} := \1_{\{uv \in E(G)\}}$ and $M^{(2)}_{uv} := \frac{\cn_G(u, v)}{d}$ both satisfy $0 \le M_{xy} \le 1$ and $\sum_{\{x, y\}} M_{xy} \le \frac{nd}{2}$. Inserting this together with $f(v) > \frac{(n - 1)^2}{n}$ (Lemma~\ref{lem:matthews-tetali}(2)) and $(n - 1)H_{n - 1} = \frac{(n - 1)^2}{n} + (n - 1)(H_n - 1)$ into~\eqref{eq:telescoping} ($A = V$), using $H_n - 1 > \ln n - 0.423$, and applying~\eqref{eq:uniform-SM} ($B_0 = 1$, $D_0 = d$) to both $M^{(1)}$ and $M^{(2)}$ gives
\begin{align*}
  \E_\pi[C(G)] - (n - 1)H_{n - 1}
  &\;>\; \frac{1}{(1 + \lambda)\alpha_d}\Big[\big(1 - 0.0016(2 + \lambda) + \big((1 + \lambda) - 1.1665(2 + \lambda)\big)\alpha_d\big)\ln n \\
  &\qquad\qquad\qquad - \big(0.423 + 3.390(2 + \lambda) + 0.423(1 + \lambda)\alpha_d\big)\Big] \\
  &\;>\; \frac{\big(0.9952 - 1.500\,\alpha_d\big)\ln n - \big(10.60 + 0.86\,\alpha_d\big)}{(1 + \lambda)\alpha_d} \\
  &\;\ge\; \frac{0.0952\ln n - 11.12}{(1 + \lambda)\alpha_d} \;>\; 0
\end{align*}
for every $n \ge e^{117}$ (since $\lambda \in (0, 1]$ and $\alpha_d \le 0.60$).
\end{proof}

\section{Discussion}\label{sec:discussion}

The theorems proved above resolve the sharp weighted asymptotic problem (Theorem~\ref{thm:weighted-feige}) and establish the exact Aldous--Fill inequality~\eqref{eq:AF630} across sparse, planar, minor-free, tree, cycle, unicyclic, corona, rank-one clique, Dirac regular, and linear-degree expander regimes. At the same time, the full general weighted conjecture for $n \ge 5$ remains open. Two sharp structural directions emerge directly from our proofs.

First, Theorem~\ref{thm:kron-trees}(4b) shows that the entire conjecture follows directly from a single degree-weighted Kron-reduction inequality. Motivated by its pointwise validity for every cut-vertex, every leaf, and unweighted $K_n$ (which follow directly from Theorem~\ref{thm:kron-trees}(2) and~(4b)), we highlight the following conjecture.

\begin{conjecture}[Degree-Weighted Kron-Gap Inequality]\label{conj:kron-gap}
For every connected edge-weighted graph $(G, \mathbf{w})$ on $n \ge 3$ vertices with Laplacian $L := L_G$,
\[
  \sum_{v \in V} d_v^0\Big(\gamma(L) - \gamma\big(L^{(v)}\big)\Big) \;\ge\; 1,
\]
or equivalently, in the notation of Theorem~\ref{thm:kron-trees}\textup{(4b)},
\[
  \sum_{v : \mulast(v) > 0} d_v^0\,\mulast(v)\,\big(q^{(v)} - p_v\big)^\top \big(L^{(v)}\big)^+ \big(\mu^{(v)} - p_v\big) \;\ge\; 0.
\]
\end{conjecture}

Second, Theorems~\ref{thm:weighted-feige} and~\ref{thm:sparse-kemeny} isolate the exact parameter regime of any large-$n$ counterexample to~\eqref{eq:AF630}: it must simultaneously satisfy
\[
  \ploop < \frac{2\ln\ln n + 3.07}{\ln n}, \quad \TV(\pi, \Unif) < \delta_1(n), \quad K(G, \mathbf{w}, \mathbf{s}) < 3n\sqrt{\ln n\,(3\ln\ln n + 3.6)},
\]
\[
  \frac{1}{n}\tr(P^{2t}) < 4\sqrt{(1 + \lambda_-)\,\delta_1(n)} \quad (\text{for all } t \ge 1), \quad \text{and} \quad \bar{d}(G) > \frac{\ln n}{40(1 + \lambda_-)(3\ln\ln n + 3.6)}.
\]
These five necessary conditions do not by themselves force dense clique perturbations---for instance, the unweighted hypercube $Q_D$ on $n = 2^D$ vertices (which itself satisfies~\eqref{eq:AF630} by Palacios~\cite{Palacios1992}) satisfies all five inequalities for large $D$ while having vanishing edge density $D/(2^D - 1) \to 0$ and $\lambda_n = -1$. Nevertheless, understanding non-rank-one weighted perturbations of $K_n$ with near-uniform stationary distribution remains a central test case.

\begin{problem}[Near-Uniform Non-Rank-One Weighted Cliques]\label{prob:weighted-kn}
Establish $\E_\pi[C(K_n, \mathbf{w}, \mathbf{s})] \ge (n - 1)H_{n - 1}$ for arbitrary symmetric positive edge weights $\mathbf{w}$ on $K_n$ (beyond the rank-one family of Theorem~\ref{thm:rank1}), starting concretely with small orders $n \ge 5$ and near-uniform perturbations around unweighted $K_n$.
\end{problem}

\appendix

\section{Small-Order Verification for Weighted Unicyclic Graphs}\label{app:unicyclic}

We complete the proof of Theorem~\ref{thm:cycles-unicyclic}(3) for the finite small-order unicyclic pairs $(g, m)$ not covered by the bulk grid $F(g, m) > 0$. Recall $A = \frac{g(g - 1)}{2}$, $B = (n - 1)H_{n - 1}$, $n = g + m \ge 5$, $k = \lfloor g / 2 \rfloor$, and $x = W_F / (W_c + W_F) \in (0, 1 - A/B)$ (since $A \ge B$ or $x \ge 1 - A/B$ is already settled by the strict cycle lower bound). Let $\ell$ be the number of degree-$1$ vertices of $G$ in $V(F) \setminus V(C_g)$ and $q$ the number of hubs on $C_g$.

\medskip\noindent
\textbf{Case 1: $m = 3$, $g \in \{3, 4, 5\}$ ($B = 11.4167, 14.7000, 18.1500$).}
\begin{itemize}
  \item $\ell = 1$ ($C_g + P_4$): Cauchy--Schwarz gives $R(F) \ge 9 / W_F$, so the pair commute-time lower bound on the leaf and antipodal $v_*$ gives $\E_\pi[C] \ge (W_c + W_F)(\frac{9}{W_F} + \frac{k^2}{W_c}) \ge (3 + k)^2$: $16 > 11.42$ ($g = 3$), $25 > 14.70$ ($g = 4$), and $25 > 18.15$ ($g = 5$) for all $\mathbf{s}$.
  \item $\ell = 2$: If $q = 2$ or ($q = 1$ and $\deg_{T_1}(h_1) = 2$), Lemma~\ref{lem:forest-resistance} ($c_2 = \frac{1}{2}$) yields $\E_\pi[C] \ge A + 2(3)^2(\frac{1}{2}) = A + 9$: $12 > 11.42$ ($g = 3$), $15 > 14.70$ ($g = 4$), and $19 > 18.15$ ($g = 5$) for all $\mathbf{s}$. Otherwise $F$ is a $Y$-tree ($C_g + Y_3$) with stem weight $a$ and two leaf edges summing to $b$ ($a + b = W_F$). The lighter leaf $\ell_*$ (weight $\le b/2$) satisfies $\Reff(\ell_*, v_*) \ge \frac{1}{a} + \frac{2}{b} + \frac{k^2}{W_c}$, so Cauchy--Schwarz gives $\E_\pi[C] \ge (1 + \sqrt{2} + k)^2$: for $g = 3$ ($k = 1$), $6 + 4\sqrt{2} > 11.65 > 11.42$; for both $g = 4$ and $g = 5$ ($k = 2$), $11 + 6\sqrt{2} > 19.48 > 18.15 > 14.70$ (all $\mathbf{s}$).
  \item $\ell = 3$ (three depth-$1$ leaves): The multi-leaf bounds~\eqref{eq:multi-leaf} give $\E_{\pi^{(0)}}[C_0] > \frac{11}{x} - 2$ and $\min_{x_0}\E_{x_0}[C_0] \ge \frac{6}{x}$. On $x < 1 - A/B$:
  \begin{itemize}
    \item $(3, 3)$ ($x < \frac{101}{137}$): $\E_{\pi^{(0)}}[C_0] > 12.92 > 11.42$ and $\min_{x_0}\E_{x_0}[C_0] > 8.13 > 5.71 = B/2$;
    \item $(4, 3)$ ($x < \frac{29}{49}$): $\E_{\pi^{(0)}}[C_0] > 16.58 > 14.70$ and $\min_{x_0}\E_{x_0}[C_0] > 10.13 > 7.35 = B/2$;
    \item $(5, 3)$ ($x < \frac{163}{363}$): $\E_{\pi^{(0)}}[C_0] > 22.49 > 18.15$ and $\min_{x_0}\E_{x_0}[C_0] > 13.36 > 9.08 = B/2$.
  \end{itemize}
  Lemma~\ref{lem:self-loop}(2b) lifts all three strictly to every $\mathbf{s} \in \R_{\ge 0}^n$.
\end{itemize}

\medskip\noindent
\textbf{Case 2: $m = 2$, $g \ge 3$.} For $g \ge 8$, $A \ge 28 > B = 25.46$ is already settled. Assume $g \in \{3, \dots, 7\}$ ($B = \frac{25}{3}, 11.42, 14.70, 18.15, 21.75$).
\begin{itemize}
  \item $\ell = 1$ ($C_g + P_3$): $\Reff(\ell_*, v_*) \ge \frac{4}{W_F} + \frac{k^2}{W_c}$ gives $\E_\pi[C] \ge (2 + k)^2$: $9 > \frac{25}{3}$, $16 > 11.42$, $16 > 14.70$, $25 > 18.15$, and $25 > 21.75$ (all $\mathbf{s}$).
  \item $\ell = 2$ (two depth-$1$ leaves $\ell_1, \ell_2$ with weights $p_1 W_F, p_2 W_F$, $p_1 + p_2 = 1$, $p_{\min} \le \frac{1}{2}$):
  \begin{itemize}
    \item \emph{Two-hub $(3, 2)$:} Taking $u = \ell_1, v = \ell_2$ gives $\Reff^{C_3}(h_1, h_2) > 1/W_c$ and $\Reff(\ell_1, \ell_2) > \frac{4}{W_F} + \frac{1}{W_c}$, so $\E_\pi[C] > \frac{4}{x} + \frac{1}{1 - x} \ge 9 > \frac{25}{3}$ (all $\mathbf{s}$).
    \item \emph{Single-hub $(3, 2)$ ($B = \frac{25}{3}$, $x < \frac{16}{25}$):} Put $p := p_1 \in (0, 1)$, so $p_2 = 1 - p$.
    \begin{enumerate}[label=\textup{(\roman*)}]
      \item \emph{Loopless, $x \le \frac{3}{5}$:} Let $C_0(\mathcal{L})$ be the cover time of $\{\ell_1, \ell_2\}$. Starting from hub $1$, by Kac's return-time theorem the expected time until first hitting $\{\ell_1, \ell_2\}$ is $\frac{T_0 - W_F}{W_F} = \frac{2}{x} - 1$ (entering $\ell_1$ with probability $p$ and $\ell_2$ with probability $1 - p$); after entering $\ell_i$, reaching the other leaf takes $1 + H_{G_0}(1, \ell_{3 - i}) = \frac{2}{p_{3 - i} x}$. Hence $\E_1[C_0(\mathcal{L})] = \frac{2}{x}(\frac{1}{p(1 - p)} - 1) - 1$. Since $\E_{\ell_i}[C_0(\mathcal{L})] = \frac{2}{p_{3 - i} x}$ and $\E_u[C_0(\mathcal{L})] = H_{G_0}(u, 1) + \E_1[C_0(\mathcal{L})]$ for $u \in \{2, 3\}$, averaging against $\pi^{(0)}$ gives
      \[
        \E_{\pi^{(0)}}[C_0(\mathcal{L})] \;=\; \frac{2}{x}\!\left(\frac{1}{p(1 - p)} - 1\right) - 2 + \frac{x}{2} + \sum_{u \in \{2, 3\}} \pi^{(0)}(u) H_{G_0}(u, 1) \;>\; \frac{6}{x} - \frac{3}{2} \;\ge\; 8.5 \;>\; \frac{25}{3},
      \]
      using $p(1 - p) \le \frac{1}{4}$, $H_{G_0}(u, 1) > 1$ for $u \in \{2, 3\}$, and $\pi^{(0)}(2) + \pi^{(0)}(3) = \frac{W_c + w_{23}}{T_0} > \frac{1 - x}{2}$.
      \item \emph{Loopless, $x \in (\frac{3}{5}, \frac{16}{25})$:} Normalize $W_c = 1$, set $y := w_{12} + w_{13} \in (0, 1)$, and $t := w_{12} w_{13} + y(1 - y) \le y - \frac{3}{4}y^2$. Kac lumping onto $C_3$ (Theorem~\ref{thm:cycles-unicyclic}(2), $\tilde{s}_1 = 2W_F$, $T_0 = \frac{2}{1 - x} > 5$) gives $\tilde{\pi}_1 = x + \frac{1 - x}{2}y > \frac{3 + y}{5}$, and for $e = (1, 2)$, since $p_+(3; (1, 2)) = \frac{w_{13}}{w_{13} + w_{23}}$ and $\tilde{\pi}_3 = \frac{w_{13} + w_{23}}{T_0}$, we have $\tilde{\theta}_{(1, 2)} = \tilde{\pi}_1 + \tilde{\pi}_3\,p_+(3; (1, 2)) = \tilde{\pi}_1 + \frac{w_{13}}{T_0} > \tilde{\pi}_1 = x + \frac{1 - x}{2}y > \frac{3 + y}{5}$, giving $2\tilde{\theta}_e - 1 > \frac{1 + 2y}{5}$ for both hub edges $e = (1, 2), (1, 3)$. Since $\sum_e \Reff(e) = 2/t$ and $\Reff(1, 2) + \Reff(1, 3) = (2 - y)/t$, Lemma~\ref{lem:cycle-identity} yields
      \[
        \E_{\pi^{(0)}}[C_0] \;>\; \frac{T_0}{4}\!\left(\frac{2}{t} + \frac{2 - y}{t}\cdot\frac{(1 + 2y)^2}{25}\right) \;>\; \frac{50 + (2 - y)(1 + 2y)^2}{20(y - \frac{3}{4}y^2)} \;>\; \frac{25}{3},
      \]
      because $3(50 + (2 - y)(1 + 2y)^2) - 500(y - \frac{3}{4}y^2) = 156 - 479y + 387y^2 - 12y^3 > 156 - 479y + 375y^2 > 0$ on $(0, 1)$ (discriminant $479^2 - 4\cdot 156\cdot 375 = -4{,}559 < 0$).
      \item \emph{Arbitrary self-loops $\mathbf{s}$:} If $p_{\min} \le \frac{1}{4}$, the pair commute lower bound on the lighter leaf and antipodal cycle vertex gives $\frac{4}{x} + \frac{1}{1 - x} \ge 9 > \frac{25}{3}$. If $p_{\min} > \frac{1}{4}$ ($p_{\max} < \frac{3}{4}$), every non-leaf start obeys $\E_u[C_0] \ge \frac{6}{x} - 1 > 8.37 > \frac{25}{6}$ and every leaf start obeys $\E_{\ell_i}[C_0] \ge \frac{2}{p_{\max} x} > \frac{25}{6} = B/2$, so Lemma~\ref{lem:self-loop}(2b) lifts strictly to all $\mathbf{s}$.
    \end{enumerate}
    \item \emph{$(4, 2)$, $(6, 2)$, $(7, 2)$:} Taking the lighter leaf ($p_{\min} \le \frac{1}{2}$) and antipodal $v_*$ gives $\E_\pi[C] \ge \frac{2}{x} + \frac{k^2}{1 - x}$ (all $\mathbf{s}$): for $(4, 2)$ ($k = 2$), $\ge (\sqrt{2} + 2)^2 > 11.65 > 11.42$; for $(6, 2)$ ($k = 3$), $\ge (\sqrt{2} + 3)^2 > 19.48 > 18.15$; for $(7, 2)$ ($k = 3, x < \frac{26}{761}$), $> 67.8 > 21.75$.
    \item \emph{$(5, 2)$ ($B = 14.70$, $x < \frac{47}{147}$):} If $p_{\min} \le \frac{1}{3}$, the pair commute lower bound gives $\frac{3}{x} + \frac{4}{1 - x} > 15.26 > 14.70$ (all $\mathbf{s}$). If $p_{\min} > \frac{1}{3}$ ($p_{\max} < \frac{2}{3}$),~\eqref{eq:multi-leaf} gives $\E_{\pi^{(0)}}[C_0] > \frac{6}{x} - 2 > 16.76 > 14.70$, every non-leaf start exceeds $17.76 > 7.35$, and every leaf start satisfies $\E_{\ell_i}[C_0] \ge \frac{2}{p_{\max} x} > 9.38 > 7.35 = B/2$, settling all $\mathbf{s}$ by Lemma~\ref{lem:self-loop}(2b).
  \end{itemize}
\end{itemize}

\medskip\noindent
\textbf{Case 3: $m = 1$, $g \ge 4$.} For $g \ge 6$, $A \ge 15 > B = 14.70$ is settled by the cycle lower bound. For $(4, 1)$ ($k = 2$), the pair commute lower bound gives $\E_\pi[C] \ge (1 + 2)^2 = 9 > \frac{25}{3}$ (all $\mathbf{s}$). For $(5, 1)$ ($k = 2$, $x < \frac{17}{137}$), $\E_\pi[C] \ge \frac{1}{x} + \frac{4}{1 - x} > 12.62 > 11.42$ (all $\mathbf{s}$). This exhausts all unicyclic graphs of order $n \ge 5$.

\section{Sub-Markov Operator Bounds and Windowed Second-Moment Estimates}\label{app:dirac}

\begin{proof}[Proof of Lemma~\ref{lem:submarkov}]
In both regimes, $\Prob_\pi(\bigcap_{v \in S}\{\tau_v > t\}) = \frac{1}{n}\1_{m'}^\top Q_S^t \1_{m'}$ with $m' = n - s$.

(1) \emph{Dirac regime.} Deleting $S$ removes $sh - e_H(S)$ edges of $H$ ($e_H(S) \le \binom{s}{2}$), so $2|E(H[V'])| \le (n - 2s)h + s(s - 1)$ and $\1_{m'}^\top (J_{m'} - I_{m'} - A_{H[V']})\1_{m'} \ge (n - 2s)(n - 1 - h) = (n - 2s)d$, giving $\frac{1}{m'}\1_{m'}^\top Q_S \1_{m'} \ge 1 - \frac{s}{n - s}$. Spectral Jensen for even $t \ge 2$ and $\frac{1 - s/(n - s)}{(1 - 1/(n - 1))^s} \ge 1 - \frac{1.6 s(s - 1)}{n^2}$ ($s \in \{1, 2, 3\}$, $n \ge 400$; equality at $s = 1$) yield the lower bound.

For the upper bound ($s \in \{1, 2, 3, 4\}$), Cauchy interlacing gives $\lambda_{\min}(Q_S) \ge -\frac{h + 1}{d} > -(1 - \frac{1}{n - 1})^s$ since $1 - \frac{h + 1}{d} \ge 2\delta - \frac{2}{n} > \frac{4}{n - 1}$. Decomposing any unit vector $u = a e_0 + b w$ ($e_0 = m'^{-1/2}\1_{m'}$, $w \perp e_0$, $a^2 + b^2 = 1$), we have $e_0^\top (J_{m'} - I_{m'} - A_{H[V']})e_0 \le d - s + \frac{sh}{m'}$, $w^\top (J_{m'} - I_{m'} - A_{H[V']})w \le h - 1$, and $|e_0^\top A_{H[V']} w| \le \sqrt{s^2 h / m'}$ (as $\sum_{z' \in V'} c_{z'}^2 \le s^2 h$ where $c_{z'} := |N_H(z') \cap S| \le s$). With $M := d - s - (h - 1) = n - 2h - s \ge \frac{4}{3}\delta n > 0$, AM--GM gives
\[
  \lambda_{\max}(Q_S) - \left(1 - \frac{1}{n - 1}\right)^s \;\le\; \frac{s(s - 1)h}{(n - 1)m' d} + \frac{s^2 h}{m' M d} \;<\; \frac{1.27 s^2}{\delta n^2},
\]
so $\|Q_S\|_{\mathrm{op}} \le (1 - \frac{1}{n - 1})^s\exp(\frac{1.30 s^2}{\delta n^2})$, proving Part~(1).

(2) \emph{Linear-degree expander regime.} For $s = 1$, $2|E(G[V \setminus \{x\}])| = (n - 2)d$, so $\frac{1}{n - 1}\1_{n - 1}^\top Q_{\{x\}}\1_{n - 1} = 1 - \frac{1}{n - 1}$, and spectral Jensen yields the lower bound. For $s \in \{1, 2\}$, $\lambda_{\min}(Q_S) \ge -\lambda \ge -(1 - \ggap) > -(1 - \frac{1}{n - 1})^s$. For unit $u = a e_0 + b w$ ($w \perp e_0$), extending $w$ by $0$ on $S$ yields $\tilde{w} \perp \1_n$, so $w^\top Q_S w \le 1 - \ggap$, while $e_0^\top Q_S e_0 \le 1 - \frac{s}{m'} + \frac{s(s - 1)}{m' d}$ and $|e_0^\top Q_S w| \le \frac{s}{\sqrt{m' d}}$. With $M := \ggap - \frac{s}{n - s} > \frac{1}{2}\ggap > 0$, AM--GM gives $u^\top Q_S u < (1 - \frac{1}{n - 1})^s + \frac{s(s - 1) + 2s^2/\ggap}{m' d}$, whence $\|Q_S\|_{\mathrm{op}} \le (1 - \frac{1}{n - 1})^s\exp(\frac{3.05 s^2}{\alpha\ggap n^2})$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:window-bounds}]
(1) In~\eqref{eq:pair-reindex}: the leading term $\frac{1}{n(n - 1)}\sum_{\{x, y\}} M_{xy}$ is at most $\frac{D_0}{2(n - 1)} \le 0.501 D_0 / n$; for $1 \le r \le 50$, using $\sum_{\{x, y\}} \1_{\{\{x, y\} \subseteq R_{r + 1}\}} = \binom{r + 1}{2}$ and $M_{xy} \le B_0$ gives $\frac{2}{r(r + 1)(r + 2)}\binom{r + 1}{2} B_0 = \frac{B_0}{r + 2}$, summing to $B_0(H_{52} - \frac{3}{2}) \le 3.039 B_0$ deterministically; and $r_{\max} + 1 \le r \le n - 2$ ($r_{\max} := \lfloor n / 2 \rfloor$) contributes at most $\frac{4}{n^2}\cdot\frac{n D_0}{2} = 2.000 D_0 / n$. For each $r \in [51, r_{\max}]$ and parameter $\kappa > 1$, let $t_r \ge 2$ be the smallest even integer with $p_r := (1 - \frac{1}{n - 1})^{t_r} \le \frac{\kappa(r + 1)}{n}$ (so by minimality, $p_r > (1 - \frac{1}{n - 1})^2\frac{\kappa(r + 1)}{n}$). Splitting on $\{U_{t_r} < r + 1\}$ (using $\sum_{\{x, y\}} \1_{\{\{x, y\} \subseteq R_{r + 1}\}} = \binom{r + 1}{2}$ and $M_{xy} \le B_0$) versus $\{U_{t_r} \ge r + 1\}$ (where $\{x, y\} \subseteq R_{r + 1} \implies \tau_x > t_r, \tau_y > t_r$, bounded by $1.000007\,p_r^2$) bounds the $r$-th term of~\eqref{eq:pair-reindex} by
\[
  B_0\,\frac{\Prob_\pi(U_{t_r} < r + 1)}{r + 2} + 1.000007\,\kappa^2\,\frac{D_0}{n}\cdot\frac{1}{r}.
\]
By Lemma~\ref{lem:submarkov} ($n \ge 10^7$), $(n - 1)p_r \le \E[U_{t_r}] \le 1.000002(n - 1)p_r \le 1.000002\,\kappa(r + 1)$, whence $\E[U_{t_r}] > \frac{(n - 2)^2}{n(n - 1)}\kappa(r + 1) > (1 - \frac{3}{n})\kappa(r + 1) > 0.999999\,\kappa(r + 1)$, and $\sum_{x \ne y}\Prob_\pi(\tau_x > t_r, \tau_y > t_r) \le 1.000007(n - 1)(n - 2)p_r^2 < 1.000007(n - 1)^2 p_r^2$. Subtracting $\E[U_{t_r}]^2 \ge (n - 1)^2 p_r^2$ gives $\Var(U_{t_r}) < 1.000002\,\kappa(r + 1) + 0.000007\,\kappa^2(r + 1)^2$. Thus Chebyshev's inequality yields
\[
  \Prob_\pi(U_{t_r} < r + 1) \;\le\; \frac{\Var(U_{t_r})}{(\E[U_{t_r}] - (r + 1))^2} \;<\; \frac{1.000002\,\kappa}{(0.999999\kappa - 1)^2(r + 1)} + \frac{0.000007\,\kappa^2}{(0.999999\kappa - 1)^2}.
\]
For example, on $r \in [51, 499]$ at $\kappa = 1.35$, summing $\frac{1}{(r + 1)(r + 2)} = \frac{1}{52} - \frac{1}{501} < 0.01724$ and $\sum_{r = 51}^{499}\frac{1}{r + 2} < 2.27$ gives $B_0$-coefficient $< 11.03(0.01724) + 0.000105(2.27) < 0.213$, while $1.000007(1.35)^2\sum_{r = 51}^{499}\frac{1}{r} < 4.197$; likewise on $[500, 4999]$ ($\kappa = 1.15$, $\sum \frac{1}{(r+1)(r+2)} < 0.00180$, $\sum \frac{1}{r} < 2.305$) and $[5000, r_{\max}]$ ($\kappa = 1.08$, $\sum \frac{1}{(r+1)(r+2)} < 2 \times 10^{-4}$, $\sum_{r = 5000}^{r_{\max}}\frac{1}{r} < \ln n - 9.2102$) we obtain the remaining rows in Table~\ref{tab:dirac-windows}. Summing ($3.039 + 0.213 + 0.104 + 0.034 = 3.390$, $0.501 + 4.197 + 3.049 + 2.000 - 10.7428 = -0.9958 < 0$) proves~\eqref{eq:uniform-SM}.

(2) In the Dirac regime ($n > 3 \times 10^7$, $\frac{\ln n}{\delta n} < 1.2 \times 10^{-6}$), Lemma~\ref{lem:submarkov}(1) gives upper factors below $1.000002$, $1.000007$, $1.000015$, and $1.000026$ ($s = 1, \dots, 4$) and lower factors $> 0.99999$ ($s = 2, 3$, since $1 - 9.6(\ln n)/n > 0.999994$ for $n > 3 \times 10^7$). For each $\{x, y\} \in E(H)$, $r \in [2, \lfloor n / 3 \rfloor]$, and $\theta \in \{\frac{2}{3}, 0.80, 0.91\}$, let $t_1 \ge 2$ be the largest even integer with $p_1 := (1 - \frac{1}{n - 1})^{t_1} \ge \frac{\theta r}{n}$, put $E_{xy} := \{\tau_x > t_1,\, \tau_y > t_1\}$, $W := \sum_{z \notin \{x, y\}}\1_{\{\tau_z > t_1\}}$, and $\mu := n p_1 \in [\theta r, 1.000001\,\theta r]$. Then $\Prob_\pi(\{x, y\} \subseteq R_{r + 1}) \ge \Prob_\pi(E_{xy}) - \Prob_\pi(E_{xy},\, W \ge r)$. On $[2, 199]$ ($\theta = \frac{2}{3}$), Markov's inequality $\Prob_\pi(E_{xy}, W \ge r) \le \frac{1}{r}\E_\pi[W\1_{E_{xy}}] \le 1.000016\,\theta p_1^2$ plus $\Prob_\pi(E_{xy}) > 0.99998\,p_1^2$ gives $\Prob_\pi(\{x, y\} \subseteq R_{r + 1}) > 0.148\,r^2 / n^2$ (summing over $|E(H)| = nh/2$ pairs to $> 0.530\,h/n$). For $r \ge 200$, expanding $\E_\pi[(W - \mu)^2\1_{E_{xy}}] = \E_\pi[W\1_{E_{xy}}] + \sum_{z \ne w \notin \{x, y\}}\Prob_\pi(E_{xy}, \tau_z > t_1, \tau_w > t_1) - 2\mu\E_\pi[W\1_{E_{xy}}] + \mu^2\Prob_\pi(E_{xy})$ and substituting Lemma~\ref{lem:submarkov}(1) ($s = 2, 3, 4$) yields $\E_\pi[(W - \mu)^2\1_{E_{xy}}] < (1.00002\mu + 0.000073\mu^2)p_1^2$. Applying Chebyshev's inequality $\Prob_\pi(E_{xy}, W \ge r) \le \frac{(1.00002\mu + 0.000073\mu^2)p_1^2}{(r - \mu)^2}$ at $r \ge 200$ ($\theta = 0.80$: $0.64(0.99998 - 0.102) > 0.574$) and $r \ge 2000$ ($\theta = 0.91$: $0.8281(0.99998 - 0.064) > 0.775$), then multiplying by $\frac{2}{r(r + 1)(r + 2)}\cdot\frac{nh}{2}$ and summing over the windows in Table~\ref{tab:dirac-windows}, yields $\widetilde{G}_{\mathrm{miss}} > (0.775\ln n - 4.91)\frac{h}{n}$.
\end{proof}

\begin{table}[h]
\centering
\caption{Windowed Chebyshev/Markov bounds for $S(M)$ (top) and $\widetilde{G}_{\mathrm{miss}}$ (bottom) in Lemma~\ref{lem:window-bounds}.}
\label{tab:dirac-windows}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Sum / Window} & \textbf{Param.} & \textbf{Method} & \textbf{Window contribution} \\
\midrule
$S(M)$: $r \in [51, 499]$ & $\kappa = 1.35$ & Chebyshev ($U_{t_r}$) & $\le 0.213\,B_0 + 4.197\,D_0/n$ \\
$S(M)$: $r \in [500, 4999]$ & $\kappa = 1.15$ & Chebyshev ($U_{t_r}$) & $\le 0.104\,B_0 + 3.049\,D_0/n$ \\
$S(M)$: $r \in [5000, \lfloor n/2 \rfloor]$ & $\kappa = 1.08$ & Chebyshev ($U_{t_r}$) & $\le (0.034 + 0.0016\ln n)B_0 + (1.1665\ln n - 10.7428)D_0/n$ \\
\midrule
$\widetilde{G}_{\mathrm{miss}}$: $r \in [2, 199]$ & $\theta = 2/3$ & Markov ($W\1_{E_{xy}}$) & $> 0.148\,r^2/n^2$ per term; sum $> 0.530\,h/n$ \\
$\widetilde{G}_{\mathrm{miss}}$: $r \in [200, 1999]$ & $\theta = 0.80$ & Chebyshev ($W\1_{E_{xy}}$) & $> 0.574\,r^2/n^2$ per term; sum $> 1.311\,h/n$ \\
$\widetilde{G}_{\mathrm{miss}}$: $r \in [2000, \lfloor n/3 \rfloor]$ & $\theta = 0.91$ & Chebyshev ($W\1_{E_{xy}}$) & $> 0.775\,r^2/n^2$ per term; sum $> (0.775\ln n - 6.7441)h/n$ \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.


\begin{thebibliography}{14}

\bibitem{Aldous1989}
D.~J. Aldous, \emph{Lower bounds for covering times for reversible Markov chains and random walks on graphs}, J. Theoret. Probab. \textbf{2} (1989), no.~1, 91--100.

\bibitem{AldousFill}
D.~Aldous and J.~A. Fill, \emph{Reversible Markov Chains and Random Walks on Graphs}, unfinished monograph, 1994--2002 (recompiled 2014), \url{https://www.stat.berkeley.edu/~aldous/RWG/book.html}

\bibitem{BrightwellWinkler1990}
G.~Brightwell and P.~Winkler, \emph{Extremal cover times for random walks on trees}, J. Graph Theory \textbf{14} (1990), no.~5, 547--554.

\bibitem{DingLeePeres2012}
J.~Ding, J.~R. Lee, and Y.~Peres, \emph{Cover times, blanket times, and majorizing measures}, Ann. of Math. (2) \textbf{175} (2012), no.~3, 1409--1471.

\bibitem{Feige1995}
U.~Feige, \emph{A tight lower bound on the cover time for random walks on graphs}, Random Structures Algorithms \textbf{6} (1995), no.~4, 433--438.

\bibitem{JonassonSchramm2000}
J.~Jonasson and O.~Schramm, \emph{On the cover time of planar graphs}, Electron. Commun. Probab. \textbf{5} (2000), 85--90.

\bibitem{Kostochka1984}
A.~V. Kostochka, \emph{Lower bound of the Hadwiger number of graphs by their average degree}, Combinatorica \textbf{4} (1984), no.~4, 307--316.

\bibitem{Lovasz1996}
L.~Lov\'asz, \emph{Random walks on graphs: a survey}, in \emph{Combinatorics, Paul Erd\H{o}s is Eighty}, Vol.~2, Bolyai Soc. Math. Stud. \textbf{2}, J\'anos Bolyai Math. Soc., Budapest, 1996, pp.~353--398.

\bibitem{Matthews1988}
P.~Matthews, \emph{Covering problems for Markov chains}, Ann. Probab. \textbf{16} (1988), no.~3, 1215--1228.

\bibitem{Ohwa2010}
T.~Ohwa, \emph{Combinatorial proof of the identity for cover times on finite graphs}, Interdiscip. Inform. Sci. \textbf{16} (2010), no.~1, 111--118.

\bibitem{Palacios1992}
J.~L. Palacios, \emph{Expected cover times of random walks on symmetric graphs}, J. Theoret. Probab. \textbf{5} (1992), no.~3, 597--600.

\bibitem{Shmalo2026}
Y.~Shmalo, \emph{The stationary cover time of reversible chains on three and four states}, Zenodo preprint, November 13, 2026, \url{https://doi.org/10.5281/zenodo.24201019}

\bibitem{Tetali1991}
P.~Tetali, \emph{Random walks and the effective resistance of networks}, J. Theoret. Probab. \textbf{4} (1991), no.~1, 101--109.

\bibitem{Thomason1984}
A.~Thomason, \emph{An extremal function for contractions of graphs}, Math. Proc. Cambridge Philos. Soc. \textbf{95} (1984), no.~2, 261--265.

\end{thebibliography}
\end{document}